%% file: main.tex
\pdfoutput=1
\documentclass[10pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,bm,enumitem}
\usepackage[a4paper,hmargin=26mm,vmargin=24mm,headheight=14pt,headsep=15pt]{geometry}
\DeclareMicrotypeSet{bodytext}{encoding=T1}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,patterns}
\definecolor{ink}{RGB}{18,58,84}
\usepackage[unicode,colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={Uniqueness and stability in the three-dimensional Calder\'on problem for C\textasciicircum\{0,1/2\} conductivities}}
\newcommand{\R}{\mathbb R}
\providecommand{\C}{\mathbb C}
\newcommand{\B}{\mathbb B}

\newcommand{\dd}{\,d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ran}{Ran}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Ric}{Ric}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\title[Stability for $C^{0,1/2}$ conductivities]{Uniqueness and stability in the three-dimensional Calder\'on problem for $C^{0,1/2}$ conductivities}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
We prove logarithmic stability for the recovery of a scalar conductivity
from the full Dirichlet-to-Neumann map on a bounded Lipschitz domain in
three dimensions. On bounded, uniformly elliptic $C^{0,\alpha}$ classes
with $1/2\le\alpha\le1$, the estimate in $C^{0,\beta}$ holds with every
positive logarithmic exponent below $(\alpha-\beta)/2$ for
$0\le\beta<\alpha$. At $\alpha=1/2$ this gives uniqueness and a uniform
norm estimate with every positive exponent below $1/4$, without any
smallness assumption on the H\"older seminorm. We construct an approximate
Green function for the two media and use negative curvature to control
the error at the endpoint.
\end{abstract}
\maketitle
\input{setup}
\input{projection}
\input{rigid}
\input{noisy}
\input{scaling}
\input{differential}
\input{geometry}
\input{strong}
\input{mid}
\input{shift}
\input{bands}
\input{rough}
\input{away}
\input{global}
\input{closing}

\end{document}

%% file: setup.tex
\section{Introduction}\label{sec:setup}

How accurately can boundary measurements recover a conductivity
that oscillates by $O(\sqrt r)$ on balls of radius $r$?
We give a logarithmic estimate in three dimensions.

Let $\Omega\subset\R^3$ be a bounded Lipschitz domain. For a real
scalar conductivity $0<c_0\le\gamma\le c_1$, write $u_f$ for the
$H^1(\Omega)$ solution of $\divg(\gamma\nabla u_f)=0$ with boundary
voltage $f\in H^{1/2}(\partial\Omega)$. The current
$\Lambda_\gamma f\in H^{-1/2}(\partial\Omega)$ is defined by
\[
 \langle\Lambda_\gamma f,g\rangle
   =\int_\Omega\gamma\nabla u_f\cdot\overline{\nabla v_g}\dd x
\]
for any $H^1$ extension $v_g$ of $g$.

\begin{theorem}\label{thm:logstability}
Let $1/2\le\alpha\le1$. Suppose two real scalar conductivities on
$\Omega$ satisfy $0<c_0\le\gamma_j\le c_1$ and
$\|\gamma_j\|_{C^{0,\alpha}(\overline\Omega)}\le M_0$.
For every $\delta>0$ such that
$\|\Lambda_{\gamma_2}-\Lambda_{\gamma_1}\|_{H^{1/2}\to H^{-1/2}}\le\delta$,
\[
 \|\gamma_2-\gamma_1\|_{C^{0,\beta}(\overline\Omega)}
       \le C\,[\log(2+\delta^{-1})]^{-\theta},
 \qquad 0\le\beta<\alpha,\quad 0<\theta<(\alpha-\beta)/2 .
\]
At $\beta=0$ the norm is the uniform norm. The constant depends only
on $\Omega,c_0,c_1,M_0,\alpha,\beta,\theta$.
\end{theorem}

\begin{corollary}\label{thm:goal}
The full Dirichlet-to-Neumann map on a bounded Lipschitz domain in
$\R^3$ determines a uniformly positive scalar conductivity in
$C^{0,1/2}(\overline\Omega)$.
\end{corollary}
\begin{proof}
Take $\alpha=1/2$, $\beta=0$ and any $0<\theta<1/4$.
For equal maps the estimate holds for every $\delta>0$.
Let $\delta$ tend to zero.
\end{proof}

The conductivities may cross. Their boundary values need not be
prescribed. Compactness enters the proof, so the stability constant
is not effective.

\subsection{Related work}
Calder\'on \cite{Calderon} introduced the problem and studied its
linearization. On a simply connected planar domain Astala and
P\"aiv\"arinta \cite{AP} proved uniqueness even for bounded measurable
conductivities. In three dimensions OpenAI \cite{Invisible} constructed
distinct bounded uniformly elliptic conductivities with identical
boundary measurements.
In dimensions at least three, Sylvester and Uhlmann
\cite{SU} proved uniqueness for smooth conductivities. The regularity
assumption was reduced to $C^1$ by Haberman and Tataru \cite{HT},
to Lipschitz by Caro and Rogers \cite{CR}, and in dimension three
to $W^{1,3}$ by Haberman \cite{Haberman}.
Chen, Jiang, Liu and Tao \cite[Theorems~1.2 and~1.4]{CJLT} prove
uniqueness for uniformly elliptic $W^{1,2}$ conductivities and construct
a single pair of distinct conductivities with equal data belonging to
every $W^{s,p}$ with $0<s<1$, $1\le p<\infty$ and $sp<1$.
In dimension three they propose a counterexample for each $(s,p)$
with $0<s<2$, $1\le p<\infty$ and $sp<2$
\cite[Remark~1.4 and Appendix~B.2]{CJLT}. The authors leave this
extension for verification. Neither result provides a H\"older pair
with equal maps.

In dimension three the characteristic-circle argument of
\cite[Theorem~1.1]{LiuUC} treats H\"older exponents above
$(37-2\sqrt{134})/17$. The mixed Green function construction of
\cite{LiuStrict} gives uniqueness for $\alpha>1/2$.
For $p=\infty$, Chen et al.\ \cite[Theorem~1.3]{CJLT} state uniqueness
for $1/2<\alpha<1$ in every dimension $n\ge3$. They give a detailed
proof for $\alpha>\sqrt3-1$ and sketch the wider range in Appendix~B.

At $\alpha=1/2$, Chen et al.\ \cite[Remark~1.5 and Appendix~B.4,
p.~38]{CJLT} outline a uniqueness argument for $n\ge3$ that they
describe as awaiting verification. They propose to continue a common
exterior Green kernel off the diagonal and to compare traces and fluxes
on moving spheres. The resulting comparison would transfer information
about finite orders of vanishing between the two equations. We use the
same principle in dimension three. To allow errors in the boundary
measurements, we construct an approximate kernel and estimate the flux
on a shell whose radius depends on the error. For a single equation
we use the weak unique continuation property at $\alpha=1/2$
\cite[Theorem~1.2]{LiuUC} in Section~\ref{sec:rigid}.

Logarithmic stability goes back to Alessandrini \cite{Stable}.
For estimates with less differentiability see, for instance, Caro,
Garc\'ia and Reyes \cite{Stability} for $C^{1,\epsilon}$ coefficients.
Mandache's instability examples \cite{Unstable} explain why even smooth
a priori classes can exhibit logarithmic behavior. We do not know the
optimal power for the class in Theorem~\ref{thm:logstability}.

\subsection{An example at the endpoint.}
On $(0,2\pi)^3$ take
\[
  \gamma(x)=1+\tfrac14\sum_{j=0}^\infty 2^{-j/2}\cos(2^j x_1).
\]
The sum of the amplitudes is less than one. Splitting at
$2^j|x-y|\simeq1$ gives the half-H\"older bound. Each summand of
$\gamma(0)-\gamma(\pi 2^{-j}e_1)$ is nonnegative and the $j$th
one is $2^{-j/2}/2$, excluding every larger exponent. Nor is
$\gamma$ in $W^{1,1}$. Its opposite traces agree, so an integrable
weak derivative would have bounded Fourier coefficients on the
torus, whereas those at $2^j e_1$ grow like $2^{j/2}$.

\subsection{A comparison at finite resolution}
The key observation is that high order vanishing of one solution
forces smallness of the other at the same point. After extending the
conductivities to a ball, prescribe the same voltage $f$ in both media.
For fixed $0<b<1/2$ and small $\delta>0$, put
$r\asymp(\log(1/\delta))^{-b}$.
The comparison in Proposition~\ref{prop:noisyflux} has the form
\[
 u_1^f(p+x)=O(|x|^d)
 \quad\Longrightarrow\quad
 |u_2^f(p)|\le C_{d,b}r^{d-52}\|f\|_{H^{1/2}},
\]
and also holds with the media exchanged. The loss of $52$ powers of
$r$ is independent of $d$. We can therefore choose the order of
vanishing high enough to compensate for this loss before sending
the measurement error to zero.

The mixed Green function method of \cite[Section~4.1, Propositions~4.2
and~4.3]{OpenAI} and \cite{LiuStrict} suggests looking for a kernel solving one
conductivity equation in each variable off the diagonal. For equal
data we obtain such a kernel in Corollary~\ref{lem:kernel}.
For stability we stop at a finite weight. A larger weight improves
the two interior equations but amplifies the error in the data.
At weight $N$ of order $\log(1/\delta)$ both errors are small outside
a tube of radius $r$ about the diagonal. A flux integral over a shell
of that radius gives the comparison above.

The difficulty is to reach $\alpha=1/2$. At frequency $m$ the usual
perturbation bound contains $m^{1/2-\alpha}$, so increasing $m$ no
longer helps. We use a negatively curved metric for the distance
between the variables and a second metric for frequencies of their
midpoint. The latter is flat on the support of the perturbation,
with unit length corresponding to Euclidean length $1/L$.
If $h_j=\tfrac12\log\gamma_j$ have $C^{0,1/2}$ seminorm at most $H$,
the leading errors are bounded by $C(H/\sqrt L+H^2/L)$ with $C$
independent of $L$. This lets us fix the geometry before choosing the weight.

\subsection{From solutions to conductivities}
We adapt the finite-order argument of \cite[Section~8]{LiuStrict}.
The use of Runge approximation and the irreducibility of the
Laplacian symbol also appears in \cite[Appendix~B.4, p.~37]{CJLT}.
The leading term at a zero of finite order is a homogeneous
harmonic polynomial. Runge approximation provides global solutions
realizing a basis in each of finitely many degrees. The comparison
expresses $u_2^f(p)$, up to a small error, in terms of finitely many
coordinates of $u_1^f$ at $p$. The reverse relation uses the same
voltage. Composing them and rescaling controls each degree
separately. Finally, testing with powers of a complex linear form
eliminates the unknown coefficients from the equations for
$\gamma_2/\gamma_1$.

Sections~\ref{sec:system}--\ref{sec:differential} deduce stability
from one weighted estimate. We prove that estimate in
Sections~\ref{sec:geometry}--\ref{sec:global}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
\ref{sec:system} & Weighted estimate and projection\\
\ref{sec:rigid}--\ref{sec:noisy}
 & Harmonic leading terms and comparison for a common voltage\\
\ref{sec:scaling}--\ref{sec:differential}
 & Bounds by degree and recovery of the conductivity ratio\\
\ref{sec:geometry}--\ref{sec:mid}
 & Curvature, coercivity and the midpoint expansion\\
\ref{sec:shift}--\ref{sec:rough}
 & The weak estimate near the diagonal\\
\ref{sec:away}--\ref{sec:global}
 & Separated points and proof of Proposition~\ref{prop:product}\\
\hline
\end{tabular}
\end{center}

\section{A weighted estimate for two equations}\label{sec:system}
Let $\B$ be the unit ball in $\R^3$. For now, take two uniformly
elliptic $C^{0,1/2}$ conductivities on $\B$ equal to one in a fixed
outer collar. Section~\ref{sec:noisy} constructs such extensions from
$\Omega$. Write $P_\gamma^E=-\divg(\gamma\nabla)$.
We will correct both equations by a single projection. One metric
supplies the negative curvature for the estimate. The other lets us
use ordinary Fourier analysis near the rough coefficients.

\subsection{Distance and frequency.}
Let $H$ bound the half-H\"older seminorms of the compactly supported
$h_j=\tfrac12\log\gamma_j$, extended by zero to $\R^3$. With $L\ge2$ put
\[
\begin{aligned}
 b&=2/(1-|x|^2), & f(x)&=\exp(1+L^2|x|^2), & a&=b e^f, & g&=a^2 dx^2,\\
 \lambda&=L+\chi_\infty b, & \bar g&=\lambda^2 dx^2, & k&=\lambda/a .
\end{aligned}
\]
Here $\chi_\infty$ is a smooth cutoff between zero and one, zero on an open buffer about both logarithmic supports and one near the ideal boundary. The physical metric $g$ determines distance. The reference metric $\bar g$ only measures center frequencies. Its flat part will allow the comparison with ordinary Fourier projections without a geometry-dependent leading constant. On the complete product $\mathcal X=(\B,g)\times(\B,g)$ let $r=d_g(x,y)$. Fix a smooth convex function $q(r)$ equal to $r^2/2$ at all short separations of Section~\ref{sec:away}, with $q'$ positive for $r>0$ and constant for large $r$. Define
\[
 \phi=T^2q(r),\qquad D_T^2=T^2+T^4q'(r)^2,\qquad
 \|u\|_X^2=\|\nabla u\|_2^2+\|D_Tu\|_2^2 .
\]
All unqualified norms use physical volume, or its unitary image. The dual $X'$ uses the $L^2$ pairing. At fixed $T$ these spaces are $H^1,H^{-1}$ with equivalent norms.

\subsection{The two equations and their compatibility.}
On a single factor the conformal change of degree gives
\[
 P^g_\gamma=a^{-5/2}P^E_\gamma a^{1/2},\qquad
 \langle P^g_\gamma u,v\rangle
   =\int\gamma(\nabla_g u+\mathbf b u)\cdot
                \overline{(\nabla_g v+\mathbf b v)}\dd v_g,\qquad
 \mathbf b=\tfrac12\nabla_g\log a .
\]
In particular $P^g_1=-\Delta_g+V_g$ with $V_g=|\mathbf b|^2-\divg_g\mathbf b$.
Fixed-$L$ coercivity follows from Proposition~\ref{geom:gaps}.

Write $P_x=P^g_{\gamma_1,x}$ and $P_y=P^g_{\gamma_2,y}$ for the moment. Use the complex
\[
       d_0 w=(P_xw,P_yw),\qquad d_1(F_x,F_y)=P_yF_x-P_xF_y .
\]
The identity $d_1d_0=0$ expresses commutation of the two
equations in different variables. The degree labels are $I=\varnothing,\{x\},\{y\},\{x,y\}$. In passing from Euclidean space to the product, multiply component $I$ by
$\prod_{j=x,y} a(x_j)^{-1/2-2{\bf1}_{j\in I}}$,
where $x_x=x,x_y=y$. This intertwines the differentials.

\subsection{Smoothing at the local frequency.}
We smooth the logarithms to avoid differentiating the original
coefficients. For $j=x,y$ take a smooth cutoff $\chi_0$ equal to one on a neighborhood of the respective logarithmic support, inside the flat reference region with a fixed buffer. Write $h_x=h_1$, $h_y=h_2$. For a real even smooth Fourier cutoff $\psi_0$, one on the unit ball and zero outside twice that ball, use
\[
 R_j=a(x_j)D_T,\qquad
 \ell_j=\chi_0(x_j)\,[\psi_0(D/R_j)h_j](x_j).
\]
Hold the scale fixed during convolution and substitute its value
afterwards. Here $D$ is the Euclidean Fourier variable. Its use is confined to the compact buffer. The smooth positive factors $B_j$ of Section~\ref{sec:away}
normalize the curvature at separated points and equal one near the
diagonal. Define the diagonal multipliers
\[
   w_I=\exp\!\left(\sum_{j=x,y}(2{\bf1}_{j\in I}-1)\ell_j\right)
              \prod_{j\in I} B_j^{-1},\qquad W_i=\diag_{|I|=i} w_I .
\]
Set
\[
 A=W_1^{-1}e^\phi d_0 e^{-\phi} W_0,\qquad
 B=W_2^{-1}e^\phi d_1 e^{-\phi} W_1,\qquad
 \mathcal M_T u=(A^*u,Bu).
\]
The formal adjoint is for product volume. The coefficients of the conjugated forms use only derivatives of $\phi$. The maps are bounded in weak form $H^1\to H^{-1}$ at fixed parameters, and $BA=0$ on smooth tests for smooth coefficients. For a projection residual $u\perp\Ran A$ the first component $A^*u$
vanishes. The estimate below then controls $u$ by its compatibility
error $Bu$ alone. In the reverse direction we need an estimate only
modulo the kernel of $\mathcal M_T^*$.

\begin{proposition}\label{prop:product}
Fix the ellipticity bounds, $H$ and the support buffers.
For every sufficiently large $L$ there are degree factors $B_j$
as in \eqref{away:eq:degree}, a phase profile $q$, and constants
$C_*,T_0$ such that for all $T\ge T_0$ and all smooth compactly
supported pairs on $\mathcal X$,
\begin{equation}\label{eq:product}
                  \|u\|_X\le C_* T\|\mathcal M_T u\|_{X'} .
\end{equation}
The bound is uniform for smooth approximations with the given seminorm, ellipticity and support buffers.
\end{proposition}

In the proof of Proposition~\ref{prop:product}, a numerical constant
$C$ may depend on the initial support buffers. It is independent
of $L$ and of all later parameters. Subscripts
indicate other allowed dependences. The final constant $C_*$ may
depend on all fixed choices.

\subsection{Order of choices.}
First choose $L$ so that $C(H/\sqrt L+H^2/L)$ can be absorbed,
both near the diagonal and at positive separation. At fixed $L$,
choose the charts, initial tube and shift coefficient $c_L$.
Then choose, in order,
\[
 \underbrace{M}_{\text{normal shift}}
 \quad\longrightarrow\quad
 \underbrace{A_{L,M}}_{\text{frequency threshold}}
 \quad\longrightarrow\quad
 \underbrace{\delta}_{\text{inner radius}}
 \quad\longrightarrow\quad
 \underbrace{T}_{\text{weight}} .
\]
In the weighted estimate $\delta$ is a tube radius. Only in the
inverse problem does it denote the measurement error bound.

%% file: projection.tex
\subsection{The uniform projection}

To correct the sources in Section~\ref{sec:noisy} we use the product
estimate together with the bounded geometry, scalar coercivity and
phase bounds of Propositions~\ref{geom:metric} and~\ref{geom:gaps}
and Corollary~\ref{geom:phase-regularity}. In this subsection $C$
may depend on the fixed geometry, phase profile and cutoffs, but is
uniform in $n=T^2\ge T_0^2$ and in the smooth approximation. Since
$\sqrt n\le D_T\le Cn$, Proposition~\ref{prop:product} gives
\begin{equation}\label{eq:projection-system}
 \|u\|_{H^1}\le C\sqrt n\|(A^*u,Bu)\|_{H^{-1}}.
\end{equation}

\begin{lemma}\label{lem:projection}
For smooth approximations with the fixed ellipticity, half-H\"older
and support bounds, one has
\begin{equation}\label{eq:column}
 \|u\|_{H^1}\le C\sqrt n\|Au\|_{H^{-1}}.
\end{equation}
For every $Y\in H^1$ there is an $L^2$-orthogonal decomposition
$Y=Av+R$, with $v\in H^2$ and $R\in H^1$, such that
\begin{equation}\label{eq:projection-bounds}
 \|v\|_{H^1}\le C\sqrt n\|Y\|_2,\qquad
 \|R\|_{H^1}\le C\sqrt n\|BY\|_{H^{-1}}.
\end{equation}
At fixed $n$, the column estimate and a decomposition $Y=Av+R$
with $v,R\in H^1$ and bounds \eqref{eq:projection-bounds}
pass to the original coefficients.
\end{lemma}

\begin{proof}
First fix a smooth approximation and $n$. The square systems
$\mathcal M_T$ and $\mathcal M_T^*$ are elliptic. Their principal
determinants have absolute value comparable to
$|\xi_x|^4+|\xi_y|^4$. In bounded-geometry charts the usual local
estimate, summed over a uniform cover, gives for either system $D$
and $j=1,2$
\[
 u\in L^2,\quad Du\in H^{j-2}\quad\Longrightarrow\quad
 \|u\|_{H^j}\le C_{n,\mathrm{app}}
                    (\|Du\|_{H^{j-2}}+\|u\|_2).
\]
Only positive-order derivatives of the phase occur. At fixed
parameters the smooth coefficients and their derivatives are
uniformly bounded. Cutoffs with bounded derivatives followed by
smoothing give density of compact smooth tests in $H^1$ and $H^2$.
Hence \eqref{eq:projection-system} holds on $H^1$.

Sobolev duality gives
\[
 \dist_{H^1}((u,v),\ker\mathcal M_T^*)
       \le C\sqrt n\|Au+B^*v\|_{H^{-1}}.
\]
Indeed the functional $\mathcal M_Tw\mapsto\langle w,z\rangle$
extends from its range in $H^{-1}$ with norm
$C\sqrt n\|z\|_{H^{-1}}$, producing an $H^1$ preimage of $z$
under $\mathcal M_T^*$. Subtract that preimage for
$z=Au+B^*v$. An adjoint-kernel element lies in $H^2$ by the
fixed-parameter estimate. There $Au$ and $B^*v$ are orthogonal. Indeed,
$(Au,B^*v)_2=0$ follows from $BA=0$ on compact smooth tests and
$H^2$ density. Thus $Au+B^*v=0$ implies $Au=0$.
The function $e^{-nq}W_0u\in H^1$ then solves the scalar homogeneous
equations. Slice coercivity gives $u=0$. Taking $v=0$ in the
quotient estimate proves \eqref{eq:column}. No estimate for the
second adjoint-kernel component is needed.

The fixed-parameter $H^2$ estimate for $\mathcal M_T^*(v,0)$,
together with \eqref{eq:column}, makes $A:H^2\to L^2$ have
closed range. Project $Y$ onto this range, writing $Y=Av+R$.
Then $A^*R=0$, $BR=BY$, and the fixed-parameter estimate gives
$R\in H^1$. Apply \eqref{eq:projection-system} to $R$ and
\eqref{eq:column} to $v$, using $\|Av\|_2\le\|Y\|_2$.
This proves \eqref{eq:projection-bounds}; no regularity constant
$C_{n,\mathrm{app}}$ enters either bound.

For the passage to rough coefficients, take nonnegative
mollifications $h_j^{(i)}=\varrho_{\epsilon_i}*h_j$ within the fixed
buffers. Their half-H\"older seminorms and supremum norms do not
increase. If $\varepsilon_i=\max_j\|h_j^{(i)}-h_j\|_\infty\to0$,
then, at each fixed $n$, the smoothing formula of
Section~\ref{sec:system} and its differentiated scale give
\[
 \|(W_k^{(i)})^{\pm1}-W_k^{\pm1}\|_{W^{1,\infty}}
       \le C_n\varepsilon_i,\qquad k=0,1,2.
\]
In the weak forms the original conductivities occur without
derivatives. Consequently
\[
 \|A^{(i)}-A\|_{H^1\to H^{-1}}
 +\|B^{(i)}-B\|_{H^1\to H^{-1}}
       \le C_n\varepsilon_i.
\]
Thus \eqref{eq:column} passes to the limit on each $H^1$ test.
If $Y^{(i)}\to Y$ in $H^1$, the uniformly bounded decompositions
have weakly convergent $H^1$ subsequences, giving $Y=Av+R$ in
$H^{-1}$ with \eqref{eq:projection-bounds}. Only this decomposition
and its uniform bounds, not $H^2$ regularity of the limit, are used.
\end{proof}

%% file: rigid.tex
\section{Leading terms and finite solution rows}\label{sec:rigid}

Write \(P_i=-\divg(\gamma_i\nabla)\), and let \(u_i^f\) be its global
solution on \(\B\) with boundary voltage \(f\in H^{1/2}(\partial\B)\).
The conductivities are uniformly positive, half-H\"older continuous,
and equal one on a common outer collar. We construct finite coordinates
for these solutions and prove that exact finite relations between their
values can have only order zero. Section~\ref{sec:scaling} will apply this
fact to limits of the approximate relations from
Section~\ref{sec:noisy}.

The Runge argument uses weak unique continuation for positive scalar
\(C^{0,1/2}_{\mathrm{loc}}\) conductivities: a solution on a connected
open set that vanishes on a nonempty open subset vanishes identically
\cite[Theorem~1.2]{LiuUC}.
For a solution near \(p\), put
\[
 \mathcal V_m^{(i)}(p)
   =\{u:P_iu=0\text{ near }p,\quad
                   u(p+x)=O_u(\abs{x}^m)\}.
\]

\subsection{The local vanishing-order filtration}

Fix \(\alpha_0=2/5\) in this subsection. The coefficients have bounded
\(C^{0,\alpha_0}\) norms on every fixed compact set. Let
\(\mathcal H_m\) denote the real homogeneous harmonic polynomials of
degree $m$ in three variables. The expansion below concerns the first nonzero homogeneous term of a
solution. It does not require higher classical derivatives.

\begin{lemma}\label{lem:rigid-leading}
For each nonnegative integer $m$ and each center $p$ there is a linear map
\[
 \mathcal J_{m,p}^{(i)}:
       \mathcal V_m^{(i)}(p)\longrightarrow\mathcal H_m,
 \qquad
 \ker\mathcal J_{m,p}^{(i)}=\mathcal V_{m+1}^{(i)}(p).
\]
On a fixed buffered ball, bounded solutions in \(\mathcal V_m^{(i)}(p)\)
satisfy, for sufficiently small \(\abs{x}\),
\begin{align}
 \abs{u(p+x)-\mathcal J_{m,p}^{(i)}u(x)}
       &\le C_m\norm{u}_{L^\infty}\abs{x}^{m+\alpha_0},
          \label{eq:rigid-leading-remainder}\\
 \norm{\mathcal J_{m,p}^{(i)}u}_{L^\infty(S^2)}
       &\le C_m\norm{u}_{L^\infty}.
          \label{eq:rigid-leading-bound}
\end{align}
The constants and the allowed radius are uniform for bounded coefficient
classes and fixed buffers, also after rescaling to a unit ball.
In particular $\abs{u(p+x)}\le C_m\norm{u}_{L^\infty}\abs{x}^m$.
\end{lemma}

\begin{proof}
Translate \(p\) to zero and suppress the medium index. Suppose first that
\(\abs{u(x)}\le A\abs{x}^{\nu}\), with \(\nu>0\).
The scaled interior estimate on annuli gives
\(\abs{\nabla u(x)}\le C_\nu A\abs{x}^{\nu-1}\).
Freezing the scalar coefficient at zero yields
\[
 -\Delta u=\divg F,
 \qquad F=(\gamma/\gamma(0)-1)\nabla u,
 \qquad \abs{F(x)}\le C_\nu A\abs{x}^{\nu+\alpha_0-1}.
\]
Multiply \(F\) by a cutoff equal to one on a fixed smaller neighborhood.
The Newtonian potential of its divergence differs from \(u\) by a
harmonic function there. Put \(d=\nu+\alpha_0\), and assume that
\(d\) is not an integer.
The kernel acting on $F$ is a first derivative of the Newtonian kernel.
Its derivatives of order $j$ are bounded by \(C_j\abs{x}^{-2-j}\).
Its Taylor coefficients at zero through degree \(\lfloor d\rfloor\)
are integrable, since their radial bounds are
\(\int_0^1 r^{d-j-1}\dd r<\infty\). Each homogeneous coefficient
is harmonic in the evaluation variable.

Write \(z\) for the evaluation point and \(x\) for the integration
variable. On \(\abs{x}\le2\abs{z}\), scaling bounds both the potential
and its integrated Taylor terms by \(CA\abs{z}^d\). On the complement,
with
\(l=\lceil d\rceil\), the Taylor remainder is bounded by
\[
 CA\abs{z}^l\int_{2\abs{z}}^1r^{d-l-1}\dd r
       \le C A\abs{z}^d.
\]
The harmonic difference has uniformly bounded Taylor coefficients on
a smaller ball, controlled by \(C(A+\norm{u}_{L^\infty})\).
Thus \(u\) has an expansion into homogeneous harmonic terms through
\(\lfloor d\rfloor\), with remainder \(O(\abs{z}^d)\) and the stated
uniform coefficient bounds.

For \(m=0\), set \(\mathcal J_{0,0}u=u(0)\). The interior \(C^1\)
estimate gives the asserted remainder and a uniform linear growth bound
on its kernel. Suppose now that \(m\ge1\) and the uniform order-\(m\)
bound has been established on \(\mathcal V_m\). Apply the preceding
calculation with \(\nu=m\). The order-\(m\) vanishing eliminates every
lower term, and the degree-\(m\) term defines \(\mathcal J_{m,0}\), with
\eqref{eq:rigid-leading-remainder}--\eqref{eq:rigid-leading-bound}.
On the kernel, the growth improves to \(m+\alpha_0\). Repeat the
calculation first with \(\nu=m+\alpha_0\), and then with
\(\nu=m+2\alpha_0\). Since \(2\alpha_0<1<3\alpha_0\), the first
repetition improves the remainder to order \(m+2\alpha_0\) without
introducing a new integer degree. The second allows a degree-\(m+1\)
term and leaves a remainder of order \(m+3\alpha_0>m+1\).
The kernel therefore has a uniform order-\(m+1\) bound. All three
remainder exponents are noninteger, so no logarithmic remainder occurs. Conversely, an order-\(m+1\) solution
has zero degree-\(m\) term. This proves the induction, the kernel assertion, and
all uniform bounds.
\end{proof}

We will also use continuity of the leading term. Suppose coefficients
converge locally uniformly, with uniform ellipticity and
\(C^{0,\alpha_0}\) bounds, solutions converge locally uniformly, and
centers \(p_j\) tend to \(p\). If each solution vanishes to order at
least \(m\) at its center, the uniform order-\(m\) bound of
Lemma~\ref{lem:rigid-leading} passes to the limit. On a sphere of fixed
small radius \(r\), the leading term differs from the rescaled solution by
at most \(Cr^{\alpha_0}\). First take the solution limit with \(r\) fixed,
then let \(r\) decrease to zero. This proves convergence of the leading
homogeneous terms. Caccioppoli's inequality justifies passage to the
weak equation of the limiting coefficient. This argument also proves
closedness of the vanishing-order condition under these convergences.

\subsection{Runge approximation and moving global frames}

\begin{lemma}\label{lem:rigid-runge}
Let \(E\Subset\B\) be a ball. Restrictions of global \(H^1(\B)\)
solutions of \(P_i u=0\) are dense in \(L^2(E)\) among solutions
defined on a neighborhood of \(\overline E\).
\end{lemma}

\begin{proof}
Let \(f\in L^2(E)\) annihilate the restrictions of all global solutions,
and solve \(P_iw=f\mathbf1_E\) in \(\B\), with
\(w\in H^1_0(\B)\). Its conormal trace is zero. To verify this, write
any boundary lift as a global homogeneous solution plus an
\(H^1_0(\B)\) function. On the latter, the energy and source pairings
agree by the weak equation. On the homogeneous solution, the source
pairing vanishes by the assumption on \(f\), and the energy pairing
vanishes because \(w\) is an admissible zero-trace test for that
solution. Their difference, which defines the conormal trace, is
therefore zero.

Extend \(w\) by zero to a slightly larger ball and extend the
coefficient by one. The coefficient already equals one in the outer
collar, so this preserves its half-H\"older regularity. The zero
conormal trace makes the extended equation homogeneous off
\(\overline E\). This exterior is connected and contains the open
region where the extension vanishes. Weak unique continuation gives
\(w=0\) off \(\overline E\), hence \(w|_E\in H^1_0(E)\).

Now let \(u\) solve the homogeneous equation near \(\overline E\).
Test the source equation against \(\eta u\), where \(\eta\) is
compactly supported in that neighborhood and equals one near
\(\overline E\). Since \(w\) is supported in \(\overline E\), this
gives
\[
 \int_E fu=\int_E\gamma_i\nabla w\cdot\nabla u=0.
\]
The last equality uses \(w|_E\in H^1_0(E)\) in the equation for
\(u\). Every annihilator of the global restrictions thus annihilates
these local solutions. Hilbert-space duality proves the density.
\end{proof}

Fix a finite order \(A\) and a center \(p\). Rescale a small ball to
the unit ball and solve the Dirichlet problems with boundary data from
a basis of
\(\mathcal H_0\oplus\cdots\oplus\mathcal H_A\).
The rescaled coefficients tend uniformly to the central constant, with
uniform H\"older bounds. The energy estimate for the difference from
the harmonic polynomial, followed by interior regularity, gives local
uniform convergence to that polynomial. Starting with the constant
solution, cancel normalized lower leading terms successively.
Continuity of the leading terms proved above shows that each surviving
degree-\(j\) matrix tends to the identity on \(\mathcal H_j\).
For a sufficiently small fixed ball, all these matrices are invertible.
Normalizing them gives local frames through degree \(A\).

The resulting triangular coordinates are bounded linear functionals of
the solution in the \(L^2\) norm on a larger buffered ball. This follows
recursively from
\eqref{eq:rigid-leading-bound} and interior boundedness. Apply
Lemma~\ref{lem:rigid-runge} to the finitely many nonconstant local frame
elements, retaining the exact constant solution \(1\).
Sufficiently accurate global approximations preserve the invertibility
of the finite coordinate matrix. After normalization, we obtain global
solutions spanning every successive quotient of the vanishing-order
filtration through degree \(A\) at \(p\).

Keep these global solutions fixed and repeat the triangular cancellation
at nearby centers \(y\). At each step the residual already vanishes to the
required lower order. Continuity of the leading term makes the next
matrix continuous in \(y\), so it remains invertible on a smaller center
neighborhood. In each medium we obtain maps
\[
 U_{j,y}^{(i)}:\mathcal H_j\longrightarrow
       \mathcal V_j^{(i)}(y),\qquad
 \mathcal J_{j,y}^{(i)}U_{j,y}^{(i)}=I,
 \qquad U_{0,y}^{(i)}1=1.
\]
Their values are global solutions. Their coefficients in the fixed
finite global family depend continuously on \(y\). On compact smaller
neighborhoods all these coefficients and inverse matrices are bounded.

Define the triangular coordinates \(\mathcal D_{j,y}^{(i)}u\)
recursively by
\[
 u-\sum_{j=0}^kU_{j,y}^{(i)}\mathcal D_{j,y}^{(i)}u
          \in\mathcal V_{k+1}^{(i)}(y),\qquad 0\le k\le A.
\]
These coordinates are linear in \(u\) and continuous in \(y\). Their
joint kernel through degree \(A\) is exactly \(\mathcal V_{A+1}^{(i)}(y)\).

We need their behavior when both the solution and its center are
rescaled. Suppose first-medium solutions \(v_\varepsilon\) satisfy
\[
 v_\varepsilon(p+\varepsilon z)\longrightarrow V(z)
\]
locally uniformly on fixed $z$-balls, where \(V\) is a harmonic polynomial.
Then for each fixed \(j\),
\begin{equation}\label{eq:rigid-moving-scale}
 \varepsilon^j\mathcal D_{j,p+\varepsilon z_0}^{(1)}
                 v_\varepsilon
       \longrightarrow [V(z_0+\cdot)]_j
\end{equation}
uniformly for \(z_0\) in compact subsets. The bracket denotes the
homogeneous term of degree $j$. The same assertion holds in the second
medium.

We prove this by induction on \(j\). For \(j=0\), it is point
evaluation.
By \eqref{eq:rigid-leading-remainder}, for \(F\in\mathcal H_i\),
\[
 \varepsilon^{-i}
 (U_{i,p+\varepsilon z_0}^{(1)}F)
       (p+\varepsilon z_0+\varepsilon z)
   =F(z)+O(\varepsilon^{\alpha_0}\abs{z}^{i+\alpha_0}\norm F),
\]
uniformly on the fixed center buffer. Assume
\eqref{eq:rigid-moving-scale} below \(j\) and subtract these lower
rescaled frame elements from \(v_\varepsilon\). The resulting
rescaled solution vanishes to order \(j\) at zero and converges locally
uniformly to
\(V(z_0+z)-\sum_{i<j}[V(z_0+\cdot)]_i(z)\).
Its rescaled coefficient converges to a constant, with uniform
H\"older bounds. Continuity of the leading term therefore proves
\eqref{eq:rigid-moving-scale} at \(j\). Uniformity in \(z_0\) follows by
applying this argument to any sequence of centers in the compact set
and then taking a convergent subsequence. The argument uses leading homogeneous terms, without differentiating
a rough solution to higher order.

\subsection{Composition of finite rows}

A row of order $j$ is a linear functional on $\mathcal H_j$.
For instance, $\mathcal D_{0,y}u=u(y)$ and
$\mathcal D_{1,y}u(z)=\nabla u(y)\cdot z$. A relation through
order one would express the value in one medium as the value
in the other plus a linear combination of its first derivatives.

\begin{lemma}\label{lem:rigid-rows}
On an open center neighborhood, choose the preceding global frames
through degree \(2J\). Suppose continuous rows
\(\tau_j,\upsilon_j\in\mathcal H_j^*\), \(0\le j\le J\), with
\(\tau_0=\upsilon_0=1\), satisfy
\begin{equation}\label{eq:rigid-row-identities}
 u_2^f(y)=\sum_{j=0}^J\tau_j(y)\mathcal D_{j,y}^{(1)}u_1^f,
 \qquad
 u_1^f(y)=\sum_{j=0}^J\upsilon_j(y)\mathcal D_{j,y}^{(2)}u_2^f
\end{equation}
for every boundary voltage \(f\) and every center \(y\) in that
neighborhood. Then all positive-order rows vanish, and
\(u_1^f=u_2^f\) there for every \(f\).
\end{lemma}

\begin{proof}
Suppose a positive forward row survives. Choose its largest order \(m\)
and shrink to an open patch where \(\tau_m\) never vanishes. Choose the
largest reverse order \(n\) on this patch and shrink again so that
\(\upsilon_n\) never vanishes. The constant reverse row is one, so this
includes \(n=0\). All higher rows vanish throughout the resulting patch.
Fix a point \(p\) there and represent its top rows by homogeneous
constant-coefficient differential expressions on polynomials:
\[
 \tau_m(p)F=Q_m(\partial)F(0),\qquad
 \upsilon_n(p)H=R_n(\partial)H(0).
\]
Such representatives exist by the coefficient pairing. They are never
applied as differential operators to rough solutions.

Put \(d=m+n\). For any \(H\in\mathcal H_d\), take the global probe
\(u_1^f=U_{d,p}^{(1)}H\). Its leading expansion gives
\(\varepsilon^{-d}u_1^f(p+\varepsilon z)\to H(z)\).
Using \eqref{eq:rigid-moving-scale} in the first relation of
\eqref{eq:rigid-row-identities}, on the whole shrinking neighborhood,
gives locally uniformly
\[
 \varepsilon^{-n}u_2^f(p+\varepsilon z)
       \longrightarrow Q_m(\partial)H(z).
\]
Indeed each lower row has a factor \(\varepsilon^{m-j}\), while the
continuous top row tends to its value at \(p\). The limit is harmonic.
Apply \eqref{eq:rigid-moving-scale} to these second-medium solutions
and use the reverse relation at \(p\), with the same voltage \(f\):
\[
 0=u_1^f(p)
  =\sum_{j=0}^n\varepsilon^{n-j}\upsilon_j(p)
       \bigl[\varepsilon^j\mathcal D_{j,p}^{(2)}
                          (\varepsilon^{-n}u_2^f)\bigr]
  \longrightarrow R_n(\partial)Q_m(\partial)H(0).
\]
Thus the last expression vanishes for every \(H\in\mathcal H_{m+n}\).

Complexify and take \(H(z)=(\zeta\cdot z)^{m+n}\), where
\(\zeta_1^2+\zeta_2^2+\zeta_3^2=0\). Then \(Q_m(\zeta)R_n(\zeta)=0\)
on this cone. The quadratic divides the product: division by the monic
quadratic in \(\zeta_3\) leaves a linear remainder, and evaluation at
its two distinct roots for generic \((\zeta_1,\zeta_2)\) makes both
remainder coefficients zero. The quadratic is irreducible over \(\C\),
since a product of two linear forms has symmetric rank at most two.
It therefore divides one of \(Q_m,R_n\). That differential expression
contains a factor \(\Delta\) and annihilates every harmonic polynomial,
contradicting the nonzero top row.

All positive forward rows therefore vanish. Interchanging the media
proves the same for the reverse rows. Their constant rows give the
asserted equality of global solutions on the neighborhood.
\end{proof}

%% file: noisy.tex
\section{Finite-order comparison with noisy boundary data}\label{sec:noisy}

We now compare solutions vanishing to an arbitrary fixed order. Using
a positive upper bound for the measurement error treats exact and
inexact data in the same construction.

\begin{proposition}\label{prop:noisyflux}
Fix a bounded Lipschitz domain, positive ellipticity bounds, a bound for
the ordinary half-H\"older norms, and the extension and interior buffers.
Let
\[
 0\le\norm{\Lambda_{\gamma_1}-\Lambda_{\gamma_2}}
       _{H^{1/2}(\partial\Omega)\to H^{-1/2}(\partial\Omega)}
       \le\delta,\qquad \delta>0.
\]
Extend the conductivities to an enclosing ball as below, and denote by
\(u_i^f\) their solutions with common trace
\(f\in H^{1/2}(\partial\B)\). There is a constant \(c>0\), independent
of the integer \(d\ge0\) and of \(b\in(0,1/2)\), with the following
property. Put
\[
 N=\lfloor c\log(1/\delta)\rfloor,\qquad r=N^{-b}.
\]
For each fixed \(d\) and \(b\), sufficiently small \(\delta\) gives,
uniformly for $p$ in a fixed compact interior buffer,
\begin{align}
 u_1^f\in\mathcal V_d^{(1)}(p)
 &\quad\Longrightarrow\quad
 |u_2^f(p)|\le C_{d,b}r^{d-52}
                   \norm{f}_{H^{1/2}(\partial\B)},\label{eq:noisy-forward}\\
 u_2^f\in\mathcal V_d^{(2)}(p)
 &\quad\Longrightarrow\quad
 |u_1^f(p)|\le C_{d,b}r^{d-52}
                   \norm{f}_{H^{1/2}(\partial\B)}.\label{eq:noisy-reverse}
\end{align}
The constants are uniform over the fixed coefficient class. The
smallness threshold may depend on $d,b$. Thus any finite collection
of orders is allowed, fixed before $\delta\downarrow0$.
\end{proposition}

Here \(\mathcal V_d^{(i)}(p)\) is the vanishing-order filtration of
Section~\ref{sec:rigid}, defined by \(u(p+x)=O_u(|x|^d)\).
Only the independence of the loss from $d$ will matter.
No classical derivatives of order $d$ are required.

\noindent\emph{Proof of Proposition~\ref{prop:noisyflux}.}
Write \(\norm{f}_\partial=\norm{f}_{H^{1/2}(\partial\B)}\).
Constants without subscripts depend only on the fixed class and
buffers, and may increase. All distances denoted by $s$ below are
physical distances \(d_g(x,y)\). The letter $r$ denotes the Euclidean
radius in the conclusion.

\subsection{Boundary reduction and the free collar}

Fix $p\in\partial\Omega$ and a point $b_0$ in an exterior cone
at distance comparable to $\epsilon$ from both $p$ and $\Omega$.
For the harmonic dipole $F=(x_1-b_{0,1})|x-b_0|^{-3}$,
cone integration and the trace theorem give
\[
 \|\nabla F\|_2\asymp\epsilon^{-3/2},\qquad
 \||x-p|^{1/2}\nabla F\|_2\le C\epsilon^{-1},\qquad
 \|\Tr F\|_{H^{1/2}(\partial\Omega)}^2\le C\epsilon^{-3}.
\]
Let $v_j$ solve the $j$th equation with trace $F$. Subtracting the
constant-coefficient equation with coefficient $\gamma_j(p)$ and
testing by $v_j-F$ gives
$\|\nabla(v_j-F)\|_2\le C\epsilon^{-1}$.
The boundary pairing identity therefore yields
\[
 |\gamma_1(p)-\gamma_2(p)|\|\nabla F\|_2^2
 \le C\delta\epsilon^{-3}+C\epsilon^{-5/2}.
\]
Here the second term includes both the solution errors and the
half-H\"older freezing error. Divide by the dipole energy and let
$\epsilon\downarrow0$ to obtain
\begin{equation}\label{eq:noisy-boundary}
 \norm{\gamma_1-\gamma_2}_{C(\partial\Omega)}\le C\delta.
\end{equation}
This argument uses singular solutions in the spirit of Alessandrini
\cite{Alessandrini}. For the dipole test see Ponce-Vanegas
\cite{Ponce}. Brown \cite{Brown} uses oscillatory solutions for
pointwise boundary determination.

Translate and dilate so that $\overline\Omega$ lies well inside $\B$.
Extend each boundary logarithm to the complement by
$\inf_{z\in\partial\Omega}\{\log\gamma_j(z)+H_0|x-z|^{1/2}\}$,
using a common admissible modulus $H_0$. This formula is nonexpansive
in the supremum norm. Clip to common bounds and multiply by a common
smooth cutoff, one near $\overline\Omega$ and zero near $\partial\B$.
A segment meeting the boundary gives the half-H\"older bound across
it, including bounded complementary components. The extended
conductivities have uniform bounds, differ by at most $C\delta$
outside $\Omega$, and equal one in a fixed free collar.
If a common $C^{0,\alpha}$ bound is available, the same construction
with $H_\alpha|x-z|^\alpha$ preserves this regularity and the
$C\delta$ bound on the exterior difference.

Replace \(u_1^f\) inside \(\Omega\) by the second-medium solution
with its trace there, leaving it unchanged outside. The second-medium
weak residual of the glued function is bounded against any
\(v\in H^1_0(\B)\) by
\(C\delta\norm{f}_\partial\norm{v}_{H^1}\).
The two contributions are the original boundary-map discrepancy and
the exterior coefficient difference. Coercivity gives
\begin{equation}\label{eq:noisy-exterior-solutions}
 \norm{u_1^f-u_2^f}_{H^1(\B\setminus\overline\Omega)}
       \le C\delta\norm{f}_\partial.
\end{equation}
The same argument with identical \(L^2\) sources in free subcollars
and zero outer trace bounds the restricted difference of Dirichlet
inverses by \(C\delta\) in operator norm on \(L^2\).
Write $G_j$ for their symmetric Dirichlet kernels. These have uniformly bounded \(L^2(\B^2)\) norms, since
the Dirichlet eigenvalues satisfy \(\lambda_j\ge c j^{2/3}\)
by comparison with a cube. This use of square summability is specific
to dimensions below four. On separated products each kernel solves
the corresponding homogeneous equation in both variables. We use
interior energy and Schauder estimates \cite[Chapter~8]{GT} there.

On a free-collar product, \(G_1-G_2\) is harmonic in each variable,
including at coincidence, because the delta sources cancel. Replace
evaluation in each variable by harmonic averaging against a smooth
bump of fixed buffered radius. The operator estimate applied to these
two bumps, and then to their derivatives, proves
\begin{equation}\label{eq:noisy-collar-kernels}
 \norm{G_1-G_2}_{C^l(K_1\times K_2)}\le C_l\delta
\end{equation}
for every fixed $l$ and every fixed buffered free compact pair.

\subsection{The modified source and its compatibility equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,font=\footnotesize]
  %---------------- the ball ----------------
  \begin{scope}
   \fill[gray!8] (0,0) circle (2.9);
   \fill[gray!50] (0,0) circle (2.72); \fill[gray!8] (0,0) circle (2.52);   % A
   \fill[gray!28] (0,0) circle (2.22); \fill[gray!8] (0,0) circle (2.08);   % chi
   \fill[gray!28] (0,0) circle (1.92); \fill[gray!8] (0,0) circle (1.80);   % chi_1
   \fill[gray!28] (0,0) circle (1.64); \fill[gray!8] (0,0) circle (1.52);   % theta_0
   \fill[white] (0,0) circle (1.2);
   \fill[pattern=north east lines,pattern color=black!40] (0,0) circle (1.2);
   \draw (0,0) circle (1.2);
   \draw[densely dashed] (0,0) circle (1.36);
   \filldraw[fill=gray!60,draw=black,thick]
      plot[smooth cycle,tension=0.8] coordinates
      {(0.72,0.05) (0.45,0.55) (-0.15,0.62) (-0.7,0.3) (-0.6,-0.35) (-0.05,-0.6) (0.5,-0.45)};
   \node at (0,0) {$\Omega$};
   \draw[very thick] (0,0) circle (2.9);
   \foreach \r/\ang/\y/\t in {
     2.90/60/2.50/{$\partial\B$},
     2.62/46/1.90/{$A$, where the exterior test changes},
     2.15/33/1.30/{$\chi$ joins the two Green functions},
     1.86/21/0.70/{$\chi_1$ changes here},
     1.58/7/0.10/{$\theta_0$ changes here},
     1.36/-16/-0.50/{$\bar g=L^2 dx^2$ inside the dashed circle},
     0.98/-42/-1.10/{extension of the conductivities}}
   {
     \draw[thin] (\ang:\r) -- (3.35,\y);
     \fill (\ang:\r) circle (0.7pt);
     \node[anchor=west,inner sep=2pt] at (3.35,\y) {\t};
   }
   \draw[|<->|,thin] (215:1.2) -- (215:2.9);
   \node[anchor=east,align=right] at (-2.65,-1.85) {free collar\\$\gamma_1=\gamma_2=1$};
   \draw[thin] (-2.61,-1.83) -- (215:2.1);
  \end{scope}
\end{tikzpicture}
\caption{Schematic cross-section of the extended ball. The extension
may differ from one in the hatched region. The transitions of $\theta_0$, $\chi_1$
and $\chi$ are separated by fixed distances within the free collar.
We choose the outer annulus $A$ later, close to $\partial\B$.}
\label{fig:collar}
\end{figure}

Choose nested cutoffs in the free region as in Figure~\ref{fig:collar}. The function \(\theta_0\)
equals one near both logarithmic supports. The function \(\chi_1\)
equals one on a neighborhood of \(\supp\theta_0\). The gluing
cutoff \(\chi\) equals one on a neighborhood of \(\supp\chi_1\).
All three are compactly supported in the ball, and successive
transitions have fixed positive separation. Work first with the
Euclidean operators \(P_x=P^E_{\gamma_1,x}\) and
\(P_y=P^E_{\gamma_2,y}\). Set
\[
 G_0=\chi(x)G_1+(1-\chi(x))G_2,\qquad
 F_x^0=[P_x,\chi](G_1-G_2).
\]
Set $\eta_\rho(s)=\eta(s/\rho)$ for a fixed smooth cutoff $\eta$
equal to zero on $[0,1]$ and one on $[2,\infty)$. Define the cutoff source by
\begin{equation}\label{eq:noisy-modified-source}
 \begin{split}
 U_\rho&=[1-\theta_0(y)(1-\eta_\rho(s))]G_0,\\
 F_\rho=(f_\rho,g_\rho)
   &=\bigl(\chi_1(y)P_xU_\rho,
                    \eta_{\rho/4}(s)P_yU_\rho\bigr).
 \end{split}
\end{equation}
The derivatives in this formula are taken off the diagonal. The
assembled components are then extended by zero near coincidence.
In particular the first component includes \(\chi_1(y)\) before
this extension. In the gluing annulus \(F_x^0\) may be nonzero
arbitrarily close to the diagonal, although it is \(O(\delta)\).
There \(\chi_1(y)=0\) at sufficiently small separation. Elsewhere
with \(s<\rho\), \(P_xU_\rho=(1-\theta_0(y))P_xG_0=0\).
Thus both assembled components vanish near coincidence and introduce
no diagonal distribution. The kernel $U_\rho$ itself retains free
Green poles.

Both source projections lie in a fixed compact interior ball.
Work first off the diagonal. Wherever \(\chi_1(y)\ne1\), the cutoff
\(\theta_0\) vanishes near \(y\) and both equations in \(y\) are
free, so \(P_yU_\rho=0\). Also \(P_yF_x^0=0\) near the free diagonal
in the gluing annulus. Commuting the weak derivatives and using the
zero extensions gives
\begin{equation}\label{eq:noisy-compatibility}
 d_1F_\rho=C_\rho+Q_\delta,\qquad
 C_\rho=-[P_x,\eta_{\rho/4}]P_yU_\rho,\qquad
 Q_\delta=[P_y,\chi_1]F_x^0.
\end{equation}
Indeed the omitted terms are
\((\chi_1-1)P_xP_yU_\rho\) and
\((1-\eta_{\rho/4})P_yP_xU_\rho\), both zero.
The support of \(C_\rho\) satisfies
\[
 \rho/4\le s\le\rho/2,\qquad
 y\in\supp\nabla\theta_0.
\]
Both variables are free there, \(\chi(x)=1\), and \(G_0=G_1\).
The term \(Q_\delta\) is supported in the fixed product of the
disjoint \(\chi\) and \(\chi_1\) transition annuli, with
\(\norm{Q_\delta}_{C^l}\le C_l\delta\).
Outside \(s\le2\rho\) the remaining source mismatch is exactly
\begin{equation}\label{eq:noisy-mismatch}
 d_0G_0-F_\rho=((1-\chi_1)F_x^0,0).
\end{equation}
Its first component is smooth and \(O(\delta)\) in every fixed
derivative norm on compact products by
\eqref{eq:noisy-collar-kernels}. Only its restrictions to such
products will be used.

\subsection{Preparation and uniform weighted bounds}

Choose an interior ball $D$ containing both source projections with
free buffers. In the Dirichlet energy norms on $D$ one has
\begin{equation}\label{eq:noisy-source-norms}
 \begin{split}
 &f_\rho\in H^{-1}(D)_x\widehat\otimes H^1_0(D)_y,\qquad
 g_\rho\in H^1_0(D)_x\widehat\otimes H^{-1}(D)_y,\\
 &\norm{f_\rho}+\norm{g_\rho}
              +\norm{C_\rho}_{H^{-1}(D^2)}\le C\rho^{-20}.
 \end{split}
\end{equation}
Here the first two norms are their respective tensor norms. To see
the stated power, cover the compact separated source region by at
most \(C\rho^{-6}\) product balls of radius comparable to \(\rho\).
Apply Caccioppoli in one variable, then in the other to difference
quotients in the first; the second coefficient is independent of
that first variable. This bounds the mixed energy norm of each
kernel by \(C\rho^{-2}\) times its local \(L^2\) norm.
Put the differentiated rough variable outside in divergence form.
Localization and the product rule use at most three cutoff
derivatives and one kernel derivative in each variable. The bound
\(C\rho^{-6}\norm{G_j}_2\) per product, even summed by the
triangle inequality, costs at most \(C\rho^{-12}\).
For \(C_\rho\), free harmonic evaluation gives
\(\sup|D^aG_1|\le C_a\rho^{-3-|a|}\norm{G_1}_2\).
The commutator in \eqref{eq:noisy-compatibility} costs at most
\(C\rho^{-6}\). These bounds imply
\eqref{eq:noisy-source-norms} and require no
derivative of a rough coefficient.

Solve \((P_x+P_y)W=f_\rho+g_\rho\) on \(D^2\) with zero trace.
In the separate Dirichlet eigenbases, with eigenvalues $l$ and $m$,
\[
 \sum_{l,m}lm|W_{lm}|^2
 \le2\sum_{l,m}\left(\frac m l|(f_\rho)_{lm}|^2
                    +\frac l m|(g_\rho)_{lm}|^2\right).
\]
Thus $W$ belongs to \(H^1_0(D)\widehat\otimes H^1_0(D)\), and
\eqref{eq:noisy-compatibility}, tested on this tensor space, gives
\[
 F_\rho-d_0W=(V,-V),\qquad
 V=(P_x+P_y)^{-1}(C_\rho+Q_\delta)\in H^1_0(D^2).
\]
Multiply $W$ by product cutoffs equal to one on the source projections
and varying in larger free annuli, obtaining \(Z_\rho\). In each
transition slab the joint equation is homogeneous and the coefficient
in the differentiated variable is constant. Difference quotients in
that variable, followed by the joint energy estimate with a fixed
buffer in the other variable, control the full first derivatives of
the commutator. Consequently
\[
 \widetilde F_\rho=F_\rho-d_0Z_\rho\in H^1_c(\B^2)^2,
 \qquad d_1\widetilde F_\rho=C_\rho+Q_\delta.
\]
All preparation norms retain the bound \(C\rho^{-20}\).
Transport the identities to \(\mathcal X\) by the degree changes
of Section~\ref{sec:system}. Their supports are fixed compact sets.

Put $T=\sqrt n$, $\rho=n^{-1/2}$ and $\phi=nq(s)$. The
smoothed-logarithm formula, including differentiation of its scale,
gives the global physical-metric bounds
\[
 \|W_i^{\pm1}\|_\infty\le C,\qquad
 \|W_i^{\pm1}\|_{W^{1,\infty}}\le Cn.
\]
The other degree factors are fixed smooth multipliers. Apply
Lemma~\ref{lem:projection} with these explicit multiplier bounds.

Keep the original rough prepared source fixed and take
\(Y^i=(W_1^i)^{-1}e^{nq}\widetilde F_\rho\) for smooth
approximations indexed by $i$. At each fixed $n$,
\[
 B^iY^i\longrightarrow
 W_2^{-1}e^{nq}(C_\rho+Q_\delta)\quad\hbox{in }H^{-1}.
\]
After taking this limit, a slightly larger cutoff tube contains
\(\supp C_\rho\) and satisfies \(nq=O(1)\). Its exponential
multiplier costs at most \(Cn\) in \(W^{1,\infty}\).
The source cost \(n^{10}\), this multiplier, two degree
multipliers, and the projection loss together cost at most
\(n^{10+1+1+1/2+1}=n^{27/2}\).
The fixed compact \(Q_\delta\) costs \(C\delta e^{C_0n}\), after
absorbing fixed polynomial factors in the exponential. Weak
compactness therefore gives corrections satisfying
\begin{equation}\label{eq:noisy-weighted-correction}
 \begin{split}
 w_n&=Z_{n^{-1/2}}+e^{-nq}W_0v,\qquad
          \norm{e^{nq}w_n}_{H^1}\le e^{C_1n},\\
 R_n&=e^{nq}(F_{n^{-1/2}}-d_0w_n),\qquad
          \norm{R_n}_{H^1}\le Cn^{16}+C\delta e^{C_0n}.
 \end{split}
\end{equation}
The constant \(C_1\) depends only on the fixed data, geometry and preparation supports.
No smooth-approximation regularity constant enters these bounds.
Passing the column estimate to the original coefficients at fixed $n$
and removing its degree multipliers also gives
\begin{equation}\label{eq:noisy-column}
 \norm{v}_{H^1}\le Cn^3
          \norm{(e^{nq}d_0e^{-nq})v}_{H^{-1}}.
\end{equation}

\subsection{Finite truncation and exterior comparison}

Consecutive sources agree outside \(s\le2n^{-1/2}\).
Their weighted difference has polynomial \(H^{-1}\) norm by
\eqref{eq:noisy-source-norms}. Apply \eqref{eq:noisy-column} to
\[
 \begin{split}
 &(e^{nq}d_0e^{-nq})[e^{nq}(w_{n+1}-w_n)]\\
 &\hspace{1em}=e^{nq}(F_{(n+1)^{-1/2}}-F_{n^{-1/2}})
                         +R_n-e^{-q}R_{n+1}.
 \end{split}
\]
Since \(e^{-q}\) is a bounded \(H^1\) multiplier, this yields
\begin{equation}\label{eq:noisy-consecutive}
 \norm{e^{nq}(w_{n+1}-w_n)}_{H^1}
                 \le Cn^{22}+C\delta e^{C_2n}.
\end{equation}
Choose $c$ sufficiently small relative to all fixed exponential
constants below. For \(N=\lfloor c\log(1/\delta)\rfloor\), the
noisy terms and their sums up to $N$ are then \(O(\delta^{1/2})\).
On each fixed compact product, \(q(s)\ge c_K|x-y|^2\), and removal
of the exponential costs at most \(C_Kn e^{-c_Knr^2}\) on
\(|x-y|\ge r\). Telescoping \eqref{eq:noisy-consecutive} gives
\[
 \norm{w_N}_{H^1(\{|x-y|\ge r\}\cap K^2)}
 \le C_K\left(1+\sum_{n\ge n_0}n^{23}e^{-c_Knr^2}\right)
 \le C_Kr^{-48}.
\]
The restriction notation means the integrals of the function and its
existing weak derivatives on the indicated set. Return to Euclidean
degree zero and put \(K_N=G_0-w_N^E\). Separated Green energy
bounds give
\begin{align}
 \norm{K_N}_{H^1(\{|x-y|\ge r\}\cap K^2)}
       &\le C_Kr^{-50},\label{eq:noisy-kernel-size}\\
 \norm{P_xK_N}_{L^2}+\norm{P_yK_N}_{L^2}
       &\le C_K\left(N^{16}e^{-c_KNr^2}
                         +\delta e^{C_3N}\right).
                         \label{eq:noisy-kernel-residual}
\end{align}
The second estimate holds on these separated sets whenever
\(r\ge C_KN^{-1/2}\). It follows from
\eqref{eq:noisy-weighted-correction} and the smooth mismatch
\eqref{eq:noisy-mismatch}. In particular the residuals are actual
\(L^2\) functions there.

Fix $K$ containing the center buffer and coefficient supports. Choose
a fixed free annulus $A$ sufficiently near the ideal boundary that
\(q>C_1+2\) on \((A\times K)\cup(K\times A)\).
Completeness and the linear growth of $q$ at large physical distance
permit this choice. It is made after fixing \(C_1\) and does not
alter the source supports. Equation~\eqref{eq:noisy-weighted-correction}
and the fixed Euclidean conversion give
\begin{equation}\label{eq:noisy-outer-correction}
 \norm{w_N^E}_{H^1((A\times K)\cup(K\times A))}\le C_Ae^{-N}.
\end{equation}
On \(A\times K\), \(G_0=G_2\). On \(K\times A\),
\(G_0-G_1=(1-\chi(x))(G_2-G_1)\), which is \(O(\delta)\)
in the required fixed norms by \eqref{eq:noisy-collar-kernels}.
Thus both exterior comparisons follow without continuation estimates
for an approximate kernel. In the flux calculation below, apply
\eqref{eq:noisy-kernel-size}--\eqref{eq:noisy-kernel-residual} on a
fixed larger compact set containing $K$, $A$, and the intervening region.

\subsection{Weak flux and arbitrary fixed order}

Let \(\zeta_p\) equal one on \(B_{2r}(p)\), vanish outside
\(B_{3r}(p)\), and satisfy \(|\nabla\zeta_p|\le C/r\).
Let \(\zeta_*\) equal one on the inner buffer and vary only in $A$.
For \(y\in B_{r/2}(p)\), set
\[
 T_\zeta(y)=\int\gamma_1(x)
     (u_1^f\nabla_xK_N-K_N\nabla u_1^f)
                       \cdot\nabla\zeta(x)\dd x.
\]
Equations~\eqref{eq:noisy-exterior-solutions} and
\eqref{eq:noisy-outer-correction}, followed by weak Green
representation for \(P_2=-\divg(\gamma_2\nabla)\), give
\[
 \norm{T_{\zeta_*}-u_2^f}_{L^2(B_{r/2}(p))}
                 \le C(\delta+e^{-N})\norm{f}_\partial.
\]
Subtract the two cutoffs before testing the equations. Their
difference vanishes near the excluded tube for every such $y$.
Testing the residual equation by
\((\zeta_*-\zeta_p)u_1^f\) and the homogeneous equation by
\((\zeta_*-\zeta_p)K_N\), and subtracting, yields
\[
 T_{\zeta_*}(y)-T_{\zeta_p}(y)
 =\int(\zeta_*-\zeta_p)u_1^f(P_xK_N)(x,y)\dd x.
\]
These are compactly supported \(H^1\) tests on a separated region
for almost every $y$. Fubini and approximation justify the identity.
Cauchy--Schwarz bounds its \(L^2_y\) norm by
\(C\norm{f}_\partial\) times
\eqref{eq:noisy-kernel-residual}. No surface conormal derivative
of the approximate kernel is required.

If \(u_1^f\in\mathcal V_d^{(1)}(p)\),
Lemma~\ref{lem:rigid-leading}, the buffered solution bound, and the
scaled interior gradient estimate imply on the inner transition
shell
\[
 |u_1^f|\le C_dr^d\norm{f}_\partial,\qquad
 |\nabla u_1^f|\le C_dr^{d-1}\norm{f}_\partial.
\]
Its volume is \(O(r^3)\). The two inner flux terms therefore have
\(L^2_y\) norms at most
\[
 C_dr^{d+1/2}\norm{f}_\partial\norm{\nabla_xK_N}_2,
 \qquad
 C_dr^{d-1/2}\norm{f}_\partial\norm{K_N}_2.
\]
Use \eqref{eq:noisy-kernel-size} and the true second-medium
\(L^2\)-to-point estimate, whose factor on \(B_{r/2}(p)\) is
\(Cr^{-3/2}\). This proves
\begin{equation}\label{eq:noisy-before-scale}
 |u_2^f(p)|\le C_d\left[r^{d-52}
 +r^{-3/2}\left(N^{16}e^{-c_*Nr^2}
               +\delta e^{C_3N}+e^{-N}\right)\right]
                                       \norm{f}_\partial.
\end{equation}
All residual constants are fixed after $A$ has been chosen.

For each fixed \(0<b<1/2\), \(r=N^{-b}\) eventually exceeds
every fixed multiple of \(N^{-1/2}\), and
\(Nr^2=N^{1-2b}\to\infty\). For every fixed $d$, the exponential
\(e^{-c_*N^{1-2b}}\) dominates every required polynomial in $N$.
The choice of $c$ makes the noise term decay exponentially in $N$ as
well. Equation~\eqref{eq:noisy-before-scale} therefore implies
\eqref{eq:noisy-forward}.

For \eqref{eq:noisy-reverse}, transpose the kernel and integrate in $y$
against \(u_2^f\). Use the exterior comparison on \(K\times A\),
the $y$ residual in \eqref{eq:noisy-kernel-residual}, and the
first-medium point estimate. The same shell calculation applies.
This argument uses neither symmetry of \(K_N\) nor equality of the
noisy Green functions. There is no uniform assertion as
\(b\uparrow1/2\), or when $d$ grows with $N$.
\hfill$\square$

\begin{corollary}[The mixed kernel for equal data]\label{lem:kernel}
If the maps agree, there is a real kernel $G\in H^1_{\rm loc}$
off the diagonal with $P_xG=P_yG=0$ there. In a smaller free collar,
$G=G_1$ for exterior $y$ and $G=G_2$ for exterior $x$. On each
compact interior product, $G$ is continuous off the diagonal and
$|G(x,y)|\le C_K|x-y|^{-53}$.
\end{corollary}

\begin{proof}
The extensions now coincide outside $\Omega$. Both $Q_\delta$ and
the mismatch in \eqref{eq:noisy-mismatch} vanish. Thus we can take
the same real corrections for all $N$, with the noise terms deleted.
On every separated compact product the unweighted differences in
\eqref{eq:noisy-consecutive} are summable in $H^1$. Hence
$K_N\to G=G_0-w^E$ locally in $H^1$ off the diagonal, and
\eqref{eq:noisy-kernel-residual} gives both equations.
For $d=|x-y|$ use balls of radius comparable to $d$ about the two
points. Interior evaluation in each variable costs $C_Kd^{-3/2}$
in $L^2$, so \eqref{eq:noisy-kernel-size} gives the asserted power.
Interior estimates in each variable also give continuity.

By \eqref{eq:noisy-weighted-correction}, $w^E=0$ where $q>C_1+1$.
For almost every $y$ beyond the source projections, $P_xw^E=0$
away from $y$, by testing on countably many separated products
with dense test families. This slice vanishes near $\partial\B$,
hence throughout the connected punctured free collar by harmonic
continuation. Extending by zero at $y$ gives a compactly supported
homogeneous solution, zero by the energy identity. Interchanging
variables gives the other assertion since $G_1=G_2$ on free
collar products by \eqref{eq:noisy-collar-kernels}. Continuity off
the diagonal extends the slice identities to every exterior point.
\end{proof}

%% file: scaling.tex
\section{Uniform bounds for the finite solution rows}\label{sec:scaling}

Fix an interior compact set \(K\Subset\mathcal U\Subset\B\), with
\(\mathcal U\) open. We use the extensions and notation of
Proposition~\ref{prop:noisyflux}. For fixed $0<b<1/2$ and any finite
list of integers $d>52$, the same $r=N^{-b}$ gives
\begin{equation}\label{eq:scalingtransfer}
 u_1^f\in\mathcal V_d^{(1)}(p)
 \quad\Longrightarrow\quad
 \abs{u_2^f(p)}\le C_{d,b}r^{d-52}\norm f_\partial,
 \qquad p\in\mathcal U,
\end{equation}
and the analogous estimate with the media exchanged, provided
$\delta>0$ is sufficiently small. Constants may depend on the
coefficient class, $b$, the listed degrees and the interior buffers.

We retain the solution frames \(U_{j,p}^{(i)}\) and coordinates
\(\mathcal D_{j,p}^{(i)}\) from Section~\ref{sec:rigid}. Thus
\(U_{j,p}^{(i)}H\) is a global solution with leading polynomial
\(H\in\mathcal H_j\), and its boundary voltage is
\(\Tr U_{j,p}^{(i)}H\). Define the rows
\[
 b_j(p)H=u_2^{\Tr U_{j,p}^{(1)}H}(p),\qquad
 c_j(p)H=u_1^{\Tr U_{j,p}^{(2)}H}(p).
\]
Their order-zero rows are one. Give \(\mathcal H_j\) the supremum norm
on the unit sphere and the rows the corresponding operator norm.

\begin{proposition}\label{prop:scalingrows}
For every \(0<\lambda<1\) and positive integer $D$, choose an integer
\(J>D\) such that \(J(1-\lambda)>52\). Put $s=r^\lambda$. The set of coefficient pairs and centers in $K$
admits a finite cover by patches with frames through degree $2J$
on which
\[
 \norm{b_j(p)}+\norm{c_j(p)}\le C_j s^j,
 \qquad 1\le j\le J.
\]
On these same patches every boundary voltage satisfies
\begin{equation}\label{eq:scalingrep}
 \begin{aligned}
 u_2^f(p)-u_1^f(p)
   &=\sum_{j=1}^J b_j(p)\mathcal D_{j,p}^{(1)}u_1^f
                      +\mathcal E_{J,p}^{(1)}f,\\
 u_1^f(p)-u_2^f(p)
   &=\sum_{j=1}^J c_j(p)\mathcal D_{j,p}^{(2)}u_2^f
                      +\mathcal E_{J,p}^{(2)}f,\\
 \abs{\mathcal E_{J,p}^{(1)}f}
       +\abs{\mathcal E_{J,p}^{(2)}f}
   &\le C s^{J+1}\norm f_\partial.
 \end{aligned}
\end{equation}
The frames have uniformly bounded boundary norms and the coordinates are
bounded by \(C_j\norm f_\partial\). In particular,
\(\sup_K\abs{u_2^f-u_1^f}\le Cs\norm f_\partial\).
\end{proposition}

\begin{proof}
We first explain uniformity of the frames. At a fixed coefficient and
center, Section~\ref{sec:rigid} supplies a finite collection of boundary
voltages spanning the coordinates through degree \(2J\). For nearby
coefficients keep these voltages fixed and solve their Dirichlet
problems. Uniform convergence of the coefficients gives energy
convergence of the solutions and uniform convergence on interior compact
sets. Normalize the finite family successively in increasing degree.
At each step the residual already belongs to the required vanishing
class, where the leading-term continuity proved in
Lemma~\ref{lem:rigid-leading} applies. The normalization matrices therefore
remain invertible on a neighborhood of the coefficient and center.
Their inverses, the boundary norms of the normalized columns, and the
coordinate norms are bounded on smaller patches.

The bounded coefficient class is compact in the uniform topology after
taking its closure, and its closure retains the stated bounds and
collar. A finite cover of this class and $K$ gives the asserted frame
patches, with larger patches providing fixed buffers. We can consequently
work on one such pair of patches and prove estimates on a smaller one.
Throughout this proof the frames through all orders considered are the
same finite normalized families. Their bounds need not be effective or
uniform as the number of degrees increases. Thus no quantitative Runge estimate is needed.

Subtract the frame expansion through degree $k$ from \(u_1^f\).
The residual is a global solution in
\(\mathcal V_{k+1}^{(1)}(p)\), and its boundary norm is at most
\(C_k\norm f_\partial\). For \(k+1>52\),
\eqref{eq:scalingtransfer} gives
\begin{equation}\label{eq:scalingraw}
 u_2^f(p)=u_1^f(p)+
       \sum_{j=1}^k b_j(p)\mathcal D_{j,p}^{(1)}u_1^f
       +O(r^{k+1-52})\norm f_\partial.
\end{equation}
There is an exchanged identity. Moreover, directly applying
\eqref{eq:scalingtransfer} to a normalized frame column gives
\begin{equation}\label{eq:scalinghigh}
 \norm{b_j(p)}+\norm{c_j(p)}\le C_j r^{j-52}
 \qquad (52<j\le2J).
\end{equation}

We shall also use the moving-coordinate limit in
\eqref{eq:rigid-moving-scale} for varying coefficients. In its scaled
form, if \(\rho_i\to0\) and actual solutions satisfy
\(\rho_i^{-m}v_i(p_i+\rho_i y)\to V(y)\) locally uniformly, with $V$ a
harmonic polynomial, then
\begin{equation}\label{eq:scalingmoving}
 \rho_i^{j-m}\mathcal D_{j,p_i+\rho_i y}^{(a)}v_i
       \longrightarrow [V(y+\cdot)]_j,
 \qquad 0\le j\le2J,
\end{equation}
uniformly on compact $y$-sets. Here \(a\in\{1,2\}\) specifies the medium.
The proof is the same finite induction as in Section~\ref{sec:rigid}.
Scaled normalized columns converge to their homogeneous polynomials by
the uniform leading-term remainder. After subtracting lower columns,
the residual is a bounded solution in the next vanishing class, so
leading-term continuity gives the next coordinate. The argument also
bounds the scaled coordinates whenever the scaled solutions are locally
bounded. It uses no high classical derivatives of the solutions.
Only qualitative convergence is needed here. Section~\ref{sec:differential}
will prove a rate by an additional potential estimate.

Define, on the current patch,
\[
 \mathcal R(p)=\max_{1\le j\le J}
       \bigl\{\norm{b_j(p)}^{1/j},\norm{c_j(p)}^{1/j}\bigr\}.
\]
First, \(\mathcal R\to0\) uniformly on smaller patches as \(r\to0\).
Otherwise pass to uniformly convergent coefficients and convergent
centers in a fixed frame patch. The finite families of boundary voltages
are fixed on this patch, and their normalized combinations converge in
\(H^{1/2}(\partial\B)\). Energy convergence and interior compactness,
followed by the successive leading-term construction, therefore give
local uniform convergence of the evaluation rows and of the coordinates
of each convergent family of global probes.

For any fixed boundary voltage, pass to the limit in
\eqref{eq:scalingraw} with \(k=J\), and in its exchanged relation.
The remainder tends to zero since \(J+1>52\). These are the exact
identities \eqref{eq:rigid-row-identities} for the limiting pair on the
whole center neighborhood, for every voltage. In particular they hold
for the limiting normalized frame probes through degree \(2J\).
Lemma~\ref{lem:rigid-rows} makes all positive limiting rows zero,
contradicting the selected nonzero row. Compactness proves uniform
smallness. No equality of the limiting coefficients is used.

Suppose now that \(\mathcal R\le Cr^\lambda\) fails. There is a sequence
\(r_i\to0\) and starting points in a smaller buffered patch at which
\(\mathcal R_i/r_i^\lambda\to\infty\). Choose integers \(n_i\to\infty\)
so slowly that \(n_i\sup\mathcal R_i\to0\) on a larger patch. Whenever
a point within distance \(n_i\mathcal R_i(p)\) has value exceeding
\(2\mathcal R_i(p)\), replace $p$ by that point. The values more than
double, so this procedure stops. The total displacement is at most
\(2n_i\sup\mathcal R_i\), and therefore stays inside the larger patch.
At the final centers \(p_i\), put \(\rho_i=\mathcal R_i(p_i)\). We have
\begin{equation}\label{eq:scalingselection}
 \frac{\rho_i}{r_i^\lambda}\longrightarrow\infty,
 \qquad
 \mathcal R_i(p_i+\rho_i y)\le2\rho_i
       \quad (\abs y\le n_i).
\end{equation}
At least one of the rows through degree $J$ has normalized norm one at
the origin. Passing to a subsequence fixes its degree and direction.

For \(J<j\le2J\), \eqref{eq:scalinghigh} implies, uniformly on fixed
scaled balls,
\[
 \rho_i^{-j}\bigl(\norm{b_j}+\norm{c_j}\bigr)
 \le C_j\left(\frac{r_i^\lambda}{\rho_i}\right)^j
           r_i^{j(1-\lambda)-52}\longrightarrow0.
\]
Also, for every \(0\le m\le2J\), the remainder of
\eqref{eq:scalingraw} with \(k=2J\), divided by \(\rho_i^m\), tends to
zero. Indeed,
\[
 \frac{r_i^{2J+1-52}}{\rho_i^m}
 =\left(\frac{r_i^\lambda}{\rho_i}\right)^m
       r_i^{2J+1-52-\lambda m}\longrightarrow0,
\]
because the last exponent is at least
\(2J(1-\lambda)+1-52>0\).

For a basis polynomial \(H\in\mathcal H_m\), \(0\le m\le2J\), use
the voltage \(f_i=\Tr U_{m,p_i}^{(1)}H\). These voltages have uniformly
bounded norms, and
\[
 \rho_i^{-m}u_1^{f_i}(p_i+\rho_i y)\longrightarrow H(y).
\]
In \eqref{eq:scalingraw}, the term of degree $j$ after this rescaling is
\[
 \bigl(\rho_i^{-j}b_j(p_i+\rho_i y)\bigr)
 \bigl(\rho_i^{j-m}\mathcal D_{j,p_i+\rho_i y}^{(1)}u_1^{f_i}\bigr).
\]
The first factor is bounded for \(j\le J\) by
\eqref{eq:scalingselection} and tends to zero for \(j>J\).
The second is bounded by \eqref{eq:scalingmoving}. Thus the scaled
second-medium solutions are bounded on every fixed ball. Interior
compactness gives an entire harmonic limit \(V_H\). Take one subsequence
for these finitely many probes and for the exchanged probes. The limits
are harmonic because the rescaled scalar coefficients converge locally
uniformly to positive constants.

The normalized rows through degree $J$ have constant limits. To prove
this, induct on \(m=1,\ldots,J\). Suppose the lower forward rows have
constant limits \(B_j\). For a degree-$m$ probe, coordinates above $m$ tend
to zero and its degree-$m$ coordinate tends to $H$. The value of its
normalized $m$th row on $H$ therefore converges locally uniformly to
\[
 V_H(y)-H(y)-\sum_{j=1}^{m-1}B_j[H(y+\cdot)]_j.
\]
This is harmonic on all of \(\R^3\) and bounded by
\(2^m\norm H\), because the normalized row has that bound on expanding
balls. Liouville's theorem makes it constant. Performing this argument
on a basis proves convergence of the row to a constant functional
\(B_m\). The same induction gives reverse limits \(C_m\). Set
\(B_0=C_0=1\). For every homogeneous harmonic $H$ of degree at most
\(2J\), the forward limit is consequently the harmonic polynomial
\[
 V_H=P_BH,\qquad
 (P_BH)(y)=\sum_{j=0}^J B_j[H(y+\cdot)]_j.
\]
Define \(P_C\) in the same way.

Apply the exchanged identity \eqref{eq:scalingraw}, through degree
\(2J\), at \(p_i\) to these same boundary voltages. After division by
\(\rho_i^m\), its error vanishes, the rows above $J$ disappear, and
\eqref{eq:scalingmoving} applies to the second-medium limit \(P_BH\).
We obtain
\[
 (P_CP_BH)(0)=H(0),\qquad H\in\mathcal H_m,\quad 0\le m\le2J.
\]
Complexify and fix \(\zeta\in\C^3\) with \(\zeta\cdot\zeta=0\).
Testing \(H(y)=(\zeta\cdot y)^m\) shows that
\[
 \left(\sum_{j=0}^J
       \frac{B_j[(\zeta\cdot y)^j]}{j!}t^j\right)
 \left(\sum_{j=0}^J
       \frac{C_j[(\zeta\cdot y)^j]}{j!}t^j\right)=1.
\]
Indeed the coefficient of \(t^m\) is
\((P_CP_BH)(0)/m!\), and the product has degree at most \(2J\).
Both factors have constant term one, so each is constant. Null powers
span every homogeneous harmonic space, as follows also from the null
cone argument in Section~\ref{sec:rigid}. All positive \(B_j,C_j\)
therefore vanish. This contradicts the normalized row of norm one at
the origin in \eqref{eq:scalingselection}.

We have proved \(\mathcal R\le Cr^\lambda\) uniformly on each smaller
patch, and the finite cover makes the bound uniform over $K$ and the
coefficient class. This gives the asserted row estimates. Finally use
\eqref{eq:scalingraw} with \(k=J\). Since
\((J+1)(1-\lambda)>52\), its remainder is bounded by
\(Cs^{J+1}\norm f_\partial\), giving \eqref{eq:scalingrep}.
The coordinate bounds and the finite sum of the positive row bounds
give the stated solution estimate.
\end{proof}

%% file: differential.tex
\section{A logarithmic estimate for the conductivity}\label{sec:differential}

Recovering the conductivity from the solution difference alone would
incur a loss through gradient interpolation. We instead use solutions
whose leading terms are powers of the same linear form. Their equations
eliminate the transfer rows successively and retain the stronger power.

\subsection{Choose the scale of an oscillation}

\noindent\emph{Proof of Theorem~\ref{thm:logstability}.}
It suffices to treat $0<\beta<\alpha<1$. For the uniform norm
take a small positive $\beta$, and for Lipschitz conductivities
take $\alpha$ just below one. The strict inequality for $\theta$
allows both choices. The a priori bound suffices when $\delta$ is bounded away from
zero. We may thus take the positive upper bound $\delta$ as small
as needed. Apply Proposition~\ref{prop:noisyflux}, using the
common $\alpha$-H\"older modulus in the exterior extension. The resulting
coefficients on $\B$ have a fixed free outer collar and retain the
half-H\"older bounds. Choose the compact center sets to contain the
nonfree region and a fixed neighborhood of it.

Fix $0<b<1/2$ and $0<\lambda<1$. Put $N=\lfloor c\log(1/\delta)\rfloor$, $r=N^{-b}$ as in Proposition~\ref{prop:noisyflux}, and $s=r^\lambda$. Set $\kappa=\gamma_2/\gamma_1$ and $A=[\kappa]_{C^{0,\beta}(\overline\B)}$.
Since $\kappa=1$ on the collar, $A$ controls $\|\kappa-1\|_\infty$.
We will show
\begin{equation}\label{diff:target}
            A\le C r^\sigma\qquad (0<\sigma<\lambda(\alpha-\beta)).
\end{equation}
Given $0<\theta<(\alpha-\beta)/2$, first take $b<1/2$ and
$\lambda<1$ close enough to their upper limits that
$b\lambda(\alpha-\beta)>\theta$. Then choose
$\theta/b<\sigma<\lambda(\alpha-\beta)$. Since $N$ is comparable to
$\log(1/\delta)$, \eqref{diff:target} gives the asserted norm estimate
after multiplication by $\gamma_1$ and restriction to $\Omega$.

Suppose along a sequence with $\delta\to0$ that $A/r^\sigma\to\infty$. Suppress sequence indices. Choose $p,p+R\omega$ in the closed ball with $|\omega|=1$ and
\[
     |\kappa(p+R\omega)-\kappa(p)|\ge A R^\beta/2.
\]
Since $\kappa=1$ throughout the common free collar, at least one endpoint lies outside it. Call this endpoint $p$. Put $a=A R^\beta$. The common H\"older bound gives
\begin{equation}\label{diff:scale}
  R\ge c A^{1/(\alpha-\beta)},\qquad
  \frac sR\le C r^{\lambda-\sigma/(\alpha-\beta)},\qquad
  \frac{s R^{\alpha-1}}a
       \le C s A^{-1/(\alpha-\beta)}\longrightarrow0 .
\end{equation}
Choose a positive integer $D$ satisfying
\[
 D\left(\lambda-\frac{\sigma}{\alpha-\beta}\right)
       >\frac{\sigma\alpha}{\alpha-\beta}.
\]
Since $a\ge c r^{\sigma\alpha/(\alpha-\beta)}$, this ensures
$(s/R)^D/a\to0$. Next choose $J>D$ with $J(1-\lambda)>52$ and apply
Proposition~\ref{prop:scalingrows} to both media. All these degrees are
fixed before $\delta$ tends to zero.
In particular $|u_2^f-u_1^f|\le Cs\|f\|_{H^{1/2}(\partial\B)}$
on the buffered compact sets. At the limiting coefficients and centers one can use a single pair of patches after passing to a subsequence.

First $R\to0$. Otherwise $(\kappa-1)/A$ has a nonconstant uniform subsequential limit $Q$ which is zero on the collar. Pass also to uniform limits of the conductivities. For each fixed voltage $f$, the solution $u_1^f$ converges in energy to the corresponding limiting first solution $u_*^f$. The function $w=(u_2^f-u_1^f)/A$ tends locally uniformly to zero on the compact region of interest since $s/A\to0$, and
\[
   \divg(\gamma_2\nabla w)
       =-\divg\bigl(((\kappa-1)/A)\gamma_1\nabla u_1^f\bigr).
\]
The interior energy inequality bounds $\nabla w$ locally in $L^2$, with weak limit zero. Thus $\divg(Q V)=0$ for every limiting first flux $V=\gamma_{1,*}\nabla u_*^f$.

To see why $Q$ must be constant, use three independent such fluxes on each sufficiently small ball, given by Lemma~\ref{lem:rigid-runge} and the subsequent construction.
Write $V_i$ for these divergence-free rows. On a smaller ball $E$ with center $x$ and average $Q_E$, freezing the rows gives
\[
 V_i(x)\cdot\nabla Q
     =\divg\bigl((V_i(x)-V_i)(Q-Q_E)\bigr).
\]
Invert the constant matrix and test the gradient equation against a
vector field in $H^1_0(E)$ with divergence $Q-Q_E$ and gradient norm at
most $C\|Q-Q_E\|_2$. The Bogovskii right inverse supplies this field.
Its gradient bound on balls is independent of the radius by scaling
\cite{Duran}. This yields
\[
  \|Q-Q_E\|_2\le C(\operatorname{rad} E)^\alpha\|Q-Q_E\|_2 .
\]
Hence $Q$ is locally constant, contrary to its nonconstant limit and collar values. This proves the assertion about $R$.

Pass to a subsequence with $\omega\to\omega_*$. On expanding balls the functions
\[
        Q_R(y)=\frac{\kappa(p+Ry)-\kappa(p)}{a \kappa(p)}
\]
have locally uniform H\"older bounds of exponent $\beta$ and size at most $C|y|^\beta$. A locally uniform limit $Q$ satisfies $Q(0)=0$ and $|Q(\omega_*)|\ge c>0$.

\subsection{The moving coordinates to one further order}

For $1\le d\le D$ let $H_d$ be a homogeneous harmonic polynomial of
degree $d$. Take the first solution $U_{d,p}^{(1)}H_d$ and call its boundary
trace $f$. Its norm is uniformly bounded for fixed $H_d$. To distinguish
the different probes, write on the $y$ scale
\[
 v_{d,R}(y)=R^{-d}u_1^f(p+Ry),\qquad
 w_{d,R}(y)=R^{-d}(u_2^f-u_1^f)(p+Ry).
\]
Then $v_{d,R}=H_d+O(R^\alpha)$ on fixed balls. Indeed, use
Lemma~\ref{lem:rigid-leading} for the uniform integer-order bound and
repeat its potential calculation with $\nu=d$ and the actual exponent
$\alpha$. The nonintegral remainder order is $d+\alpha$.

We claim the following quantitative form of the moving-coordinate limit.
\begin{equation}\label{diff:coordinates}
  R^{j-d}\mathcal D^{(1)}_{j,p+Ry} u_1^f
       =[H_d(y+\cdot)]_j+O(R^\alpha),\qquad 0\le j\le J ,
\end{equation}
where brackets select the homogeneous term of the indicated degree. All estimates here and below are on arbitrary fixed $y$-balls. To prove this, first note that each normalized column of order $j$, in coordinates $p+Ry+Rz$ and divided by $R^j$, agrees with its leading polynomial to $O(R^\alpha)$ on bounded $z$-balls. At degree zero the assertion is just evaluation. Inductively subtract the columns of degrees below $j$ in scaled coordinates. The resulting solution agrees to $O(R^\alpha)$ with the translated comparison polynomial stripped of those lower terms. Both vanish through degree $j-1$ at $z=0$.

The scaled coefficient has H\"older seminorm $O(R^\alpha)$. The uniform
order-$j$ bound and the annular gradient estimate show that the frozen
right side for the residual solution is the divergence of a field
bounded by $CR^\alpha |z|^{j+\alpha-1}$ near zero. With a fixed cutoff,
its Newtonian potential is $O(R^\alpha)$ on a fixed smaller ball.
For each degree $l\le j$, the corresponding coefficient is bounded by
\[
 C R^\alpha\int_0^1 t^{j+\alpha-l-1}\dd t=O(R^\alpha).
\]
After subtracting that potential, the harmonic difference from the
comparison polynomial has sup norm $O(R^\alpha)$, so its degree-$j$
coefficient has the same bound. This proves
\eqref{diff:coordinates}, including when $j>d$.

\subsection{Eliminating the rows in distributions}

Extend the solution frames, coordinate maps and rows by complex
linearity. Only the polynomial probes will be complex.

Fix $\zeta\in\C^3$ with $\zeta\cdot\zeta=0$, with the complex bilinear dot product, and now use
\[
       H_j(z)=(\zeta\cdot z)^j/j!,\qquad H_0=1.
\]
With the same rows $b_j$ for all probes, set $B_{j,R}(y)=b_j(p+Ry)[H_j]/(aR^j)$. Then
\begin{equation}\label{diff:rows}
  w_{d,R}=O(s/R),\qquad
  w_{d,R}/a=\sum_{j=1}^d B_{j,R}H_{d-j}+o(1),\qquad B_{D,R}=o(1).
\end{equation}
Indeed, the row factors before division by $a$ are bounded by
$C(s/R)^j$. On every fixed compact $y$-set $K$, the error $E_{d,R}$ in
the second relation satisfies
\[
 \|E_{d,R}\|_{L^\infty(K)}
 \le C_K\left(\frac{sR^{\alpha-1}}a+
                    \frac{s^{J+1}}{aR^d}\right)\longrightarrow0.
\]
The first term comes from \eqref{diff:coordinates} and tends to zero
by \eqref{diff:scale}. The second is at most
\[
 \frac{(s/R)^D}{a}\,s^{J+1-D}R^{D-d}\longrightarrow0.
\]
Also $|B_{D,R}|\le C(s/R)^D/a\to0$. The lower rows after division
by $a$ need not be bounded.

Subtract $\kappa(p)$ times the first-medium equation and use
$\gamma_2(p)=\kappa(p)\gamma_1(p)$. The constant part of the contrast
therefore contributes zero, and the exact difference equation in $y$ is
\[
 \divg\left(\frac{\gamma_2(p+Ry)}{\gamma_2(p)}\nabla w_{d,R}\right)
   =-a\divg\left(Q_R\,\frac{\gamma_1(p+Ry)}{\gamma_1(p)}\nabla v_{d,R}\right).
\]
On nested fixed balls the interior energy inequality gives
$\|\nabla w_{d,R}\|_2=O(s/R+a)$. After division by $a$, replacing
the left coefficient by one produces an error in $H^{-1}_{\mathrm{loc}}$
bounded by
\[
 C R^\alpha\left(\frac{s}{aR}+1\right)\longrightarrow0
\]
by \eqref{diff:scale}. Since $v_{d,R}\to H_d$ locally in $C^1$ by
interior compactness, and $Q_R$ is locally bounded, we obtain
\[
       \Delta\sum_{j=1}^d B_{j,R} H_{d-j}
                  +H_{d-1}\,\zeta\cdot\nabla Q_R=o(1)
\]
in distributions. Put $D_\zeta=\zeta\cdot\nabla$. Expanding the Laplacian gives the triangular equations
\[
 \Delta B_{1,R}+D_\zeta Q_R=o(1),\qquad
 \Delta B_{j,R}+2D_\zeta B_{j-1,R}=o(1)\quad(2\le j\le D).
\]
Indeed the preceding degree-$d$ equation is the sum of the first $d$ left sides multiplied respectively by $H_{d-1},\ldots,H_0$. This step only multiplies distributions by fixed polynomials.

We can now differentiate any fixed number of times without bounds on the individual rows. Eliminating successively gives
\[
 \Delta^D B_{D,R}=(-1)^D 2^{D-1} D_\zeta^D Q_R+o(1).
\]
The left side tends to zero in distributions because $B_{D,R}\to0$
locally uniformly. Thus $D_\zeta^D Q=0$. Apply the argument to the two null
vectors $(1,i,0)$ and $(0,1,i)$ on the same subsequence, with the same
fixed $D$. Since $Q(y)=O(|y|^\beta)$, it is tempered. The two symbols
have no common real zero except zero, so $\widehat Q$ is supported
at the origin. A distribution supported at one point is a finite sum
of derivatives of a point mass, so $Q$ is a polynomial. Its sublinear
growth makes it constant, contradicting the selected oscillation.
This proves \eqref{diff:target} and the theorem. The constants may
deteriorate as $\theta$ approaches $(\alpha-\beta)/2$. The limiting
exponent is not asserted.
\hfill$\square$

%% file: geometry.tex
\section{Geometry and scalar coercivity}\label{sec:geometry}

It remains to prove Proposition~\ref{prop:product}. We first
establish the geometric bounds needed for the free equations. Near
the diagonal, the main step is to absorb the two rough coefficients
without losing the gain from curvature. At positive separation
we can work on each patch separately.

We return to the notation of Section~\ref{sec:system}. Fix $L\ge2$.
The function $\chi_\infty\in C^\infty(\overline{\B})$
satisfies $0\le\chi_\infty\le1$, vanishes on a neighborhood of the entire rough
buffer, and equals one near $\partial\B$. Recall that
\[
 b=\frac{2}{1-|x|^2},\qquad
 f=\exp(1+L^2|x|^2),\qquad a=b e^f,\qquad
 \lambda=L+\chi_\infty b,\qquad k=\frac{\lambda}{a}.
\]
Write $\psi=\log a$. Covariant norms refer to $g$ unless specified.
Constants $C_L$ and bounded-geometry bounds may depend on $L$ and the
fixed cutoff; independence of $L$ is stated explicitly.

\begin{proposition}\label{geom:metric}
The metrics $g=a^2 dx^2$ and $\bar g=\lambda^2dx^2$ are complete and have
bounded geometry for each fixed $L$. The metric $g$ is simply connected
and has strictly pinched negative sectional curvature. For every
Euclidean two-plane $P$, put
$s=|\operatorname{proj}_P x|^2$ and
$t=|\operatorname{proj}_{P^\perp}x|^2$. Its sectional curvature is
\begin{equation}\label{geom:curvature}
 -a^2 K_g(P)=b^2+4L^2f+4L^4fs
                 +(4bL^2f+4L^4f^2)t.
\end{equation}
In particular,
\begin{equation}\label{geom:weighted-curvature}
 K_g(P)\le-\frac12 k^2.
\end{equation}
The functions $k$ and $k^{-1}$ are bounded, with bounded covariant
derivatives of every order, for each fixed $L$. The same assertion holds
using $\bar g$ derivatives. Moreover,
\begin{equation}\label{geom:lambda-comparison}
 \lambda\le L+b\le C\lambda,
\end{equation}
where $C$ depends only on the fixed buffer, and $\bar g=L^2dx^2$ on its
prescribed flat region.
\end{proposition}

\begin{proof}
For a conformal metric $e^{2\psi}dx^2$, its sectional curvature on a plane
with Euclidean orthonormal basis $v_1,v_2$ is
\[
 e^{-2\psi}\left(-\Hess_E\psi(v_1,v_1)-\Hess_E\psi(v_2,v_2)
 +|d\psi(v_1)|^2+|d\psi(v_2)|^2-|\nabla_E\psi|^2\right).
\]
Direct differentiation gives
\[
 \nabla_E\psi=(b+2L^2f)x,\qquad
 \Hess_E\psi=(b+2L^2f)I+(b^2+4L^4f)x\otimes x.
\]
Consequently the negative curvature numerator is
\[
 2b+4L^2f+(b^2+4L^4f)s+(b+2L^2f)^2t.
\]
Using $s+t=|x|^2$ and $2b+b^2|x|^2=b^2$ yields
\eqref{geom:curvature}. Since $f\ge1$,
\[
 -a^2K_g(P)\ge b^2+4L^2f
       \ge\frac12(L+b)^2\ge\frac12\lambda^2.
\]
This proves \eqref{geom:weighted-curvature} uniformly in $L$.
Relative to the hyperbolic metric $g_0=b^2dx^2$, the conformal factors
are $e^f$ and
\[
 v=\frac{\lambda}{b}=\frac L2(1-|x|^2)+\chi_\infty.
\]
For fixed $L$, both extend smoothly and positively to $\overline\B$
($v=1$ at the boundary), so equivalence to $g_0$ gives completeness.
The global $g_0$-orthonormal frame $E_i=b^{-1}\partial_i$ satisfies
\[
 [E_i,E_j]=-x_iE_j+x_jE_i.
\]
Its connection coefficients and their frame derivatives are bounded,
as are all frame derivatives of smooth functions on $\overline\B$.
Thus the frames $e^{-f}E_i$ and $v^{-1}E_i$ have bounded connection
coefficients of every order. This bounds the curvature derivatives,
$k=ve^{-f}$, and $k^{-1}$ in both metrics. Positive derivatives of
$\psi$ are bounded because $E_i\log b=x_i$.

Cartan--Hadamard gives infinite injectivity radius for $g$. For
$\bar g$, fixed-radius hyperbolic normal charts have uniformly
elliptic coefficients with bounded derivatives. The geodesic equation
makes its endpoint map uniformly close in $C^1$ to its differential at
zero on a small tangent ball, hence injective there. Uniform ellipticity
keeps competing short curves inside the larger chart. The resulting
minimizing normal charts give a positive injectivity radius.

The positive infimum of $k$, \eqref{geom:weighted-curvature}, and the
curvature bounds give strict pinching at fixed $L$. On the compact set
where $\chi_\infty\ne1$, boundedness of $b$ and $\lambda\ge L\ge2$
give $L+b\le(1+\frac12\sup b)\lambda$; elsewhere equality holds.
This proves \eqref{geom:lambda-comparison}.
\end{proof}

\begin{proposition}\label{geom:gaps}
For every $u\in C_c^\infty(\B)$,
\begin{equation}\label{geom:weighted-gap}
 \int_\B|\nabla_g u|^2\dd v_g
 \ge\frac38\int_\B k^2|u|^2\dd v_g.
\end{equation}
Put $\mathbf b=\frac12\nabla_g\psi$ and
$V_g=|\mathbf b|^2-\divg_g\mathbf b$. Then
\begin{equation}\label{geom:free-conjugation}
 P^g_1=-\Delta_g+V_g
     =a^{-5/2}(-\Delta_E)a^{1/2},\qquad V_g=-w,
\end{equation}
where
\begin{align}\label{geom:w-formula}
 a^2w={}&\frac34b^2+3L^2f
   +2L^4f|x|^2+bL^2f|x|^2+L^4f^2|x|^2.
\end{align}
The operator $P^g_1$ has a positive spectral gap at each fixed $L$.
More precisely, with $f_{\max}=e^{1+L^2}$,
\begin{equation}\label{geom:physical-gap}
 \langle P^g_1u,u\rangle
 =\int_\B|\nabla_g u+\mathbf b u|^2\dd v_g
 \ge\frac14e^{-2f_{\max}}\|u\|_{L^2(g)}^2.
\end{equation}
Its form controls the full $H^1(g)$ norm with a positive constant
depending on $L$. The same fixed-$L$ coercivity holds for the form
with a uniformly positive bounded scalar factor $\gamma$ multiplying
the integrand.
\end{proposition}

\begin{proof}
Completing the square gives
\[
 \int|\nabla_g u|^2\dd v_g
 \ge\int(\divg_g\mathbf b-|\mathbf b|^2)|u|^2\dd v_g.
\]
In dimension three the quantity on the right is $w|u|^2$, with
\[
 w=a^{-2}\left(\frac12\Delta_E\psi
                          +\frac14|\nabla_E\psi|^2\right).
\]
Substitution of the derivatives used above proves
\eqref{geom:w-formula}. In particular,
\[
 a^2w\ge\frac34b^2+3L^2f
       \ge\frac38(L+b)^2\ge\frac38\lambda^2,
\]
which proves \eqref{geom:weighted-gap}. Expansion of the square, or
direct differentiation of $a^{1/2}u$, proves
\eqref{geom:free-conjugation} and the equality in
\eqref{geom:physical-gap}.

For the full operator, whose potential is negative, put $v=a^{1/2}u$.
Its form is $\int_\B|\nabla_Ev|^2\dd x$. The field $Z=\frac12 bx$ satisfies
\[
 \divg_E Z-|Z|^2=b+\frac14b^2.
\]
Another completion of the square therefore yields
\[
 \int_\B|\nabla_Ev|^2\dd x
 \ge\frac14\int_\B b^2|v|^2\dd x
 \ge\frac14e^{-2f_{\max}}\int_\B a^2|v|^2\dd x.
\]
The last integral is $\|u\|_{L^2(g)}^2$. This proves
\eqref{geom:physical-gap}. Since $w$ is bounded at fixed $L$,
\[
 \|\nabla_g u\|_2^2
 =\langle P^g_1u,u\rangle+\int w|u|^2\dd v_g
 \le C_L\langle P^g_1u,u\rangle.
\]
This proves full form coercivity. Multiplication of the squared
integrand by $\gamma\ge c>0$ preserves it. Density extends these
inequalities to their form domains.
\end{proof}

\begin{remark}\label{geom:gap-distinction}
The numerical constant in \eqref{geom:weighted-gap} is a bound for the
ordinary gradient energy. A uniform weighted lower bound for
$P^g_1$ would instead imply
$\int|\nabla_Ev|^2\ge c\int\lambda^2|v|^2$ with $c$ independent of
$L$. A fixed nonzero test $v$ supported in the flat buffer contradicts
that assertion as $L$ tends to infinity. The fixed-$L$ gap
\eqref{geom:physical-gap} is sufficient for scalar inversion.
\end{remark}

We also need distance-derivative bounds independent of endpoint
separation.

\begin{lemma}\label{geom:distance}
Let $(M,g)$ be complete and simply connected, with
$-B^2\le K_g\le-A^2<0$, and with all covariant curvature derivatives
bounded. For every $\delta>0$ and every integer $m\ge1$,
\begin{equation}\label{geom:distance-bound}
 \sup_{d_g(x,y)\ge\delta}
   |\nabla_{g\oplus g}^m d_g(x,y)|\le C_{m,\delta}.
\end{equation}
The constants depend only on the indicated geometry and $\delta$,
not on the length of the joining geodesic. Arbitrary mixed endpoint
derivatives are included.
\end{lemma}

\begin{proof}
Fix a unit-speed joining geodesic $c$ of length $R\ge\delta$ and extend
it to the real line. In a parallel orthonormal normal frame define
Fermi coordinates
\[
 F(s,z)=\exp_{c(s)}\left(\sum_{j=1}^{\dim M-1}z_jE_j(s)\right).
\]
On a uniform tube $|z|<\rho$, the pulled-back metric and inverse have
uniform ellipticity and bounded derivatives, independently of $R$.
Indeed, differentiating the normal exponential map gives Jacobi
systems with bounded coefficients and initial data on segments of
length at most $\rho$. Fixed-length ODE estimates bound their
solutions; the differential is an isometry at $z=0$, giving inverse
bounds after shrinking $\rho$. Uniqueness of nearest-point projection
onto a complete geodesic in a Hadamard manifold excludes identifications.

The normal Dirichlet Jacobi operator on $[0,R]$, expressed in that
frame, is
\[
 H_Rv=-v''+W(s)v,\qquad
 W=-\operatorname{Rm}(\,\cdot\,,\dot c)\dot c,
 \qquad A^2I\le W\le B^2I.
\]
For any fixed $0<\alpha<1$ it has the uniform inverse estimate
\begin{equation}\label{geom:jacobi-inverse}
 \|H_R^{-1}f\|_{C^{2,\alpha}([0,R])}
       \le C_{\delta,\alpha}\|f\|_{C^{0,\alpha}([0,R])}.
\end{equation}
At a positive maximum of $|v|$, pairing the equation with $v/|v|$
gives $A^2\|v\|_\infty\le\|f\|_\infty$. Interior and boundary
estimates on intervals of length $\ell=\min(1,\delta/4)$ then give
\eqref{geom:jacobi-inverse}: pairs separated by at most $\ell/2$
satisfy the local H\"older bound, and more distant pairs have quotient
at most $2(\ell/2)^{-\alpha}$ times the sup norm. Thus the global
norm uses the supremum, not the sum, of local norms. Existence follows
from positivity of the Dirichlet form and one-dimensional regularity.

To avoid the tangential Jacobi operator, whose inverse is not uniform
in $R$, prescribe the longitudinal parametrization. Write nearby
endpoints as $F(\sigma_0,\zeta_0)$ and
$F(R+\sigma_1,\zeta_1)$. Choose two disjoint end cutoffs $\chi_0,\chi_1$
of fixed width at most $\min(1,\delta/4)$, equal to one at their
respective endpoints. Set
\[
 s_\vartheta(t)=t+\chi_0(t)\sigma_0+\chi_1(t)\sigma_1,
 \qquad h_\vartheta(t)=\chi_0(t)\zeta_0+\chi_1(t)\zeta_1,
\]
where $\vartheta$ collects the endpoint parameters. Seek the joining
curve in the form
\[
 C_\vartheta(t)=F(s_\vartheta(t),h_\vartheta(t)+v_\vartheta(t)),
 \qquad v_\vartheta(0)=v_\vartheta(R)=0.
\]
For uniformly small $\vartheta$, we have $s_\vartheta'>1/2$. If
$G=F^*g$, the length integrand for the normal graph $u$ is
\[
 \left(G_{00}(s_\vartheta,u)(s_\vartheta')^2
 +2G_{0j}(s_\vartheta,u)s_\vartheta'u_j'
 +G_{ij}(s_\vartheta,u)u_i'u_j'\right)^{1/2}.
\]
Its Euler--Lagrange expression in $u=h_\vartheta+v$ defines a smooth
map from a fixed small $C^{2,\alpha}$ ball with zero endpoint values
to $C^{0,\alpha}$. All derivatives of this map have bounds independent
of $R$, since the expression is local and its speed denominator stays
positive. At $(v,\vartheta)=(0,0)$ the derivative in $v$ is $H_R$,
by the second variation of length on normal fields.

By \eqref{geom:jacobi-inverse}, the quantitative implicit function
theorem gives an $R$-independent parameter neighborhood. Shrink it
until $\|H_R^{-1}(D_v\mathcal F_R-H_R)\|<1/2$, where
$\mathcal F_R(v,\vartheta)=0$ is the graph equation. The inverse of
$D_v\mathcal F_R$ is then uniformly bounded, and
\[
 D_v\mathcal F_R\,\partial_{\vartheta}v
             =-\partial_{\vartheta}\mathcal F_R.
\]
At higher orders the same inverse acts on expressions involving only
lower parameter derivatives and bounded derivatives of $\mathcal F_R$.
Induction bounds every parameter derivative in $C^{2,\alpha}$,
without a factor of $R$: all norms are sup or H\"older norms and the
endpoint cutoffs have fixed width.

The normal Euler--Lagrange equation makes the curve an unparametrized
geodesic: its normal acceleration annihilates the transverse graph
directions, which together with its tangent span the tangent space.
Hadamard uniqueness identifies it with the minimizing geodesic and
keeps the perturbed geodesic in the tube.

The endpoint unit tangents $T_0,T_1$ have uniformly bounded parameter
derivatives. First variation gives
\[
 dr=-g(T_0,dx)+g(T_1,dy).
\]
Thus all positive distance derivatives are bounded in endpoint charts;
bounded metric derivatives convert these to \eqref{geom:distance-bound}.
\end{proof}

\begin{corollary}\label{geom:phase-regularity}
For the metric $g$ of Proposition~\ref{geom:metric}, the distance
$r=d_g(x,y)$ satisfies \eqref{geom:distance-bound} at each fixed $L$.
There is also a fixed $\rho_L>0$ such that $r^2$ is smooth with
uniformly bounded covariant derivatives on $r<\rho_L$. The midpoint
map
\[
 (p,z)\longmapsto(\exp_p(z/2),\exp_p(-z/2))
\]
and its inverse have uniform derivative bounds of every fixed order
on a sufficiently small such tube, in bounded-geometry frames.
If the positive derivatives of $q$ are bounded on
$[\delta/2,\infty)$, all positive covariant derivatives of $q(r)$
are bounded on $r\ge\delta$. These statements remain valid with
$\bar g$ in place of $g$ in the derivative norms, with constants
allowed to depend on $L$ and $\delta$.
\end{corollary}

\begin{proof}
Lemma~\ref{geom:distance} gives the off-diagonal assertion, uniformly
in distance but only at fixed $L$. On a short tube, fixed-length Jacobi
estimates bound the exponential maps. The midpoint differential at
zero is $(v,w)\mapsto(v+w/2,v-w/2)$, so its inverse has uniform local
bounds on a smaller tube. Geodesic uniqueness gives the inverse
throughout that tube, where $r^2=|z|_g^2$. Apply the chain rule to
$q(r)$. Finally, Proposition~\ref{geom:metric} bounds the metric
comparison $\bar g=k^2g$, the connection difference and all its
derivatives at fixed $L$, transferring every tensor bound.
\end{proof}

%% file: strong.tex
\section{The strong estimate near the diagonal}\label{sec:strong}

We work on smooth compactly supported pairs in a tube where
$q(r)=r^2/2$, using product $g$-volume until the midpoint change of
variables. Write $\mu=T^2$. Constants $C,c>0$ are numerical; shrinking
the tube and increasing $T$ at fixed $L$ will absorb all geometric
errors without changing the leading constant.

Identify the endpoint tangent spaces by parallel transport along their
connecting geodesic. Put $e=\nabla_xr$, so that $\nabla_yr=-e$ after this
identification, and write
\[
 D_\pm=\nabla_x\pm\nabla_y,\qquad
 \mathsf P=\diag(I-e\otimes e,I-e\otimes e),\qquad
 J_0=\diag(I,-I).
\]
Here $J_0$ is a tangent-space involution, distinct from the positive
operator $J$ below; expressions involving $e$ extend as quadratic
forms across the diagonal. In weighted norms, $k=k(p)$ at the midpoint.

For the free scalar operator put
\[
 A_j=e^\phi(-\Delta_j+V_g(x_j))e^{-\phi},\qquad
 Q=\frac{A_x^*+A_y^*}{2},\qquad
 R=\frac{A_x^*-A_y^*}{2}.
\]
Set $u_x=(U+V)/\sqrt2$, $u_y=(U-V)/\sqrt2$, negate the second output,
and divide both outputs by $\sqrt2$. Denote the resulting variable
system by $L_\gamma$; its free version is
\[
 L_0(U,V)=(QU+RV,R^*U-Q^*V).
\]
The smooth degree factors are one throughout the enlarged tube and
therefore do not change this operator.

\begin{proposition}\label{prop:str-physical}
There are $\delta_L>0$ and $T_L<\infty$ such that, for $T\ge T_L$
and pairs supported in $r<\delta_L$,
\begin{equation}\label{eq:strong}
\begin{split}
 \norm{L_0(U,V)}^2\ge c\bigg[&
 \sum_{w=U,V}\bigl(\norm{Qw}^2+\norm{Rw}^2\bigr)
 +T^2\norm{D_+U}^2+T^2\norm{kU}^2
 +T^2\norm{kr\mathsf P\nabla U}^2\\
 &+T^2\norm{\nabla V}^2+T^4\norm{V}^2
                         +T^6\norm{rV}^2\bigg].
\end{split}
\end{equation}
The constant $c$ is independent of $L$.
\end{proposition}

\begin{proof}
Set
\[
\begin{gathered}
 P=\Delta_x+\Delta_y,\quad D=\Delta_x-\Delta_y,
 \quad H=\Hess\phi,\quad X=\nabla\phi\cdot\nabla,
 \quad Y=J_0\nabla\phi\cdot\nabla,\\
 W=\abs{\nabla\phi}^2=2\mu^2r^2,\quad
 \omega=P\phi,\quad\eta=D\phi,\quad
 Z=X+\omega/2,\quad Z_-=Y+\eta/2,\\
 q_0=\tfrac12(V_g(x)+V_g(y)),\qquad
 v_0=\tfrac12(V_g(x)-V_g(y)).
\end{gathered}
\]
Both $Z$ and $Z_-$ are skew-adjoint. Direct conjugation gives
\[
 Q=-\tfrac12(P+W)-Z+q_0,\qquad
 R=-\tfrac12D-Z_-+v_0.
\]
In particular the term $-\eta/2$ is retained. Expanding the squared norm
of the pair gives
\begin{equation}\label{eq:str-square}
\begin{split}
 \norm{L_0(U,V)}^2={}&
 \sum_{w=U,V}\bigl(\norm{Qw}^2+\norm{Rw}^2\bigr)
 +\langle[R,R^*]U,U\rangle+\langle[Q,Q^*]V,V\rangle\\
 &-2\operatorname{Re}\langle[Q,R^*]U,V\rangle.
\end{split}
\end{equation}

The positive commutators in this identity use two geometric bounds.
Section~\ref{sec:geometry} gives numerical $c_0>0$ such that
\begin{equation}\label{eq:str-gap}
 \operatorname{Sec}_g\le-c_0k^2,
 \qquad
 \int\abs{\nabla_g h}^2\dd v_g
       \ge c_0\int k^2\abs{h}^2\dd v_g
       \quad(h\in C_c^\infty(\B)).
\end{equation}
Write $k_-=\inf k>0$ and $k_+=\sup k<\infty$. The constants in
\eqref{eq:str-gap} are independent of both; the scalar bound concerns
gradient energy, not $P^g_1$. Bounded relative derivatives of $k$ allow
us to choose the tube so that $k(p)/2\le k\le2k(p)$ along each
segment and $rk_+\le1$. Curvature and potential derivatives are
bounded at fixed $L$.

The transverse index form dominates the constant-curvature model
$-\kappa^2=-c_0k(p)^2/4$. Its endpoint matrix for $r^2/2$ has diagonal
$r\kappa\coth(r\kappa)$, off-diagonal $-r\kappa/\sinh(r\kappa)$,
and eigenvalues $r\kappa\tanh(r\kappa/2)$,
$r\kappa\coth(r\kappa/2)$. For $r\kappa\le1$ these are at least
$cr^2\kappa^2$, $2+cr^2\kappa^2$. The radial block is Euclidean, so
\begin{equation}\label{eq:str-hessian-lower}
 H\ge\mu
 \begin{pmatrix}I&-I\\-I&I\end{pmatrix}
                         +c\mu k(p)^2r^2\mathsf P.
\end{equation}
The integral Jacobi equation also gives, on a possibly smaller tube,
\[
 H=\mu\begin{pmatrix}I&-I\\-I&I\end{pmatrix}
                 +O_L(\mu r^2),\qquad \norm{H}_{\mathrm{op}}\le C\mu.
\]
The error annihilates the radial directions in either slot exactly.
Relative radial motion and simultaneous geodesic motion give
\begin{equation}\label{eq:str-radial-identities}
 H\nabla\phi=2\mu\nabla\phi,\qquad
 HJ_0\nabla\phi=0,\qquad W=4\mu\phi.
\end{equation}

For the weighted mass, use midpoint coordinates
$(x,y)=(\exp_p(z/2),\exp_p(-z/2))$ with volume $j\,\dd v_g\dd z$.
Jacobi estimates give $j=1+O_L(r^2)$,
$\nabla_{\rm hor}\log j=O_L(r^2)$ and horizontal endpoint velocities
$(v,v)+O_L(r^2)v$, with transverse errors and antisymmetric part
$O_L(r^3)v$. Thus
\[
 \abs{\nabla_{\mathrm{hor}}U}
 \le C\abs{D_+U}+C_Lr^2\abs{\mathsf P\nabla U}.
\]
Apply the scalar inequality in \eqref{eq:str-gap} to
$h(p)=(\int\abs{U(p,z)}^2j(p,z)\dd z)^{1/2}$.
Differentiating this fiber norm, with a regularization at its zeros,
and using Cauchy--Schwarz yields
\[
 c_0\norm{kU}^2\le
 C\norm{D_+U}^2+C_L\delta_L^2\norm{r\mathsf P\nabla U}^2
                         +C_L\delta_L^4\norm{U}^2.
\]
The density derivative contributes to the last error. Choose
$C_L\delta_L^4/k_-^2\le c_0/2$ and
$C_L\delta_L^2/k_-^2\le1$ to absorb it and obtain
\begin{equation}\label{eq:str-center-mass}
 \norm{kU}^2\le C\bigl(\norm{D_+U}^2+
                                  \norm{kr\mathsf P\nabla U}^2\bigr).
\end{equation}
The commutators, including all multiplication terms, are
\begin{align}
 [R,R^*]&=-2\divg(J_0HJ_0\nabla)-\tfrac12D\eta-2Yv_0,
                                                    \label{eq:str-rr}\\
 [Q,Q^*]&=-2\divg(H\nabla)
       +2H(\nabla\phi,\nabla\phi)-\tfrac12P\omega-2Xq_0,
                                                    \label{eq:str-qq}\\
 [Q,R^*]&=4\mu R-2\divg(E\nabla)
                    -\tfrac12P\eta-2Xv_0-4\mu v_0,
 \qquad E=\operatorname{sym}(J_0H)-\mu J_0.
                                                    \label{eq:str-qr}
\end{align}
For a vector field $B$, integration by parts gives
\[
 [P,B\cdot\nabla+\tfrac12\divg B]
 =2\divg(\operatorname{sym}(\nabla B)\nabla)
                              +\tfrac12P\divg B.
\]
This and its parallel-$J_0$ version give \eqref{eq:str-qq} and
\eqref{eq:str-rr}. For \eqref{eq:str-qr}, use $[P,D]=0$ to get
$[P,Z_-]=[D,Z]$, and \eqref{eq:str-radial-identities} to get
$[Z,Z_-]=2\mu Z_-$ and $[W,D]/4=-2\mu Z_-$. The Laplacian--potential
commutators cancel since $\nabla v_0=J_0\nabla q_0$, leaving $-2Xv_0$.

The multiplication remainders vanish to higher order at the diagonal.
The endpoint Laplacians of $r^2/2$ have common constant
term $3$ and common quadratic term
$-\Ric_p(z,z)/3$, by the Taylor expansion of the Jacobi equation.
Their difference is odd in $z$. Thus
\[
 \eta=O_L(\mu r^3),\qquad
 D\eta=O_L(\mu r^2),\qquad P\eta=O_L(\mu r).
\]
For the middle bound, $D$ has only mixed horizontal--vertical
second derivatives at $z=0$; its pure second-order coefficients are
$O_L(r)$ and its first-order coefficients are bounded. Applied to the
smooth cubic remainder this gives $O_L(\mu r^2)$. Also
\[
 Yv_0=O_L(\mu r^2),\quad
 Xv_0=O_L(\mu r),\quad
 E=O_L(\mu r^2),\quad E=\mathsf P E\mathsf P.
\]
Combining \eqref{eq:str-hessian-lower}, \eqref{eq:str-center-mass},
and \eqref{eq:str-rr}, and shrinking the tube to absorb
$C_L\mu r^2\abs U^2$, gives
\begin{equation}\label{eq:str-u-reserve}
 \langle[R,R^*]U,U\rangle
 \ge c\mu\bigl(\norm{D_+U}^2+\norm{kU}^2+
                                    \norm{kr\mathsf P\nabla U}^2\bigr).
\end{equation}

To retain mass for the mixed term, put $p_r=\mu r$ and
$B_V=\|D_-V\|^2+4\|p_rV\|^2$.
Nonpositive curvature gives $\omega\ge6\mu$, and expanding
$\|(D_-+2p_re)V\|^2=B_V-2\int\omega|V|^2$ gives
$B_V\ge12\mu\|V\|^2$.
Equations~\eqref{eq:str-hessian-lower},
\eqref{eq:str-radial-identities}, and \eqref{eq:str-qq} imply
\[
 \langle[Q,Q^*]V,V\rangle\ge2\mu B_V-C_L\mu\norm V^2.
\]
The real pairing with $Q$ is
\[
 2\operatorname{Re}\langle QV,V\rangle
   =\norm{\nabla V}^2-2\norm{p_rV}^2
                                      +2\int q_0\abs V^2.
\]
Multiply this equality by $\mu/10$ and use
\[
 \frac{\mu}{5}\abs{\langle QV,V\rangle}
       \le\frac1{10}\norm{QV}^2+\frac1{10}\mu^2\norm V^2.
\]
Allocate $19\mu B_V/10$ to the oscillator mass and retain
$\mu B_V/10$. Increasing $T$ absorbs the fixed potential and the
$C_L\mu$ multiplication error. The preceding three inequalities give
\begin{equation}\label{eq:str-v-reserve}
 \norm{QV}^2+\langle[Q,Q^*]V,V\rangle
 \ge21\mu^2\norm V^2+\tfrac12\norm{QV}^2
          +\tfrac1{20}\mu\bigl(\norm{\nabla V}^2+
                                          \norm{p_rV}^2\bigr).
\end{equation}

The leading mixed term in \eqref{eq:str-qr} costs at most
\[
 8\mu\abs{\langle RU,V\rangle}
 \le\frac9{10}\norm{RU}^2+\frac{160}{9}\mu^2\norm V^2.
\]
The remaining mass margin is $21-160/9>3$. The transverse remainder
costs $C_L\mu\int r^2|\mathsf P\nabla U||\mathsf P\nabla V|$.
Absorbing its $U$ factor in \eqref{eq:str-u-reserve} leaves
$C_L\delta_L^2k_-^{-2}\mu\|\nabla V\|^2$, absorbed in
\eqref{eq:str-v-reserve} by shrinking the tube. Similarly,
$C_L\mu\int r|U||V|$ costs a small part of $\mu\|kU\|^2$ and
$C_{L,\delta_L}\mu\|V\|^2$, absorbed by the $\mu^2$ margin for large $T$.
Explicitly, fix a numerical fraction $\varepsilon_*>0$ smaller than
the positive coefficients in \eqref{eq:str-u-reserve} and
\eqref{eq:str-v-reserve}. At fixed $L$, impose the Jacobi and
comparability restrictions and make every
$C_L\delta_L^2/k_-^2,C_L\delta_L^4/k_-^2$ smaller than
$\varepsilon_*$. Then take $T^2\ge C_{L,\delta_L}/\varepsilon_*$.
The retained coefficients are numerical fractions of the positive
terms, including $21-160/9$.
Substitution in \eqref{eq:str-square} proves
\eqref{eq:strong} with a numerical constant.
\end{proof}

\begin{lemma}\label{lem:str-recovery}
After decreasing $\delta_L$ and increasing $T_L$ if necessary, every
pair in Proposition~\ref{prop:str-physical} satisfies
\begin{equation}\label{eq:str-recovered}
 \norm{(k/T)\nabla^2u}+T\norm{kr\nabla u}
 +T^3\norm{kr^2u}+\norm{k\nabla u}+T^2\norm{kr u}
                                      \le C\norm{L_0u}.
\end{equation}
\end{lemma}

\begin{proof}
First let $w$ be a scalar test. Put $P_0=-P$,
$K=P_0+W$ and $H_0=2Q-2q_0=P_0-W-2Z$. Expanding the two squares gives
\[
 \norm{Kw}^2-\norm{H_0w}^2
 =4\operatorname{Re}\langle P_0w,Ww\rangle-4\norm{Zw}^2
                  +2\langle[P_0-W,Z]w,w\rangle.
\]
The first two terms on the right equal
\[
 4\int\bigl(W\abs{\nabla w}^2-\abs{Xw}^2\bigr)
       +\int(-2PW+2X\omega+\omega^2)\abs w^2.
\]
The derivative cancellation is exact,
\[
 W\abs{\nabla w}^2-\abs{Xw}^2
     =W\abs{\mathsf P\nabla w}^2
                              +p_r^2\abs{e\cdot D_+w}^2.
\]
Moreover $\omega=\mu(6+O_L(r^2))$, $PW=4\mu\omega$, and
$X\omega=O_L(\mu^2r^2)$. Hence the displayed multiplication term
has size at most $C\mu^2$ on a sufficiently small tube. The commutator
is \eqref{eq:str-qq} with the potential removed. Its quadratic form is
bounded above by
$C\mu\langle Kw,w\rangle+C_L\mu\norm w^2$.
Absorb the first term by a small multiple of $\norm{Kw}^2$ and
$C\mu^2\norm w^2$. Taking $T$ large also absorbs the fixed potential.
This proves
\begin{equation}\label{eq:str-scalar-K}
 \norm{Kw}\le C\bigl(\norm{Qw}+
   \mu\norm{r\mathsf P\nabla w}+\mu\norm{rD_+w}+
                                                  \mu\norm w\bigr).
\end{equation}
Its constant is independent of $L$, after these tube and $T$ choices.

Expanding $K$ once more gives
\[
 \norm{Kw}^2=\norm{P_0w}^2+\norm{Ww}^2
             +2\int W\abs{\nabla w}^2-\int(PW)\abs w^2.
\]
The integrated Bochner identity bounds $\norm{\nabla^2w}$ by
$C(\norm{P_0w}+C_L\norm w)$, using
$\norm{\nabla w}^2\le\norm{P_0w}\norm w$ to handle the bounded
Ricci tensor. Thus, for large $T$,
\[
 \norm{\nabla^2w}+\mu\norm{r\nabla w}
      +\mu^2\norm{r^2w}+\sqrt\mu\norm{\nabla w}
      +\mu^{3/2}\norm{rw}
              \le C\bigl(\norm{Kw}+\mu\norm w\bigr).
\]
The last two terms follow by Cauchy--Schwarz.

Apply this estimate and \eqref{eq:str-scalar-K} to $w=k(p)U$ and
divide by $T$. The vector field $X$ changes the relative radius while
fixing the midpoint, so $Xk(p)=0$. Therefore
\[
 [Q,k]U=-\langle\nabla k,\nabla U\rangle-\tfrac12(Pk)U.
\]
The product-rule errors cost $C_L/T$ times the recovered weighted
first derivative and mass, and are absorbed for large $T$. The two
$r$-weighted terms additionally cost $C_L\delta_LT\|kU\|$, with
numerical coefficient after shrinking $\delta_L$. Equation
\eqref{eq:strong}, $\sup(kr)\le c$ and $T\ge\sup k$ control the
remaining terms. Apply the same argument to $k(p)V$, using its
stronger derivative and mass bounds, to obtain \eqref{eq:str-recovered}.
\end{proof}

In midpoint coordinates choose the global $g$-orthonormal frame
$E_i=a^{-1}\partial_{p_i}$ and write
\[
 H_i=E_i-\omega_{ij}^{\ell}(p)t_j\partial_{t_\ell},
 \qquad t=Tz,
\]
where $\omega_{ij}^{\ell}$ are its connection coefficients. These are
the horizontal lifts without a scalar density correction. Metric
compatibility makes their vertical parts rotations, which commute with
\[
 N=\frac{-\Delta_t+\abs t^2-3}{2}.
\]
Here and below $N$ is the oscillator number operator and $n$ will
denote its shifts. The scalar truncation of Section~\ref{sec:noisy}
no longer enters. The midpoint pullback of product volume is
\[
 \rho(p,z)\dd v_{\bar g}(p)\dd z,\qquad
 \rho(p,z)=k(p)^{-3}j(p,z),\quad j=1+O_L(r^2).
\]
Use the unitary map
\[
 (\mathcal U_Tw)(p,t)
 =T^{-3/2}\rho(p,t/T)^{1/2}
                 w(\exp_p(t/(2T)),\exp_p(-t/(2T))).
\]
We retain $L_0$ for its unitary conjugate. The leading transformed
horizontal derivative is
\[
 \mathcal H_i=H_i+\tfrac32E_i\log k
       =k(\bar E_i+\Gamma_i),\qquad
 \bar E_i=\lambda^{-1}\partial_{p_i},\qquad
 \Gamma_i=-k^{-1}\omega_{ij}^{\ell}t_j\partial_{t_\ell}
                                  +\tfrac32\bar E_i\log k.
\]
The remaining correction is $-H_i\log j/2=O_L(r^2)$.
Each $\Gamma_i$ commutes with $N$ and has number-block norm
$C_L(1+N)$, also after fixed-order base derivatives.

\begin{proposition}\label{prop:str-inputs}
Let
\[
\begin{gathered}
 n_{\mathrm{in}}=4+N+\diag(0,1),\qquad
 n_{\mathrm{out}}=4+N+\diag(2,-1),\qquad
 S=(1-\Delta_{\bar g})^{1/2},\\
 B_0=n+S+T^{-2}S^2,\qquad
 J=n+\frac{S^2}{S+Mn}+c_L T^{-2}S^2.
\end{gathered}
\]
The base operator acts at fixed $t$, so it strongly commutes with $n$.
There exist $0<c_L\le1$ and $M_L<\infty$ such that, for
$M\ge M_L$ and sufficiently large $T$, the two strong bounds are
\begin{equation}\label{eq:strongB}
 T\norm{B_{0,\mathrm{in}}u}\le C_L\norm{L_0u},
 \qquad
 T\norm{kJ_{\mathrm{in}}u}\le C\norm{L_0u}.
\end{equation}
The second constant is independent of $L$ and $M$. The first constant
and the initial supporting tube can be fixed before $M$ is chosen.
\end{proposition}

\begin{proof}
Normal derivatives have numerical principal endpoint coefficients,
with derivatives bounded by $C_L$, and $\partial_z\log j=O_L(r)$.
Thus \eqref{eq:str-recovered}, \eqref{eq:strong} and the definition
of $N$ give
\begin{equation}\label{eq:str-number-horizontal}
 T\norm{kn_{\mathrm{in}}u}
       +T\sum_i\norm{\mathcal H_i u}\le C\norm{L_0u}.
\end{equation}
Here the horizontal Jacobi error $TO_L(r^2)\nabla u$ is absorbed by
$T\|kr\nabla u\|$ on a smaller tube, using $k_->0$, and the density
error by $T\|ku\|$. The base scalar term in $\mathcal H_i$ is retained.

Since $k_->0$ and $\bar E_i=k^{-1}\mathcal H_i-\Gamma_i$, this
controls both $n_{\rm in}u$ and $Su$ with constant $C_L$. Two base
derivatives at fixed $t$ equal those at fixed $z$ followed by dilation;
their endpoint coefficients and derivatives are bounded on the tube.
Thus \eqref{eq:str-recovered} controls $T^{-1}S^2u$ with constant
$C_L$, proving the first bound in \eqref{eq:strongB} before $M$ is chosen.

For the numerical bound, we need the base commutator estimates
for a multiplier $h$ and a first-order field $B$ with bounded smooth
coefficients and derivatives:
\begin{equation}\label{eq:str-base-commutators}
 \norm{[S,h]w}\le C_{L,h}\norm w,\qquad
 \norm{[S,B]w}\le C_{L,B}\norm{Sw}.
\end{equation}
Integration by parts, elliptic estimates, duality and interpolation give
\[
 \norm{S^{-1/2}[S^2,h]S^{-1/2}}\le C_{L,h},\qquad
 \norm{S^{-1/2}[S^2,B]S^{-3/2}}\le C_{L,B}.
\]
On a smooth core solve the Sylvester identity by
\[
 [S,A]=\int_0^\infty e^{-sS}[S^2,A]e^{-sS}\dd s.
\]
The identity
$\int_0^\infty\norm{S^q e^{-sS}w}^2\dd s
=\norm{S^{q-1/2}w}^2/2$ and Cauchy--Schwarz in the pairing prove
\eqref{eq:str-base-commutators}. These fixed-geometry constants do not enter the leading coercivity bound.

Put $P_M=S(S+Mn)^{-1}$. Since $n\ge3$, this is a contraction and
$nP_M\le S/M$. The exact spectral identity
\[
 \norm{Sw}^2=\norm w^2+\sum_i\norm{\bar E_iw}^2
\]
applied to $kP_Mu$, together with
\eqref{eq:str-base-commutators}, gives
\[
 \norm{kSP_Mu}\le
 C\sum_i\norm{k\bar E_iP_Mu}+\frac{C_L}{M}\norm{Su}.
\]
For $B=k\bar E_i$, which commutes with $n$, the exact rational identity is
\[
 [B,P_M]=Mn(S+Mn)^{-1}[B,S](S+Mn)^{-1}.
\]
Its norm on $u$ is at most $C_L\norm{Su}/M$ by
\eqref{eq:str-base-commutators}. Move $P_M$ to the outside and use
$k\bar E_i=\mathcal H_i-k\Gamma_i$. The first resulting term is
bounded by $\norm{\mathcal H_i u}$. For the second,
\[
 \norm{P_Mk\Gamma_i u}
 \le\frac1M\norm{S(k\Gamma_i/n)u}
 \le\frac{C_L}{M}\norm{Su}.
\]
The base $H^1$ bound is uniform in the number block, since the rotation
in $k\Gamma_i$ and its base derivatives are $O(n)$. Hence
\[
 T\norm{kSP_Mu}
 \le C T\sum_i\norm{\mathcal H_i u}
                         +\frac{C_L}{M}T\norm{Su}.
\]
Let $C_*(L)$ be the first constant in \eqref{eq:strongB} and
$C_{\rm com}(L)$ bound the preceding errors, both independent of $M$.
Since $S,T^{-2}S^2\le B_0$, \eqref{eq:str-number-horizontal} gives
\[
 T\norm{kJ_{\rm in}u}
 \le\left(C+
       \frac{C_{\rm com}(L)C_*(L)}{M}
       +c_L k_+C_*(L)\right)\norm{L_0u}.
\]
Choose $0<c_L\le\min\{1,(k_+C_*(L))^{-1}\}$ and then
$M_L\ge\max\{1,C_{\rm com}(L)C_*(L)\}$.
For every $M\ge M_L$ the last two coefficients are at most one.
Thus the second constant in \eqref{eq:strongB} is independent of
$L$ and $M$, although the permissible $c_L$ and $M_L$ need not be.

On the rough buffer $\lambda=L$ and $\bar E_i=L^{-1}\partial_{p_i}$.
Reference-metric transition derivatives enter only $C_*(L)$ and
$C_{\rm com}(L)$ and are absorbed by $c_L,M$; the contraction $P_M$
preserves the numerical horizontal coefficient. The order of choices
is therefore $L$ and the initial tube, then $c_L,M$, then $T$.
Restricting the support to a smaller tube leaves both constants unchanged.
\end{proof}

%% file: mid.tex
\section{Midpoint expansion and remainder estimates}\label{sec:mid}

In the coordinates of Section~\ref{sec:strong}, the leading oscillator
terms intertwine shifted number operators; the remainder is controlled
by joint normal and base frequencies. Constants here may depend on $L$
and the fixed tube and cutoffs, but are uniform for $T\ge1$.
Dependence on $M$ is indicated explicitly. These remainder bounds do
not alter the numerical leading constant in \eqref{eq:strongB}.

Write $E_i$ for the $g$-orthonormal frame at the midpoint, acting at
fixed frame coordinates, and write $\omega_{ij}^{k}$ for its connection
coefficients. On the rescaled tangent bundle the horizontal lifts are
\[
 H_i=E_i-\sum_{j,k}\omega_{ij}^{k}(p)t_j\partial_{t_k},
 \qquad
 \mathfrak a_i=\partial_{t_i}+t_i,
 \qquad
 N=\frac{-\Delta_t+\abs{t}^2-3}{2}.
\]
All adjoints below use the Hilbert space
\[
 \mathcal H=L^2\bigl(\B\times\R^3,
                         \dd v_{\bar g}(p)\dd t\bigr).
\]
Metric compatibility makes $\omega_{ij}^{k}$ skew in $j,k$. The
vertical part of $H_i$ is therefore a rotation, with zero divergence
in the fibre, and
\begin{equation}\label{mid:horizontal-adjoint}
 H_i^*=-H_i-d_i,
 \qquad d_i=\divg_{\bar g}E_i,
 \qquad [N,H_i]=[N,H_i^*]=0.
\end{equation}
The coefficients in this display and all their fixed-order base
derivatives are bounded by constants depending on $L$.

\begin{proposition}\label{mid:expansion}
On a sufficiently small fixed tube, the free rotated pair has the
expansion
\begin{equation}\label{mid:decomposition}
 L_0=T^2D_2+TD_1+D_0,
 \qquad
 D_2=\begin{pmatrix}
 -\mathfrak a\cdot\mathfrak a&0\\
 0&\mathfrak a^*\cdot\mathfrak a^*
 \end{pmatrix},
 \qquad
 D_1=\begin{pmatrix}0&R_1\\R_1^*&0\end{pmatrix},
\end{equation}
where
\begin{equation}\label{mid:R1}
 R_1=-\frac12\sum_i
               \bigl(\mathfrak a_iH_i-H_i^*\mathfrak a_i\bigr).
\end{equation}
For the shifted oscillator numbers
\[
 n_{\rm in}=4+N+\diag(0,1),\qquad
 n_{\rm out}=4+N+\diag(2,-1),
\]
the two leading operators satisfy
\begin{equation}\label{mid:intertwining}
 n_{\rm out}D_j=D_jn_{\rm in}\qquad(j=1,2).
\end{equation}
On a matched shifted oscillator eigenspace with eigenvalue $n$,
$D_1$ is a first-order base differential operator whose coefficients
have operator norm at most $C_L\sqrt n$, plus a base multiplication
operator of norm at most $C_Ln^{3/2}$. The same bounds hold after any
fixed number of base derivatives.

The entries of $D_0$, and their formal adjoints, are finite sums of
terms
\begin{equation}\label{mid:remainder-class}
 F(p,t/T;T)t^\mu\partial_t^\nu E^\beta,
 \qquad j=\abs{\beta},\qquad
 \abs{\nu}+j\le2,\qquad
 \abs{\mu}+\abs{\nu}+2j\le4.
\end{equation}
Here $E^\beta$ is a word of $j$ base fields. The coefficients and
their fixed-order derivatives in $p,z=t/T$ are bounded uniformly in
$T$. They can be extended with compact support in a fixed $z$-ball
while preserving agreement with the physical operator and its formal
adjoint on a smaller tube. The leading operators $D_2,D_1$ are kept
unchanged in this extension.
\end{proposition}

\begin{proof}
Consider the map
\[
 (p,z)\longmapsto
       \bigl(\exp_p(z/2),\exp_p(-z/2)\bigr).
\]
In parallel frames, a variation $(v,w)$ gives the Jacobi field
$J''+R(J,z)z=0$, $J(0)=v$, $J'(0)=w$. Its integral equation on
$[-1/2,1/2]$, with curvature coefficient $O_L(|z|^2)$, gives
\[
 J(\pm1/2)
   =\bigl(I+O_L(\abs z^2)\bigr)v
      +\bigl(\pm I/2+O_L(\abs z^2)\bigr)w.
\]
The differentiated equation bounds the smooth Taylor quotients.
Inverting the endpoint differential gives
\begin{equation}\label{mid:endpoint-blocks}
 \begin{split}
 \nabla_x&=\bigl(I/2+O_L(\abs z^2)\bigr)H
                  +\bigl(I+O_L(\abs z^2)\bigr)\partial_z,\\
 \nabla_y&=\bigl(I/2+O_L(\abs z^2)\bigr)H
                  +\bigl(-I+O_L(\abs z^2)\bigr)\partial_z.
 \end{split}
\end{equation}
There is no linear normal term; the rotations in $H$ account for frame
variation.

The midpoint differential has absolute determinant one at $z=0$.
Hence product measure is $\rho\,\dd v_{\bar g}\dd z$, with
\begin{equation}\label{mid:density}
 \rho(p,z)=k(p)^{-3}\bigl(1+O_L(\abs z^2)\bigr).
\end{equation}
Exchanging endpoints preserves $\rho$. The unitary multiplier is $T^{-3/2}\rho(p,t/T)^{1/2}$.

In unscaled coordinates set $Z=(H,\partial_z)$ and $h_\rho=\log\rho$.
For the endpoint energy tensor $G_j$, conjugation by $\rho^{1/2}$ gives
\begin{equation}\label{mid:density-potential}
 Z^*G_jZ+W_j,
 \qquad
 W_j=V_g(x_j)
   +\frac12\divg_{\mu_0}(G_j\dd h_\rho)
   +\frac14G_j(\dd h_\rho,\dd h_\rho),
\end{equation}
where $\mu_0=\dd v_{\bar g}\dd z$ and the divergence acts on
$G_j\dd h_\rho$. Expand the energy of $Zu-(Zh_\rho)u/2$ and integrate
the cross terms to verify the formula, also for the noncoordinate
frame $Z$. The potentials $W_j$ stay bounded after dilation and phase
conjugation.

The constant parts of $G_x,G_y$ in the decomposition $(H,\partial_z)$
are respectively
\[
 \begin{pmatrix}I/4&I/2\\I/2&I\end{pmatrix},
 \qquad
 \begin{pmatrix}I/4&-I/2\\-I/2&I\end{pmatrix}.
\]
Their errors are $O_L(|z|^2)$. The phase is exactly $|t|^2/2$;
conjugation by its negative exponential on the left replaces
$\partial_{t_i}$ by $\mathfrak a_i$ and fixes $H_i,H_i^*$. Thus both
vertical parts are $-T^2\mathfrak a\cdot\mathfrak a$, and the mixed
parts are
\[
 \frac T2\sum_i(H_i^*\mathfrak a_i-\mathfrak a_iH_i),
 \qquad
 -\frac T2\sum_i(H_i^*\mathfrak a_i-\mathfrak a_iH_i).
\]
Their half-sum and half-difference give
\eqref{mid:decomposition}--\eqref{mid:R1}; $\sum_iH_i^*H_i/4$ and
the bounded potentials belong to $D_0$. In particular the density
adds no term of order $T$.

The identities
$[N,\mathfrak a_i]=-\mathfrak a_i$ and
$[N,\mathfrak a_i^*]=\mathfrak a_i^*$, together with
\eqref{mid:horizontal-adjoint}, give
\[
 [N,R_1]=-R_1,\qquad [N,R_1^*]=R_1^*.
\]
The degree changes $-2,-1,1,2$ cancel the component shifts, proving
\eqref{mid:intertwining}. Rotations have norm $C(1+N)$ and creation
and annihilation operators have norm $C\sqrt{1+N}$ on eigenspaces.
Expanding $H_i$ gives the stated $D_1$ bounds and their base derivatives.

Give $t_i,\partial_{t_i}$ weight one and base derivatives weight two;
then $H_i$ has weight at most two. Vertical coefficient errors are
$\sum z_i z_jF_{ij}$, with largest rescaled terms
\[
 T^2z_i z_jF_{ij}\mathfrak a_k\mathfrak a_l
       =t_i t_jF_{ij}\mathfrak a_k\mathfrak a_l,
\]
of weight four. Differentiated coefficients give
$TO_L(|z|)\mathfrak a$, of weight two. Mixed errors
$TO_L(|z|^2)H\mathfrak a$ have weight at most four after extracting
$Tz_i=t_i$. Horizontal squares have weight four, potentials zero,
and all terms have differential order at most two. This proves
\eqref{mid:remainder-class}, with factors $T^{-1}$ included in $F$.

Multiply every remainder coefficient, including horizontal-square
coefficients, by a fixed radial cutoff supported in the coordinate
tube and equal to one on the larger tube needed locally. Extend the
upper row this way and define the lower row by formal adjoints.
Agreement holds where the cutoff is one. Adjoint differentiation of
a coefficient removes a derivative (and costs $T^{-1}$ normally);
differentiation of an explicit $t_i$ also removes that factor.
Thus the adjoints remain in \eqref{mid:remainder-class}.
\end{proof}

Write $\widetilde L_0$ for this extension: only $D_0$ is cut off,
and every part of it is cut off for the following estimate.

\begin{lemma}\label{mid:elementary-commutators}
Put
\[
 S=(1-\Delta_{\bar g})^{1/2},\qquad
 \mathcal B_T=1+N+S+T^{-2}S^2.
\]
If $A_0$ is any scalar entry in the extended remainder class
\eqref{mid:remainder-class}, then each of
\[
 A_0,\qquad [N,A_0],\qquad [S,A_0],\qquad [S^2/T^2,A_0]
\]
and its formal adjoint is bounded from
$\operatorname{Dom}\mathcal B_T^2$ to $\mathcal H$, with norm at most
$C_L$ in the graph norm, uniformly in $T\ge1$.
\end{lemma}

\begin{proof}
The operators $N$ and $S$ act in separate factors and strongly commute.
The Hermite basis bounds a word of $l$ normal factors by
$C_l(1+N)^{l/2}$. The base elliptic estimates bound a word of $j$ frame
derivatives by $C_LS^j$. These facts give the assertion for $A_0$.
We will also use the joint spectral inequalities
\begin{equation}\label{mid:mixed-inequalities}
 T^{-1}(1+N)^{1/2}S\le\tfrac12\mathcal B_T,
 \qquad
 T^{-1}(1+N)^{1/2}S^2\le\tfrac12\mathcal B_T^2,
 \qquad
 T^{-2}S^3\le\mathcal B_T^2.
\end{equation}

Commuting $N$ with an explicit normal word preserves its degree. For
a coefficient in \eqref{mid:remainder-class},
\[
 [N,F(p,t/T;T)]
  =-T^{-1}\sum_i F_{z_i}(p,t/T;T)\partial_{t_i}
                 -(2T^2)^{-1}\Delta_zF(p,t/T;T).
\]
Reordering through $t^\mu$ produces lower-degree terms. If
$|\mu|\ge1$, absorb a bounded factor $t_i/T$ into the coefficient,
compensating for the new derivative. If $\mu=0$, differential order
two allows only $(j,|\nu|)=(0,\le2),(1,\le1),(2,0)$.
The first two retain weight at most four; the last is bounded by
$T^{-1}(1+N)^{1/2}S^2$ in \eqref{mid:mixed-inequalities}.

To estimate $[S,A_0]$, we use the following square-root commutator
bound. If $D_p$ is
a base differential operator of order $j\le2$ with bounded smooth
coefficients, then
\begin{equation}\label{mid:base-commutator}
 \norm{[S,D_p]v}\le C_L\norm{S^jv}.
\end{equation}
The proof of \eqref{eq:str-base-commutators} applies also for $j=2$:
$[S^2,D_p]$ has order at most $j+1$, so elliptic estimates, duality
and interpolation give
\[
 S^{-1/2}[S^2,D_p]S^{-j-1/2}=O_L(1).
\]
Insert this in the Sylvester integral used there and apply its
semigroup square-norm identity with exponents $j+1/2,1/2$.
This proves \eqref{mid:base-commutator}, uniformly in $t/T$.
Apply it at fixed $t$ to $D_p=FE^\beta$; the normal factors commute
with $S$ and fixed-coordinate base fields, so
\eqref{mid:remainder-class} gives the $[S,A_0]$ bound.

The commutator $[S^2,A_0]/T^2$ has at most $j+1$ base derivatives.
For $j=0$, absorb two factors $t_i/T$ into the coefficient if
$|\mu|\ge2$, leaving at most two normal factors and one base derivative.
If $|\mu|=1$ or $0$, the bounds are respectively
$C_LT^{-1}(1+N)S$ and $C_LT^{-2}(1+N)S$.
For $j=1$, at most two normal factors remain. Absorb $t_i/T$ when
present and use the second inequality of \eqref{mid:mixed-inequalities};
otherwise differential order two allows at most one normal derivative,
a smaller bound. For $j=2$ there are no normal factors, and the last
inequality of \eqref{mid:mixed-inequalities} applies.

Apply the same bounds to $A_0^*$, which belongs to the same class;
the commutator adjoints are the negative commutators with $A_0^*$.
\end{proof}

For either shifted number $n_i$ in \eqref{mid:intertwining}, put
\begin{equation}\label{mid:weights}
 B_{0,i}=n_i+S+T^{-2}S^2,
 \qquad
 J_i=n_i+\frac{S^2}{S+Mn_i}+c_L\frac{S^2}{T^2},
 \qquad
 P_i=S(S+Mn_i)^{-1}.
\end{equation}
These are joint spectral functions of $N,S$. In particular
$0\le P_i\le1$, and $P_i$ commutes with $\mathcal B_T$. The parameters
$M\ge1$ and $0<c_L\le1$ are fixed before $T$. We have
$J_i\le B_{0,i}\le C_{L,M}J_i$. To see the second inequality, split
the scalar spectrum into $S\ge Mn_i$ and $S<Mn_i$, obtaining
\[
 S\le 2\frac{S^2}{S+Mn_i}+Mn_i,
 \qquad T^{-2}S^2\le c_L^{-1}J_i.
\]
All the $B_{0,i}$ are uniformly comparable to $\mathcal B_T$.

\begin{proposition}\label{mid:remainder-commutator}
For the extended remainder matrix set
$\mathcal C_0=J_{\rm out}D_0-D_0J_{\rm in}$. Then
\begin{equation}\label{eq:remainder}
 \begin{split}
 \norm{D_0u}+\norm{\mathcal C_0u}
       &\le C_{L,M}\norm{B_{0,\rm in}^2u},\\
 \norm{D_0^*v}+\norm{\mathcal C_0^*v}
       &\le C_{L,M}\norm{B_{0,\rm out}^2v}.
 \end{split}
\end{equation}
The constants may also depend on the already fixed tube and its
extension cutoff. In particular
\begin{equation}\label{mid:remainder-sandwich}
 \norm{J_{\rm out}^{-3/4}\mathcal C_0
                  B_{0,\rm in}^{-1}J_{\rm in}^{-1/4}}_{2\to2}
       \le C_{L,M}.
\end{equation}
\end{proposition}

\begin{proof}
Consider one entry $A_0$ with input number $n_i$ and output number
$n_o$. Write
\[
 C_n=n_oA_0-A_0n_i,
 \qquad C_S=SA_0-A_0S,
 \qquad V_i=S+Mn_i.
\]
The commutator $C_n$ is $[N,A_0]$ plus a fixed integer multiple of
$A_0$. Lemma~\ref{mid:elementary-commutators} therefore gives
two-sided order-two bounds in $\mathcal B_T$ for $C_n,C_S$ and
$[S^2/T^2,A_0]$.

The rational part of the weight has the exact identity
\begin{equation}\label{mid:rational-commutator}
 S^2V_o^{-1}A_0-A_0S^2V_i^{-1}
   =C_SP_i+P_oC_S-P_o(C_S+MC_n)P_i.
\end{equation}
Indeed write $S^2V_i^{-1}=SV_i^{-1}S$ and use
\[
 V_o^{-1}A_0-A_0V_i^{-1}
       =-V_o^{-1}(C_S+MC_n)V_i^{-1}.
\]
Each $P_i$ is a contraction commuting with $\mathcal B_T$. Thus
\eqref{mid:rational-commutator} and its adjoint have the same
order-two bounds, with a constant allowed to depend on $M$. Adding
$C_n$ and $c_L[S^2/T^2,A_0]$ proves
\eqref{eq:remainder}, entry by entry.

The two bounds on $\mathcal C_0$ imply by duality and interpolation that
\[
 \mathcal B_T^{-3/4}\mathcal C_0
                         \mathcal B_T^{-5/4}=O_{L,M}(1).
\]
Interpolate $\mathcal C_0\mathcal B_T^{-2}$ and
$\mathcal B_T^{-2}\mathcal C_0$ using the unitary imaginary powers
of $\mathcal B_T$. Factoring the bounded joint spectral ratios of
$J_i,B_{0,i}$ and $\mathcal B_T$ then gives
\eqref{mid:remainder-sandwich}.
\end{proof}

Finite Hermite sums with compactly supported smooth base coefficients
form a core in all joint graph domains. Completeness and bounded-
derivative base cutoffs justify integration by parts. The estimates
extend the commutators from this core to $\operatorname{Dom}\mathcal
B_T^2$ and, by duality, to the negative graph space. Individual
products in a commutator need not be defined on that entire domain;
these extensions suffice for interpolation and the resolvent identities.

Finally, $D_2$ has no base dependence, so
\eqref{mid:intertwining} implies
$J_{\rm out}D_2=D_2J_{\rm in}$ exactly. The base coefficients of $D_1$ need not commute with $S$; the next
section treats these commutators. Every other contribution satisfies
\eqref{eq:remainder} and is absorbed by large $T$ after fixing the
geometry, $M$ and extension tube.

%% file: shift.tex
\section{Lowering the differential order}\label{sec:shift}

We lower the strong estimate to weak form by dividing the weight between
input and dual norm. The leading constant must remain numerical: only
frequency thresholds may depend on $L$. The filtered center weight
controls tangent-frame rotation with this distinction intact.

Use the corrected numbers $n=4+N+s_i$ of Section~\ref{sec:mid}, with shifts $s_i$ equal to $0,1$ on the input and $2,-1$ on the output. Here $N=(-\Delta_t+|t|^2-3)/2$ and $S=(1-\Delta_{\bar g})^{1/2}$ acts with $t$ fixed. These commute. Recall the weights
\[
 B_0=n+S+S^2/T^2,\quad P=\frac{S}{S+Mn},\quad
 J=n+SP+c_L S^2/T^2 .
\]
Throughout this section $0<c_L\le1$ is small enough and $M$ is large enough, depending on the fixed geometry. For fixed $L$ and $M$ we have $J\asymp_{L,M} B_0$ uniformly in $T$. This comparison alone is insufficient for the leading bound. We use subscripts $\mathrm{in},\mathrm{out}$ for input and output when their shifts differ.

Fix the initial strong tube, finite center cover and $c_L$ before $M$,
and terminal cutoffs before the final lower bound on $T$. Thus the crude
constant in \eqref{eq:strongB} is independent of $M$; its numerical
weighted bound will be used only after crude absorption.

\subsection{Commuting between unequal shifts}

Write the extension constructed in Section~\ref{sec:mid} as
$L_0=T^2 D_2+T D_1+D_0$. On the extended space set
$\mathcal C=J_{\mathrm{out}}L_0-L_0 J_{\mathrm{in}}$.
The $D_2$ part contributes zero. For $D_1$ the exact identity, with the appropriate shifts on each side, is
\[
 [J,D_1]=[S,D_1]P+P[S,D_1]-P[S,D_1]P+c_L T^{-2}[S^2,D_1].
\]
This follows by the resolvent identity and the intertwining of the corrected numbers.

Use dyadic spectral projections $Q_s$ for $s\le S<2s$, starting at one.
A smooth base operator of order $d$ maps $H^{j+d}$ to $H^j$, by the
product rule and local elliptic estimates; duality and interpolation give
the negative indices. This also holds for Hilbert-valued coefficients
with operator norm bounds. On each matched $n$-space, $[S^2,D_1]$ has
order-two coefficients $O_L(\sqrt n)$ and lower-order coefficients
$O_L(n^{3/2})$, with the same bounds for their derivatives. Applying the
Sobolev estimate at high order, and its adjoint when $s'<s$, gives
\[
 \|Q_{s'}[S^2,D_1]Q_s\|
 \le C_{L,A}\rho^{-A}\sqrt n\,s(s+n),\qquad
 \rho=\max(s'/s,s/s').
\]
The identity $S[S,D_1]+[S,D_1]S=[S^2,D_1]$, inverted by integrating
$e^{-vS}$ on both sides, divides a block by at most $s+s'$. This also
proves the smooth-multiplier and vector-field commutator bounds used in
\eqref{eq:strongB}.

Here the shell constants need not be uniform in $L$. Their independence of $M$ is what permits absorption. Positivity of the summands gives, for $W=B_0,J$,
\[
 \rho^{-2}\le \frac{W(s')}{W(s)}\le\rho^2,
 \qquad \rho^{-1}\le\frac{P(s')}{P(s)}\le\rho,
 \qquad n\ge3,\quad M,T\ge1,\quad 0<c_L\le1.
\]
The same bounds, with numerical factors, hold on the dyadic intervals. Consequently $[S,D_1]$ has the preceding block bound divided by $s+s'$.
Moving output weights to the input scale costs at most $\rho^8$ in each
sandwiched term. With $A=12$, its block norm is therefore at most
$C_L\rho^{-4}$ times the scalar bound below. Both dyadic sums of
$\rho^{-4}$ are numerical, so Schur summation and orthogonality of the
matched $n$-spaces bound
$\|J_{\mathrm{out}}^{-3/4}[J,D_1]B_{0,\mathrm{in}}^{-1}
J_{\mathrm{in}}^{-1/4}\|$ by $C_L$ times
\[
 \sup_{n,s}\frac{\sqrt n(n+s)}{B_0J}
 \left(\frac{s}{s+Mn}+c_L\frac{s}{T^2}\right)
 \le \sup_{n,s}\left(\frac1{2\sqrt{s+Mn}}
                         +\frac{\sqrt{c_L}}{2T}\right).
\]
For the two terms use respectively $J\ge n+s^2/(s+Mn)$ and $J\ge n+c_Ls^2/T^2$. The two-sided order bound \eqref{eq:remainder} for $D_0$ and complex interpolation between the two placements of $B_0^{-2}$ give the same sandwiched norm at most $C_{L,M}$ for its commutator. Only here is the fixed-parameter equivalence of $B_0$ and $J$ used. We conclude that
\begin{equation}\label{eq:sandwich}
 \|J_{\mathrm{out}}^{-3/4}\mathcal C B_{0,\mathrm{in}}^{-1} J_{\mathrm{in}}^{-1/4}\|
               \le C_L T/\sqrt M+C_{L,M}.
\end{equation}

\subsection{Square roots and the edge of the tube}

Take $v=J_{\mathrm{in}}^{-1/2}u$. The integral formula
$J^{-1/2}=\pi^{-1}\int_0^\infty \sigma^{-1/2}(J+\sigma)^{-1}\dd\sigma$
and \eqref{eq:sandwich} imply
\[
 \|L_0v-J_{\mathrm{out}}^{-1/2}L_0u\|
       \le (C_L T/\sqrt M+C_{L,M})\|B_{0,\mathrm{in}}v\| .
\]
Indeed the inverse resolvent identity inserts $\mathcal C$ between the two resolvents. The two outer factors after the sandwich are
$J^{3/4}(J+\sigma)^{-1}$, applied to a unit test and to $B_{0,\mathrm{in}}v$. Their squared norms integrated against $\sigma^{-1/2}\dd\sigma$ give $\pi/2$ times the corresponding squared input norms. This proves the bound by Cauchy--Schwarz. The identities hold first for smooth vectors, or with bounded joint spectral truncations on the two sides, and pass by these estimates and density. No commutation of $k$ with $J$ was used.

Choose a smooth normal cutoff $\chi(t/T)$ supported in the strong tube and equal to one on a neighborhood of the input support. For either weight we have
\[
                \|B_0^{1/2}[J,\chi] B_0^{-1}\|
                              \le C_{L,M,\chi}/T .
\]
In fact $[N,\chi]=-\nabla_t\chi\cdot\nabla_t-\Delta_t\chi/2$, where derivatives include the scaling. The oscillator form controls $t$ and $\partial_t$, and on the base the weights commute with this cutoff. Applying each first-order factor of the form of $B_0$ to the displayed commutator gives the asserted bound, using the degree change by one of creation and annihilation. The rational term contributes exactly $-MP[N,\chi]P$. The resolvent integral then gives
\[
       \|B_0(1-\chi)v\|\le C_{L,M,\chi}T^{-1}\|B_0v\|.
\]
For this estimate insert $B_0^{1/2}[J,\chi]B_0^{-1}$ between
$B_0^{1/2}(J+\sigma)^{-1}$ and $(J+\sigma)^{-1}J^{1/2}B_0v$. The remaining scalar majorant is $C_{L,M}\sigma^{-1/2}/(1+\sigma)$.
The physical differential commutator $[L_0,\chi]$ costs at most $C_{L,\chi}T\|B_0\,\cdot\,\|$ on this annulus. Indeed a differentiated cutoff is fixed in unscaled coordinates, and the surviving first derivatives and phase derivative are bounded by $C_{L,\chi}(S+T\sqrt n+n)$ in the graph norm. Apply it to the tail from a second nested cutoff. This costs only $C_{L,M,\chi}\|B_0v\|$.

Put $\mathcal R=\|J_{\mathrm{out}}^{-1/2}L_0u\|$. Applying the crude strong bound to $\chi v$ and recovering the tail gives
\[
 T\|B_0v\|\le C_{\mathrm{raw}}\mathcal R
 +\left(\frac{C_L}{\sqrt M}+\frac{C_{L,M,\chi}}T\right)T\|B_0v\|,
\]
where $C_{\mathrm{raw}}$ is fixed before $M$. Choose $M$ and then $T$ to absorb the last term. For the weighted
estimate, $J_{\mathrm{in}}\le B_0$ by joint spectral calculus, so
\[
 T\|kJ_{\mathrm{in}}(1-\chi)v\|
 \le \|k\|_\infty T\|B_0(1-\chi)v\|
 \le C_{L,M,\chi}\|B_0v\|.
\]
Apply \eqref{eq:strongB} to $\chi v$ and use the crude bound just
proved. This gives
\[
 T\|kJ_{\mathrm{in}}v\|\le C\mathcal R
 +C C_{\mathrm{raw}}\left(\frac{C_L}{\sqrt M}
                  +\frac{C_{L,M,\chi}}T\right)\mathcal R.
\]
Increasing $M$ and then $T$ makes the final coefficient numerical. Since $J_{\mathrm{in}}v=J_{\mathrm{in}}^{1/2}u$, we obtain
\begin{equation}\label{eq:shifted}
       T\|kJ_{\mathrm{in}}^{1/2}u\|\le C\|J_{\mathrm{out}}^{-1/2}L_0u\|.
\end{equation}
The constants multiplying $T/\sqrt M$ were fixed on the initial strong tube and for the uncut $D_1$. Subsequent shrinkage of supports changes only the required lower bound for $T$.

\subsection{Local dual estimates}

For a fixed smooth bounded base multiplier $h$ with bounded derivatives, repeating the shell calculation with $[S,h]$ of order zero gives
\[
 \|[J,h]J^{-1/2}\|\le C_{L,h}(M^{-1/2}+T^{-1}),\qquad
 \|[J^{1/2},h]J^{-1/2}\|\le C_{L,h}(M^{-1/2}+T^{-1}).
\]
Use $P/\sqrt J\le 1/\sqrt{s+Mn}$ in a spectral block and the preceding Sylvester argument with $\sqrt J$ for the second inequality. Its spectral lower bound is fixed. This allows localization to a fixed finite cover and to $k$ at arbitrarily small relative cost after increasing $M$. We choose the base cover before $M$.

Put $Y_e(u)=\sqrt T\|kJ_{\mathrm{in}}^{1/2}u\|$ and
$Y_f(v)=\sqrt T\|J_{\mathrm{out}}^{1/2}v\|$ on the full reference space. On a small tube let $X_e,X_f$ be given by multiplying the physical squared integrand of $X$ by $k$ and $1/k$ at the midpoint, respectively. On supported functions
\begin{equation}\label{eq:XY}
   Y_e\le C X_e,\quad Y_f\le C X_f,\qquad
   X\le C_{L,M}\sqrt T\,Y_e,\quad X\le C_{L,M}\sqrt T\,Y_f.
\end{equation}
For $Y_f$, scaling and $D_T\ge T$ bound the oscillator contribution
by $C(\sup k)/T$ times $X_f^2$, absorbing fixed density terms for large
$T$. The center term satisfies
$T\langle Sv,v\rangle\le T\|v/\sqrt k\|\,\|\sqrt kSv\|$.
Commuting $\sqrt k$ through $S$ costs $C_L\|v\|$. In the form identity
for $S$, $k\bar E_j$ at fixed $t$ is a physical derivative with numerical
coefficients, an $O_L(r)$ derivative correction and smooth scalar terms.
Shrink the tube and increase $T$. The remaining term obeys
$c_L\|Sv\|^2/T\le C_LT^{-1}X_f^2$. Apply this argument to $ku$, using
the multiplier bound, to obtain $Y_e\le CX_e$. Conversely,
$B_0\lesssim_{L,M}J$ and the scaled first derivatives show that
$\sqrt T Y_i$ controls $T$ times the oscillator form and the full first
base derivative. The same pointwise comparison controls the $X$ norm of
an ambient test cut off on the tube.

Use a tube $\mathcal U_{\mathrm{gr}}$ slightly larger than all perturbation supports and their fixed enlargements in the next two sections. The graph norms for a supported $u$ and an ambient test $v$ are
\[
 E(u)=Y_e(u)+\|L_0u\|_{X_f'(\mathcal U_{\mathrm{gr}})},\qquad
 F(v)=Y_f(v)+\|L_0^*v\|_{X_e'(\mathcal U_{\mathrm{gr}})}.
\]
Here $X_i'(\mathcal U_{\mathrm{gr}})$ is dual to the $X_i$ closure of
$C_c^\infty(\mathcal U_{\mathrm{gr}})$. Inputs are completed in $E$;
adjoint tests remain ambient. At fixed parameters the $Y$ spaces are
the first Sobolev spaces in both variables intersected with
$\{|t|v\in L^2\}$, by the spectral weights and bounds for $k^{\pm1}$.
Normal cutoffs, complete-base cutoffs and local smoothing give a smooth
compact core. The weak form is bounded into the restricted dual, so this
core is also dense in $F$.

Choose the graph tube inside the strong tube, with room for the
nested normal cutoffs above. Take those cutoffs equal to one on a
neighborhood of the graph tube. Then \eqref{eq:shifted} gives
$Y_e(u)\le C\|L_0u\|_{Y_f'}$ for every
$u\in C_c^\infty(\mathcal U_{\mathrm{gr}})$. For each unit
$\xi\in Y_e'$, Hahn--Banach applied to
$L_0u\mapsto\langle\xi,u\rangle$ supplies an ambient $v\in Y_f$ with
$Y_f(v)\le C$ and $L_0^*v=\xi$ in $\mathcal U_{\mathrm{gr}}$.
Since $Y_e\le CX_e$ on supported tests, $F(v)\le C$, hence
$Y_e(u)\le C\|L_0u\|_{F'}$. Conversely supported $X_f$ tests satisfy
$F\le CX_f$ by \eqref{eq:XY} and the free weak form: the opposite
weights cancel pointwise and fixed potentials are negligible for large
$T$. Together these give
\begin{equation}\label{eq:weakfree}
                         E(u)\le C\|L_0u\|_{F'} .
\end{equation}
In particular there is no lower bound assumed for the full adjoint.

%% file: bands.tex
\section{Localized center projections}\label{sec:bands}

The perturbation estimate needs high-center-frequency bounds for both the
free pair and ambient adjoint tests. Work after the unitary midpoint
half-density transformation, with measure $\dd v_{\bar g}(p)\,\dd t$;
physical gradients are transported endpoint gradients. Retain the norms
of Section~\ref{sec:shift}, writing
\[
 G_e(u)=\|L_0u\|_{X_f'(\mathcal U_{\mathrm{gr}})},\qquad
 G_f(v)=\|L_0^*v\|_{X_e'(\mathcal U_{\mathrm{gr}})},\qquad
 E=Y_e+G_e,\quad F=Y_f+G_f.
\]
The test $v$ is ambient; only graph-source tests are supported in
$\mathcal U_{\mathrm{gr}}$.

\subsection{Patches, strips, and the estimate}

Cover the compact perturbed part of the diagonal by finitely many
center patches with numerical overlap. Use five nested scalar
cutoffs $0\le\eta_\alpha^j\le1$, $0\le j\le4$, with
$\eta_\alpha^{j+1}=1$ near $\supp\eta_\alpha^j$. Their supports and a
fixed positive buffer lie where $\bar g=L^2\dd p^2$. Put
$a_\alpha=a(p_\alpha)$ and $k_\alpha=L/a_\alpha$. At fixed $L$, choose
patches on whose largest buffers $a/a_\alpha$ and $k/k_\alpha$ lie
between fixed numerical constants. The cover and its derivatives are
fixed before $M$.

In the short regime $r=|z|$ and $t=Tz$. Put
\[
 \mu(t)=T\sqrt{1+|t|^2},\qquad m=2^\nu T,\quad \nu\ge0.
\]
Choose nested normal cutoffs $\zeta_m^j(t)$, $0\le j\le4$, with the first
strip a ball. Their supports satisfy $\mu\asymp m$, with fixed enlargement
constants, and
\begin{equation}\label{bands:cutoffs}
 \abs{\nabla_t\zeta_m^j}\le C T/m,
 \qquad
 \abs{\nabla_t^2\zeta_m^j}\le C(T/m)^2.
\end{equation}
Each level has numerical overlap, enlarging constants for the first few
strips. Put $\chi_{\alpha m}^j=\eta_\alpha^j\zeta_m^j$. Choose the
level-zero cutoffs so that $\sum_\alpha(\eta_\alpha^0)^2=1$ on
the perturbed center region and $\sum_m(\zeta_m^0)^2=1$ in the
normal variable. In this section and the next, retain only the strips
whose level-zero supports meet the final inner tube. Choose this tube
small enough that all five cutoff levels of every retained strip lie
in $\mathcal U_{\mathrm{gr}}$. No spatial cutoff will be inserted
after projection.

On the flat center space define
\[
 S_0=(1-\Delta_E/L^2)^{1/2},\qquad
 P_s=1-\chi(S_0/s),\qquad s\ge2,
\]
where $\chi$ is a fixed even smooth function, equal to one on $[-1,1]$,
zero outside $[-2,2]$, and between zero and one. Localized functions are
extended by zero in the center before applying $P_s$.
For a physical gradient component let
\[
 \mathcal D_\pm w
 =\mathcal U_T(\nabla_g\pm\nabla_g\phi)\mathcal U_T^{-1}w.
\]
The estimates below apply to either endpoint gradient and either sign,
and hence to their finite vector of components.

\begin{proposition}\label{bands:proposition}
After the fixed center cover has been chosen, take $M$ sufficiently large.
There are finite constants $H_{L,M}$ and $T_0$ such that the following
holds for $T\ge T_0$. There are nonnegative numbers
$d_{\alpha m}^e,g_{\alpha m}^e,d_{\alpha m}^f,g_{\alpha m}^f$, independent
of $s$, with $g_{\alpha m}^\omega\le d_{\alpha m}^\omega$ and
\begin{equation}\label{bands:sums}
 \sum_{\alpha,m}(d_{\alpha m}^e)^2\le C E(u)^2,
 \qquad
 \sum_{\alpha,m}(d_{\alpha m}^f)^2\le C F(v)^2.
\end{equation}
Put $w_e=u$, $w_f=v$ and
\[
 \kappa_{\alpha,e}=k_\alpha,\quad
 \kappa_{\alpha,f}=1,\qquad
 c_{\alpha,e}=k_\alpha^{-1/2},\quad
 c_{\alpha,f}=k_\alpha^{1/2}.
\]
For either $\omega=e,f$, write $d=d_{\alpha m}^\omega$,
$g=g_{\alpha m}^\omega$, $\kappa=\kappa_{\alpha,\omega}$, and
$c_\omega=c_{\alpha,\omega}$. Then
\begin{equation}\label{eq:bands}
\begin{aligned}
 \norm{\chi_{\alpha m}^0w_\omega}
       &\le \frac{C\sqrt T}{\kappa m}d,&
 \norm{\chi_{\alpha m}^0\mathcal D_\pm w_\omega}
       &\le \frac{C\sqrt T}{\kappa}d,\\
 \norm{P_s(\chi_{\alpha m}^0w_\omega)}
       &\le \frac{C}{\kappa\sqrt{Ts}}d,&
 \norm{P_s(\chi_{\alpha m}^0\mathcal D_\pm w_\omega)}
       &\le Cc_\omega g+
                         \frac{Cm}{\kappa\sqrt{Ts}}d
\end{aligned}
\end{equation}
whenever $s\ge H_{L,M}m^2/T^2$ in the second line.
All displayed leading constants $C$ are numerical. The frequency and
size thresholds may depend on the fixed choices. The notation $H_{L,M}$
denotes a frequency threshold, not the coefficient seminorm $H$.
\end{proposition}

\subsection{Localization of the actual Hermite form}

We first give the form estimates used to construct the numbers in
\eqref{bands:sums}. The corrected oscillator numbers satisfy $n\ge3$.
On a fixed center spectral value $\sigma$,
\[
 \frac{\sigma^2}{\sigma+Mn}
       =\frac{\sigma^2}{M}(n+\sigma/M)^{-1}.
\]
For every $b\ge0$, the norm $\norm{(n+b)^{1/2}w}$ is uniformly equivalent
to the oscillator $H^1$ norm with the additional mass $b\norm w^2$.
The product rule, bounded overlap, and
$\sum_m\abs{\nabla_t\zeta_m^j}^2\le C$ show that synthesis
$(v_m)\mapsto\sum_m\zeta_m^jv_m$ is bounded from the Hilbert sum of these
form spaces into one copy, uniformly in $b$. Duality gives
\[
 \sum_m\norm{(n+b)^{-1/2}\zeta_m^j w}^2
       \le C\norm{(n+b)^{-1/2}w}^2.
\]
Integrate this inequality in the spectral resolution of $S$, with
$b=\sigma/M$. The direct product rule handles the $n$ part of $J$.
The term $c_LS^2/T^2$ commutes with the normal cutoffs. Thus, for each of
the two corrected weights,
\begin{equation}\label{bands:normal-localization}
 \sum_m\norm{J^{1/2}\zeta_m^j w}^2
       \le C\norm{J^{1/2}w}^2.
\end{equation}
The constant is independent of $M,T$ and of the number of strips.

We also need scalar center multipliers. If $h$ is any of the fixed smooth
center functions used here, then
\begin{equation}\label{bands:center-commutator}
 \norm{[J^{1/2},h]J^{-1/2}}
       \le C_{L,h}(M^{-1/2}+T^{-1}).
\end{equation}
This is the multiplier estimate proved in Section~\ref{sec:shift}.
For clarity, its uniform summation uses
$[S^2,h]=-2\nabla h\cdot\nabla-\Delta_{\bar g}h$ and
$S[S,h]+[S,h]S=[S^2,h]$. The Sobolev shell estimate, the Sylvester
integral, and the weight ratios there give
\[
 \|Q_{s'}[J,h]J^{-1/2}Q_s\|
 \le C_{L,h}\rho^{-4}(M^{-1/2}+T^{-1}),\qquad
 \rho=\max(s'/s,s/s').
\]
Here $P/\sqrt J\le(S+Mn)^{-1/2}$ and
$c_LS/(T^2\sqrt J)\le\sqrt{c_L}/T$. The dyadic row and column sums
of $\rho^{-4}$ are numerical. Schur summation, followed by the
Sylvester integral for $\sqrt J\ge\sqrt3$, proves
\eqref{bands:center-commutator} componentwise, without multiplicity
loss. Its coefficient seminorms are independent of $M,T$ and of the
conductivity approximation.

For the finite multiplier family $\mathcal H$, including $k$ and
$k_\alpha\eta_\alpha^j/k$, set
$K_L^2=\sum_{h\in\mathcal H}C_{L,h}^2$. The total squared commutator
cost is at most $2K_L^2(M^{-1}+T^{-2})$. Given $\varepsilon>0$, choose
$M\ge4K_L^2\varepsilon^{-2}$ and then
$T\ge2K_L\varepsilon^{-1}$. Take $\varepsilon$ small relative to the
fixed bounds for $k^{\pm1}$; in particular
$\|J^{1/2}(kw)\|\le2\|kJ^{1/2}w\|$.
Commuting the center cutoffs, using numerical overlap, and applying
\eqref{bands:normal-localization} now gives
\begin{equation}\label{bands:localized-Y}
 \begin{split}
 \sum_{\alpha,m,j}Tk_\alpha^2
    \norm{J_{\mathrm{in}}^{1/2}(\chi_{\alpha m}^ju)}^2
       &\le C Y_e(u)^2,\\
 \sum_{\alpha,m,j}T
    \norm{J_{\mathrm{out}}^{1/2}(\chi_{\alpha m}^jv)}^2
       &\le C Y_f(v)^2.
 \end{split}
\end{equation}
All constants from the finite number of fixed multiplier derivatives
enter the choice of $M$, not the leading constant in this inequality.

\subsection{The flat projection and the spectral inequality}

Let $Q_s=1-\chi(S/s)$ be the actual reference spectral high pass.
For a function $w$ supported in one of the center buffers, finite
propagation for $\partial_\tau^2+1-\Delta$ gives, for every fixed integer
$N_0$, a comparison of full norms
\begin{equation}\label{bands:wave-comparison}
 \begin{split}
 \bigl|\norm{Q_sw}_{L^2(\bar g)}-\norm{P_sw}_{L^2(L^3\dd p)}\bigr|
       &\le C_{L,N_0}s^{-N_0}\norm w,\\
 \bigl|\norm{n^{1/2}Q_sw}-\norm{n^{1/2}P_sw}\bigr|
       &\le C_{L,N_0}s^{-N_0}\norm{n^{1/2}w}.
 \end{split}
\end{equation}
Indeed the even low pass is the integral of
$\widehat\chi(\tau)\cos(\tau S/s)$. The two waves agree inside the
common flat buffer for $|\tau|<d_Ls$, where $d_L>0$ is its reference
width: the wave energy inequality bounds normal flux by energy density.
For the remaining times both waves are contractions, giving error
\[
 2\|w\|\int_{|\tau|\ge d_Ls}|\widehat\chi(\tau)|\,d\tau
 \le C_{N_0}d_L^{-N_0}s^{-N_0}\|w\|.
\]
The oscillator commutes with both waves, proving the second line without
identifying functions outside the buffer.

The scalar inequality $S\le J+Mn$ and the spectral support of $Q_s$ give
\[
 s\norm{Q_sw}^2\le\norm{J^{1/2}w}^2
                               +M\norm{n^{1/2}Q_sw}^2.
\]
Writing $\epsilon_s=C_{L,N_0}s^{-N_0}$, the norm comparisons and
$J\ge n\ge1$ yield
\[
 s\|P_sw\|^2\le
 [2+(2s+4M)\epsilon_s^2]\|J^{1/2}w\|^2
       +4M\|n^{1/2}P_sw\|^2.
\]
Choose $N_0\ge2$ and $s_0(L,M)\ge2$ so that
$(2s+4M)\epsilon_s^2\le1$ for $s\ge s_0$. Then
\begin{equation}\label{bands:flat-mass-form}
 s\norm{P_sw}^2\le C\norm{J^{1/2}w}^2
                                  +CM\norm{n^{1/2}P_sw}^2.
\end{equation}
All subsequent differential estimates use the literal Fourier operator
$P_s$. Its complementary kernel is $(Ls)^3k_s(Lsp)$, where $k_s$ is
the inverse Fourier transform of
$\chi(\sqrt{s^{-2}+|\eta|^2})$. For $s\ge2$ these symbols have common
compact support and bounded derivatives, being constant near zero.
Integration by parts gives $\sup_s\int|y||k_s(y)|\,dy<\infty$.
Thus the kernel's first absolute moment is at most $C/(Ls)$, and Young's
inequality applied to $C(p,t)-C(p-h,t)$ gives
\begin{equation}\label{bands:first-moment}
 \norm{[P_s,C]w}_2\le C_Ls^{-1}\norm w_2.
\end{equation}
More precisely the bound is
$C(Ls)^{-1}\|\nabla_pC\|_\infty\|w\|_2$, uniformly in $t$ for the
fixed smooth coefficient matrices used below.

\subsection{A numerical local principal estimate}

On patch $\alpha$ use frozen physical coordinates
$(a_\alpha(p-p_\alpha),z)$, with constant derivatives
$\partial=(a_\alpha^{-1}\nabla_p,T\nabla_t)$. Let
$\|w\|_{H^1_{\alpha,m}}^2=\|\partial w\|^2+m^2\|w\|^2$ in flat
reference measure, and let $H^{-1}_{\alpha,m}$ be its dual.

For $\mathcal A=L_0$ or $L_0^*$, write locally
\[
 \mathcal A=\mathcal P+b^i\partial_i+c,
 \qquad \mathcal P=-\partial_i(A^{ij}\partial_j).
\]
At coincidence, the frozen principal symbol is, up to fixed orthogonal
changes and a numerical factor, the endpoint matrix
\[
 \begin{pmatrix}p_x&p_y\\p_y&-p_x\end{pmatrix},
 \qquad p_x=|\xi_x|^2,\quad p_y=|\xi_y|^2.
\]
Its squared modulus is $(p_x^2+p_y^2)I$, so the least singular value
is at least $(p_x+p_y)/\sqrt2$. The midpoint change has numerical
condition number, giving a lower bound $c|\xi|^2$ in frozen coordinates.
Refine the patches and the initial tube, at fixed $L$, until the principal
coefficients differ from their frozen values by a small numerical amount.
Extend them to the frozen matrix through fixed buffers. This auxiliary
extension agrees with the operator near the localized factors and is fixed
before $M$ and the final tube; it does not alter $J$.

For the frozen constant operator, Fourier transformation and the split
$|\xi|\ge m$, $|\xi|<m$ give
$\norm w_{H^1_{\alpha,m}}\le
C(\norm{\mathcal Pw}_{H^{-1}_{\alpha,m}}+m\norm w)$.
The divergence-form principal variation maps $H^1$ to $H^{-1}$ with
norm at most its coefficient supremum. Absorbing it proves
\begin{equation}\label{bands:principal}
 \norm w_{H^1_{\alpha,m}}
       \le C\left(\norm{\mathcal Pw}_{H^{-1}_{\alpha,m}}
                                      +m\norm w\right).
\end{equation}
The constant $C$ is numerical for both graph orientations. Adjoining
the principal matrix does not change its frozen singular values.

On a buffered strip, the lower coefficients obey
\[
 |b|\le Cm+C_L,\qquad
 |\partial b|+|c|\le Cm^2+C_Lm+C_L.
\]
These follow from $|\nabla\phi|\le Cm$, $|\nabla^2\phi|\le CT^2$
and the fixed metric, potential and density bounds. Dividing by the
indicated powers of $m$ gives first center derivatives bounded by $C_L$.
Since $m\ge T$, large $T$ makes the undifferentiated bounds numerical.
All constants are fixed on the initial tube, before its final reduction.

\subsection{Localized sources and their square sum}

Write $\mathcal A_e=L_0$, $\mathcal A_f=L_0^*$. For $0\le j\le3$ set
\[
 g_{\alpha m,j}^\omega=c_{\alpha,\omega}^{-1}
       \|\chi_{\alpha m}^j\mathcal A_\omega w_\omega\|_{H^{-1}_{\alpha,m}},
 \qquad
 (g_{\alpha m}^\omega)^2=\sum_{j=0}^3(g_{\alpha m,j}^\omega)^2.
\]
Then
\begin{equation}\label{bands:graph-sum}
 \sum_{\alpha,m}(g_{\alpha m}^e)^2\le C G_e(u)^2,
 \qquad
 \sum_{\alpha,m}(g_{\alpha m}^f)^2\le C G_f(v)^2.
\end{equation}
Indeed the dual synthesis map is
$(\varphi_{\alpha m,j})\mapsto
\sum c_{\alpha,\omega}^{-1}\chi_{\alpha m}^j\varphi_{\alpha m,j}$
into $X_f$ for $e$, and $X_e$ for $f$. The physical weight cancels
$c_{\alpha,\omega}^{-2}$ up to numerical patch ratios; cutoff derivatives
cost $Cm$, $D_T\asymp m$, and overlap is numerical. Fixed density terms
are absorbed by $m\ge T$. Every synthesized test lies in
$\mathcal U_{\mathrm{gr}}$, proving the restricted-dual bounds.
Define, with $J_e=J_{\mathrm{in}}$ and $J_f=J_{\mathrm{out}}$,
\[
 (d_{\alpha m}^\omega)^2
 =\sum_{j=0}^4T\kappa_{\alpha,\omega}^2
       \|J_\omega^{1/2}(\chi_{\alpha m}^jw_\omega)\|^2
       +(g_{\alpha m}^\omega)^2.
\]
Equations~\eqref{bands:localized-Y} and \eqref{bands:graph-sum} prove
\eqref{bands:sums}.

Fix one patch, strip, and orientation for the rest of the proof. Write
$w_j=\chi_{\alpha m}^jw_\omega$ and
$\Gamma=c_\omega g$. Then
\begin{equation}\label{bands:gamma-normalization}
 \kappa^2\Gamma^2=k_\alpha g^2.
\end{equation}
The oscillator potential on the strips and $J\ge n$ give, for all five
cutoffs,
\begin{equation}\label{bands:ordinary-mass}
 \norm{w_j}\le\frac{C\sqrt T}{\kappa m}d.
\end{equation}

The product rule gives an exact local source identity
\begin{equation}\label{bands:source-identity}
 \mathcal Pw_j=\chi_{\alpha m}^j\mathcal A w_\omega
         +m\sum_i\partial_i(C_{i,j}w_{j+1})
         +m^2C_{0,j}w_{j+1}.
\end{equation}
The matrices $C_{i,j},C_{0,j}$ have numerical suprema and first center
derivatives bounded by $C_L$. To verify the identity, put
$H^i=(\partial_l\chi)A^{li}+\chi b^i$ and take
\[
 mC_{i,j}=-A^{il}\partial_l\chi-H^i,
 \qquad m^2C_{0,j}=\partial_iH^i-\chi c.
\]
The next cutoff equals one near every coefficient support in this formula.
The derivative bounds follow from \eqref{bands:cutoffs} and the coefficient
bounds above.

Applying \eqref{bands:principal} without projection, and using the next
cutoff to include the mass term, yields
\[
 \norm{w_j}_{H^1_{\alpha,m}}
       \le C\Gamma+Cm\norm{w_{j+1}},\qquad 0\le j\le3.
\]
Thus, on increasing $T$ so that $T\ge C\sup_\alpha k_\alpha$, all the
unrestricted norms needed below satisfy
\begin{equation}\label{bands:ordinary-derivative}
 U_{\alpha m}:=\sum_{j=0}^3\norm{w_j}_{H^1_{\alpha,m}}
       \le\frac{C\sqrt T}{\kappa}d.
\end{equation}
This argument uses the graph term. It does not require the small
coefficient $c_LS^2/T^2$ in $J$ to dominate the physical center derivative.

\subsection{Projected ellipticity and the two enlargements}

Use the auxiliary principal extension on the whole flat space, with
sources already localized inside $\mathcal U_{\mathrm{gr}}$. No subsequent
spatial cutoff disturbs frequency support.

The flat multiplier $P_s$ commutes with all six frozen coordinate
derivatives and is bounded on $H^1_{\alpha,m}$ and its dual with numerical
norm. By \eqref{bands:first-moment},
\[
 \norm{[\mathcal P,P_s]w_j}_{H^{-1}_{\alpha,m}}
       \le C_Ls^{-1}\norm{w_j}_{H^1_{\alpha,m}}.
\]
Project \eqref{bands:source-identity} and commute the bounded coefficient
matrices through $P_s$. With
\[
 A_j(s)=\norm{P_sw_j},\qquad
 D_j(s)=\norm{P_sw_j}_{H^1_{\alpha,m}},
\]
the principal estimate gives
\begin{equation}\label{bands:projected-principal}
 D_j(s)\le C\Gamma+Cm A_{j+1}(s)+C_Ls^{-1}U_{\alpha m},
       \qquad 0\le j\le2.
\end{equation}
Here its own mass term is included in the next one by
$w_j=\chi_{\alpha m}^j w_{j+1}$ and
\eqref{bands:first-moment}. This explains the enlarged cutoff on the
right. It cannot be replaced by $A_j(s)$.

The projection preserves the normal support. Since the normal oscillator
is exactly the one in $t$, its form satisfies the numerical bound
\[
 \norm{n^{1/2}P_sw_j}^2
       \le CT^{-2}D_j(s)^2.
\]
Apply \eqref{bands:flat-mass-form} to $w_j$ and then use
\eqref{bands:projected-principal}. For $s\ge s_0(L,M)$,
\[
 A_j(s)^2\le
 \frac{C}{\kappa^2Ts}d^2+
 \frac{CM}{sT^2}\left(\Gamma^2+m^2A_{j+1}(s)^2
                             +C_Ls^{-2}U_{\alpha m}^2\right).
\]
By \eqref{bands:gamma-normalization}, the graph contribution fits into
the first term when $T\ge C M\sup_\alpha k_\alpha$.
By \eqref{bands:ordinary-derivative}, the commutator contribution has
relative size at most $C_LM/s^2$. Enlarge a fixed threshold in $s$ to
make it bounded numerically. We obtain
\begin{equation}\label{bands:recurrence}
 A_j(s)^2\le\frac{C}{\kappa^2Ts}d^2
          +\vartheta A_{j+1}(s)^2,
 \qquad
 \vartheta=C_{\mathrm b}M\frac{m^2}{sT^2},
\end{equation}
where $C_{\mathrm b}$ is numerical.

Apply \eqref{bands:recurrence} twice, and use
\eqref{bands:ordinary-mass} only on the terminal enlargement. For $j=0,1$,
\begin{equation}\label{bands:twice}
 \begin{split}
 A_j(s)^2
 &\le\frac{C(1+\vartheta)}{\kappa^2Ts}d^2
                      +\vartheta^2\norm{w_{j+2}}^2\\
 &\le\frac{C}{\kappa^2Ts}
       \left(1+\vartheta+C_{\mathrm b}^2M^2
                                  \frac{m^2}{sT^2}\right)d^2.
 \end{split}
\end{equation}
The terminal relative cost is
$\vartheta^2(T/m^2)(Ts)=C_{\mathrm b}^2M^2m^2/(sT^2)$; a single
iteration would leave a factor of order $M$. Four cutoffs suffice here;
the fifth supplies the unrestricted derivative estimate.

Choose $H_{L,M}$ so that it dominates $s_0(L,M)$,
$C_{\mathrm b}^2M^2$, the fixed commutator threshold above, and $C_L^2$.
Since $m\ge T$, the condition $s\ge H_{L,M}m^2/T^2$ makes all the brackets
in \eqref{bands:twice} numerical. This proves the projected mass estimate
for $j=0,1$. Insert the $j=1$ estimate into
\eqref{bands:projected-principal}. Its last term is absorbed by the mass
term because
\[
 \frac{C_L\sqrt T}{\kappa s}
       \le\frac{Cm}{\kappa\sqrt{Ts}}
\]
when $s\ge C_L^2$ and $m\ge T$. Hence
\[
 D_0(s)\le C\Gamma+\frac{Cm}{\kappa\sqrt{Ts}}d.
\]

In the frozen coordinates, a transported physical shifted derivative is
a numerical bounded smooth combination of the constant derivatives of
$w_0$, together with $m$ times bounded smooth multiples of $w_1$.
Fixed density terms are included after increasing $T$.
Moving these smooth factors through $P_s$ costs
$C_Ls^{-1}U_{\alpha m}$ by \eqref{bands:first-moment}.
The preceding estimates absorb this cost in the same way. The ordinary
version follows from \eqref{bands:ordinary-mass} and
\eqref{bands:ordinary-derivative}. This proves all of \eqref{eq:bands}.

At fixed parameters the ambient Hermite form controls local $H^1$, and
the weak operators are continuous into the restricted duals. Density of
the ambient smooth core extends the estimates to $E,F$, without imposing
support on the adjoint test.

\subsection{Calibration with physical coefficient frequencies}

The complementary low pass is supported in $|\xi|\le2Ls$ and equals
one on $|\xi|\le Ls/2$ for $s\ge2$. Test physical coefficient frequency
$\ell$ with $s=c\ell/L$, for small numerical $c$. The projected mass
cost is then $C\sqrt L/(\kappa\sqrt{T\ell})$ times $d$.

For the residual and scale bands $\ell\gtrsim a_\alpha m$,
the high-frequency condition follows from
\[
 H_{L,M}k_\alpha\frac m{T^2}\ll1.
\]
Since $m/T^2\lesssim T^{-1}+r$, first reduce the final tube after
$H_{L,M}$ has been fixed, and then increase $T$.
The unrestricted terminal term in \eqref{bands:twice} has relative size
$C_{L,M}k_\alpha m/T^2$ at this physical scale. Frequencies below the
stated threshold retain the first-line mass bounds of \eqref{eq:bands}.
Their summation belongs to the rough-form estimate in the next section.

%% file: rough.tex
\section{The two half-H\"older perturbations near the diagonal}\label{sec:rough}

We estimate the perturbation of the free pair by the two conductivity logarithms. The reference metric is exactly $L^2\,dp^2$ on these patches, so a Euclidean coefficient frequency $l$ corresponds to reference frequency $s\asymp l/L$. This conversion produces the small factor $L^{-1/2}$ at the endpoint. We first work with smooth compactly supported logarithms and obtain bounds independent of their higher derivatives.

\subsection{Expand before localizing}

For one forward entry from $I$ to $I\cup\{j\}$ suppress the overall sign and write
\[
 r_j=h_j-\ell_j,\quad \eta_j=e^{2r_j}-1,\qquad
 A_j=\nabla_j\ell_j,\quad C_j=\sum_{l\ne j}(2{\bf1}_{l\in I}-1)\nabla_j\ell_l,
 \qquad \mathcal D_\pm=\nabla_j\pm\nabla_j\phi .
\]
Here $r_j$ denotes a logarithmic residual and $r$ remains the physical distance.
On the whole enlarged tube the degree factors $B_j$ are one. For a scalar component $u$ and a test $v$ the exact weak form of this entry is
\[
 \int (1+\eta_j)
 \big(\mathcal D_-u-A_ju+C_ju+\mathbf b_j u\big)\cdot
 \overline{\big(\mathcal D_+v-A_jv-C_jv+\mathbf b_j v\big)}
                         \dd v_{g\times g}.
\]
Indeed the two factors differentiated in the weak form are $e^{-\phi}w_I$ and $e^\phi/w_{I\cup\{j\}}$. Their product times $\gamma_j$ is $e^{2r_j}$. For the adjoint interchange the arguments and conjugate. The constant rotations of the pair do not alter the estimates.

Write $Z=\mathcal D_-u$ and $Y=\overline{\mathcal D_+v}$. Subtract the free form. The terms independent of $\mathbf b_j$ and linear in the log give, after integration,
\begin{equation}\label{eq:pertlinear}
   (\Delta_j\ell_j)u\bar v+2r_j Z\cdot Y+C_j\cdot(uY-\bar v Z).
\end{equation}
The first term uses $-A_j\cdot\nabla_j(u\bar v)$ after the phase shifts cancel. This integration by parts precedes all localizations. The remainder independent of $\mathbf b_j$ is
\[
\begin{split}
  &(\eta_j-2r_j) Z\cdot Y
   -\eta_j A_j\cdot(Z\bar v+uY)+\eta_j C_j\cdot(uY-\bar vZ)\\
  &\hspace{35mm}+(1+\eta_j)(|A_j|^2-|C_j|^2)u\bar v .
\end{split}
\]
The remaining terms are
\[
 \eta_j\big(\mathbf b_j\cdot\nabla_j(u\bar v)+|\mathbf b_j|^2u\bar v\big)
                    -2(1+\eta_j)\mathbf b_j\cdot A_j u\bar v .
\]
In particular no derivative of the residual appears in this expansion.

\subsection{Sizes and center frequency of a log band}

Use the patches and strips of Section~\ref{sec:bands}, with
$m\asymp T+T^2r$, representative values $a,k$ satisfying $ak=L$, and
$R_j\asymp am$. Shrink the tube so endpoints lie in the enlarged patches.
A Euclidean dyadic log band $l\ge1$ has supremum $CHl^{-1/2}$ by its
mean-zero kernel; the initial low pass has a fixed bound by compact support.

The following are pointwise bounds in orthonormal physical frames. The principal constants are numerical.
\begin{itemize}
\item The residual uses $l\gtrsim am$ and costs $C H l^{-1/2}$.
\item The twice differentiated evaluation in $\Delta_j\ell_j$ has $l\lesssim am$ and costs $C H(l/a)^2 l^{-1/2}$. A single derivative of the smooth metric factors with just one derivative of the evaluation costs $C_L H(l/a) l^{-1/2}$.
\item A differentiation in the other variable or a derivative on the frequency cutoff requires $l\asymp am$. First derivatives then cost $C H m l^{-1/2}$ and second derivatives $C H m^2 l^{-1/2}$.
\end{itemize}
Terms in which a derivative falls on $\chi_0$ decay faster than any
power of $T$. Indeed, the low-pass kernel and its derivatives act
across the fixed gap between the transition and $\supp h_j$.
Here we used $r_j=\chi_0(h_j-\psi_0(D/R_j)h_j)$. The scale bounds follow from
$|\nabla\log D_T|\le CT^2/m$ and
$|\nabla^2\log D_T|\le CT^4/m^2$, using the short-distance Hessian of
$r^2$. Derivatives of $\log a$ are bounded at fixed $L$, so these costs
are $Cm,Cm^2$ for large $T$. Differentiating the logarithmic scale inserts
an annular multiplier with uniform convolution-kernel bounds. Evaluate
at the frozen scale only after differentiation.

The bounds imply
\[
 |r_j|\lesssim H(am)^{-1/2},\qquad
 |A_j|+|C_j|\lesssim Hm(am)^{-1/2}
\]
up to rapidly small errors. Since $|r_j|$ is small for large $T$, $|\eta_j-2r_j|\le C|r_j|^2$. With $d$ shifted derivatives the remainder coefficients therefore cost $C H^2 m^{2-d}/(am)$. The two unrestricted bounds of Section~\ref{sec:bands} put their combined contribution, relative to the graph norms, at most
\[
                  C H^2 T/(akm)= C H^2 T/(Lm).
\]
Terms with $\mathbf b_j$ or one smooth coefficient derivative in the evaluation have cost $O_{L,H}(T/m^{3/2})$. The initial band contributes $O_{L,H}(T/m^2)$ to the potential. These estimates use no frequency separation.

For the linear terms let $b_{l,m}$ be an annular log coefficient,
multiplied by a fixed compact buffer cutoff, and $B_{l,m}$ its size above.
We need the uniform leakage estimate, for small numerical $c>0$ and every
fixed $N$,
\[
 \|\mathbf1_{\{|D_p|<cl\}}b_{l,m}\|_\infty
       \le C_{L,N}l^{-N}B_{l,m}.
\]
Write $B_{l,m}=Hl^{-1/2}A_{l,m}$, where $A_{l,m}$ is the derivative
scale, for example $(l/a)^2$ for the principal potential. The kernel is
\[
 K_{l,m}(\zeta,\xi;t)=\int e^{i\Phi(p)}a_{l,m}(p,t,\xi)\,dp,
 \qquad \Phi=x_j(p,t/T)\cdot\xi-p\cdot\zeta.
\]
On the fixed coefficient buffer,
$\|\partial_p^\alpha a_{l,m}\|_\infty\le C_{L,\alpha}A_{l,m}$ and
$|\partial_p^\alpha R_j|/R_j\le C_{L,\alpha}$, uniformly in $T,m,l$.
Indeed $R_j=a(x_j)T\sqrt{1+|t|^2}$, so normalized center derivatives
only differentiate $a(x_j)$. Scale derivatives of $\psi_0(\xi/R_j)$
lie where $|\xi|\asymp R_j$; outside this region the residual multiplier
is constant. Physical derivatives of order at most two obey the same
normalized bounds: $\nabla r^2$ is a smooth linear combination of $z$
and its Hessian is smooth. After division by the stated powers of $m$,
center derivatives at fixed $t$ contain only smooth coefficients and the
bounded factors $t/\sqrt{1+|t|^2}$ and $(1+|t|^2)^{-1/2}$. No derivative
of the conductivity approximation is used.

Write the input annulus as $c_0l\le|\xi|\le C_0l$, with fixed numerical
constants. Shrink the initial tube so that $\|D_px_j-I\|\le1/4$, and take
$c\le c_0/4$. Then $|\nabla_p\Phi|\ge c_0l/2$ on $|\zeta|<cl$.
The integration operator
\[
 \mathcal V=\frac{\nabla_p\Phi}{i|\nabla_p\Phi|^2}\cdot\nabla_p,
 \qquad \mathcal V e^{i\Phi}=e^{i\Phi},\qquad
 \left|\partial_p^\alpha
       \frac{\nabla_p\Phi}{i|\nabla_p\Phi|^2}\right|
          \le C_{L,\alpha}l^{-1}
\]
therefore gives $|K_{l,m}|\le C_{L,N_0}A_{l,m}l^{-N_0}$ after $N_0$
integrations by parts. There are no boundary terms because the amplitude
has the fixed compact coefficient cutoff.

The original logarithms and their smooth approximations have
$\|h_j\|_2\le C H$ on a fixed support. Compare each value with a point
outside that support using the half-H\"older bound. Cauchy--Schwarz on
the input annulus and integration over the output ball now give
\[
 \|\mathbf1_{\{|D_p|<cl\}}b_{l,m}\|_\infty
 \le C_{L,N_0}l^3 A_{l,m}l^{-N_0}l^{3/2}\|h_j\|_2
 \le C_{L,N_0}B_{l,m}l^{5-N_0}.
\]
Taking $N_0\ge N+5$ proves the claim. The constants use finitely many
derivatives of the fixed geometry and cutoffs and the common support and
H\"older bounds, but no derivative of a smooth conductivity approximation.
For the potential bands, choose $N>3/2$ and sum
\[
 \frac{T}{km^2}\sum_{l\ge1}C_{L,N}l^{-N}
                       H(l/a)^2l^{-1/2}
       \le C_{L,H}\frac{T}{m^2}.
\]
Residual and scale bands start at $l\gtrsim am$. Choosing $N$ arbitrarily
large makes their low-frequency tails decay rapidly in $T$.

Insert $\sum_{\alpha,m}(\chi_{\alpha m}^0)^2=1$ on the perturbation
support, placing one cutoff on each factor after differentiation.
Only then project the two factors. The unitary product density cancels
and reference measure is constant. We include any fixed smooth density
factors in the coefficient above.
If both factors have frequencies below $cl/4$, their product pairs only
with the leakage just bounded. Otherwise one factor has a high projection
at reference frequency $s\asymp l/L$. These smooth projections have
uniform $L^2$ norms.

\subsection{The borderline sums}

We give the arithmetic on one strip with the square-summable local graph factors suppressed. As in Section~\ref{sec:bands}, put $\kappa=k$ on the input and $\kappa=1$ on the test. The unrestricted mass and derivative costs are $\sqrt T/(\kappa m)$ and $\sqrt T/\kappa$. For
$s\ge A_{L,M}m^2/T^2$ the high mass costs $C/(\kappa\sqrt{Ts})$, and the high derivative costs at most
\[
        C\left(\frac{\sqrt k}{\kappa}+\frac{m}{\kappa\sqrt{Ts}}\right)
                           +\frac{C_{L,M}\sqrt T}{\kappa s}.
\]
This is a weaker form of Proposition~\ref{bands:proposition}. We retain the final commutator term to display its vanishing contribution below. The bounds also cover shifted derivatives. Take $A_{L,M}$ to include the frequency threshold of that proposition and the fixed calibration constants. Shrink the tube afterwards so all $l\gtrsim am$ meet the high threshold. This is possible since $m/T^2\lesssim T^{-1}+r$ and $L/a=k$ is bounded at fixed $L$.

For the twice differentiated evaluation below that threshold, the unrestricted costs give
\[
   C H\sum_{l\lesssim L A_{L,M}m^2/T^2}
        (l/a)^2 l^{-1/2}\frac{T}{km^2}
       \le C_{L,M,H}\frac{m}{T^2}.
\]
For higher bands one high mass and one unrestricted mass give per band
\[
             C H\frac{(l/a)^2}{\sqrt l}\frac1{km\sqrt s}
                       \le \frac{C H}{\sqrt L}\frac{l}{am}.
\]
The sum over $l\lesssim am$ costs $C H/\sqrt L$. The second term of \eqref{eq:pertlinear} uses one high derivative and one unrestricted derivative, for a cost
\[
 \frac{C H}{\sqrt l}
       \left(\sqrt{T/k}+\frac{m}{k\sqrt s}
                           +\frac{C_{L,M}T}{k s}\right).
\]
On $l\gtrsim am$ the first two contributions sum to $C H/\sqrt L$, using $m\gtrsim T$, and the last is $O_{L,M,H}(T^{-1/2})$. A factor $m$ arising from a differentiated scale is paired with a mass instead of a derivative. At $l\asymp am$ this costs no more, including the possibility that the high factor is the mass. This treats all terms of \eqref{eq:pertlinear}.

Sum over the strips and patches by Cauchy--Schwarz in the local graph factors. With $\delta$ the final small normal radius, the total bound for the perturbation is
\[
 |\langle(L_\gamma-L_0)u,v\rangle|
 \le \left[C\left(H/\sqrt L+H^2/L\right)+C_{L,M,H}\delta
                   +o_{L,M,H,\delta}(1)\right]E(u)F(v).
\]
The last term tends to zero as $T\to\infty$ and includes terminal-cutoff
commutators. The coefficient of $\delta$ is fixed before the final tube.
Following Section~\ref{sec:system}, take $L$ large enough to make
$C(H/\sqrt L+H^2/L)$ small. Once the initial tubes, cover, $c_L$,
$M$ and $A_{L,M}$ are fixed, choose $\delta$ so that $C_{L,M,H}\delta$ and
$A_{L,M}(\sup k)\delta$ are small and all strip enlargements remain in
the graph tube. Finally increase $T$ past every fixed threshold, including
terminal-cutoff thresholds. These choices are uniform over the prescribed
smooth approximations.

Absorbing in \eqref{eq:weakfree} gives $E(u)\le C\|L_\gamma u\|_{F'}$. For a test $v\in F$, a cutoff equal to one on the support of $u$ has cost at most $C_*\sqrt T\,F(v)$ in $X$ by \eqref{eq:XY}. Using the other side of \eqref{eq:XY} on $u$ gives \eqref{eq:product} for inputs supported in the final inner tube.

%% file: away.tex
\section{The estimate at positive separation}\label{sec:away}

We absorb the rough perturbation on each separated coordinate patch
before comparing neighboring norms, keeping its leading constant
independent of the metric.

Put $\tau=T^{-2}$ and $p=q'(r)$. On $r\ge\delta>0$ we use the semiclassical
Sobolev norms associated with $g\oplus g$. Thus
\[
 \norm{u}_{H_\tau^1}^2=\norm{u}_2^2+
                         \tau^2\norm{\nabla u}_2^2,
 \qquad
 \norm{F}_{H_\tau^{-1}}
 =\sup_{\norm{v}_{H_\tau^1}=1}|\langle F,v\rangle|.
\]
Pair norms include both components; $\delta$ is fixed after the metric.
Constants $C_*$ may depend on $\delta$, the metric, cutoffs, ellipticity
bounds, and the half-H\"older bound $H$, but are uniform over the smooth
logarithm approximations. Constants $c,C$ depend only on dimension and
the initial support buffers.

\subsection{Endpoint scales and the degree factors}

Define the positive functions
\[
 \begin{split}
 H_{\mathrm{g}}(x)&=L+b(x)+L^2f(x)
                         (L^{-2}+|x|^2)^{1/2},\\
 F_{\mathrm{g}}(x)&=b(x)^2+L^2f(x)(1+L^2|x|^2),\\
 \rho(x)&=\frac{a(x)}{H_{\mathrm{g}}(x)},\qquad
 d(x)=\frac{F_{\mathrm{g}}(x)}{a(x)H_{\mathrm{g}}(x)}.
 \end{split}
\]
For fixed $L$, $\rho,d$, their reciprocals and the covariant derivatives
used below are bounded. At the complete end, factor $b$ from
$H_{\mathrm{g}}$ and $b^2$ from $F_{\mathrm{g}}$: $b\to\infty$,
while $f$ and its Euclidean derivatives remain bounded. On compact
subsets use smoothness and positivity.

The curvature formula of Section~\ref{sec:geometry} gives
\begin{equation}\label{away:eq:curvature}
 -\operatorname{Sec}_g(x)\ge
 c\frac{F_{\mathrm{g}}(x)}{a(x)^2}
 =c\frac{d(x)}{\rho(x)},
 \qquad -\operatorname{Sec}_g(x)\ge c k(x)^2.
\end{equation}
We shall use two further inequalities with numerical constants,
\begin{equation}\label{away:eq:scale}
 d\rho\le C,\qquad ad\ge cL.
\end{equation}
Indeed, with $t=L|x|$,
$H_{\mathrm{g}}=L+b+Lf\sqrt{1+t^2}$ and
$F_{\mathrm{g}}=b^2+L^2f(1+t^2)$. Since $f\ge1$,
$F_{\mathrm{g}}\le CH_{\mathrm{g}}^2$; it also controls
$L^2,Lb,L^2f\sqrt{1+t^2}$, giving $F_{\mathrm{g}}\ge cLH_{\mathrm{g}}$.

The Euclidean logarithmic gradients of $a,b,f,H_{\mathrm{g}},F_{\mathrm{g}}$
and $k$ are bounded by $CH_{\mathrm{g}}$, allowing dependence on the
fixed transition in $\lambda=L+\chi_\infty b$. Thus
\[
 |\nabla_g\rho|\le C,
 \qquad |\nabla_g\log Z|\le C/\rho
 \quad (Z=a,\rho,d,k).
\]
For sufficiently small numerical $\eta>0$, these functions vary by
numerical factors along segments of length at most $4\eta\rho(x)$
from $x$: first $\rho(x)/2\le\rho\le2\rho(x)$ by the gradient bound,
then integrate the logarithmic gradients.

We call a pair long when
\begin{equation}\label{away:eq:long}
 r\ge2\eta\max(\rho(x),\rho(y)).
\end{equation}
Otherwise it is short, and the geodesic lies in the comparison
neighborhood of the endpoint with larger $\rho$; the endpoint quantities
are therefore comparable. Choose $q'=r$ for $r\le2\eta\sup\rho$,
subsequently increasing smoothly to a positive constant, so $q''\ge0$.

Choose the enlarged diagonal tube small enough to admit a smooth
cutoff $\vartheta(r)$ vanishing there and equal to one for
$r\ge r_B$, with $r_B<\eta\inf\rho$. For the whole degree complex set
\begin{equation}\label{away:eq:degree}
 B_x(x,y)=d(x)^{-\vartheta(r)/2},\qquad
 B_y(x,y)=d(y)^{-\vartheta(r)/2}.
\end{equation}
These are smooth across the diagonal, with bounded derivatives and
reciprocals for fixed choices. On long pairs $B_j^2d_j=1$; on short
pairs $B_x/B_y$ lies between numerical positive constants.

The degree multipliers from Section~\ref{sec:system} are
\begin{equation}\label{away:eq:exact-gauge}
 w_I=
 \exp\left(\sum_{j=x,y}(2\mathbf 1_{j\in I}-1)\ell_j\right)
 \prod_{j\in I}B_j^{-1}.
\end{equation}
Conjugate the differential in direction $j$ by $w_{I\cup\{j\}}^{-1}$
on the left and $w_I$ on the right, then form its adjoint; no
separated-variable commutation of $B_j$ is assumed.

\subsection{The distance Hessian and the characteristic form}

Parallel transport along the connecting geodesic identifies the
transverse endpoint spaces.

\begin{lemma}\label{away:lem:index}
For a long pair the transverse part of $\Hess q(r)$ satisfies
\[
 \Hess q(r)[(v_x,v_y)]\ge
 cp\bigl(d(x)|v_x|^2+d(y)|v_y|^2\bigr).
\]
For a short pair it satisfies
\[
 \Hess q(r)[(v_x,v_y)]\ge
 c\bigl(|v_x-\Pi v_y|^2+
          k(x)^2r^2(|v_x|^2+|v_y|^2)\bigr).
\]
The radial block is exactly $q''$ times the relative radial square.
\end{lemma}

\begin{proof}
For transverse endpoint values the Hessian of distance is the minimum
of the index form
\[
 \int_0^r\left(|J'|^2-
       \langle R(J,\dot\gamma)\dot\gamma,J\rangle\right)\dd s.
\]
On an endpoint interval of length $t$ with curvature at most
$-\alpha^2$, free minimization at the other end gives
$\alpha\tanh(\alpha t)|J(0)|^2$: the scalar minimizer of
$\int_0^t(|j'|^2+\alpha^2|j|^2)\dd s$ satisfies $j'(t)=0$.

For a long pair use disjoint intervals of lengths
$\eta\rho(x)$ and $\eta\rho(y)$. Equations
\eqref{away:eq:curvature}--\eqref{away:eq:scale} and the local
comparisons give at the first endpoint
\[
 c\sqrt{d/\rho}\tanh(c\eta\sqrt{d\rho})\ge c'd.
\]
Apply the same bound at the other endpoint, discard the nonnegative
middle integral, and multiply by $q'=p$.

For a short pair the curvature on the whole segment is at most
$-ck(x)^2$. The derivative part of the index form is at least
$|v_x-\Pi v_y|^2/r$. Apply the endpoint minimization on the two
quarter-segments as well. Since $kr\le C\eta$, it gives
$ck^2r(|v_x|^2+|v_y|^2)$. Half the sum of these two bounds remains a
lower bound. Multiplication by $q'=r$ proves the second assertion.
The radial block is $q''\dd r\otimes\dd r$, since that of distance
vanishes.
\end{proof}

For the free principal calculation set
\[
 A_j=B_j e^{q/\tau}(-\tau^2\Delta_{g,j})e^{-q/\tau},
 \qquad
 M_{0,\tau}(u,v)=(A_x^*u+A_y^*v,\ A_yu-A_xv).
\]
The exact degree-conjugated free matrix differs by $O_*(\tau)$ from
$H_\tau^1$ to $H_\tau^{-1}$, and to $L^2$ as a differential operator:
differentiating $B_j$ replaces a semiclassical derivative by
$\tau\nabla\log B_j$, while the potential is $\tau^2V_g$.
This also holds in the transition of $\vartheta$.

We use an inner product linear in the first argument. For arbitrary
scalar operators $A_x,A_y$, expansion gives the exact identity
\begin{equation}\label{away:eq:square}
\begin{split}
 \norm{M_{0,\tau}(u,v)}^2={}&
 \sum_{j=x,y}\bigl(\norm{A_j^*u}^2+\norm{A_j^*v}^2\bigr)\\
 &+\langle[A_y^*,A_y]u,u\rangle
  +\langle[A_x^*,A_x]v,v\rangle
  +2\operatorname{Re}\langle[A_y,A_x^*]u,v\rangle.
\end{split}
\end{equation}
At a point write $\eta_j=\nabla_jq$ and
\[
 a_j(\xi)=B_j\bigl(|\xi_j|_g^2-p^2+
                              2i\langle\xi_j,\eta_j\rangle\bigr).
\]
The common characteristic set is
\begin{equation}\label{away:eq:char}
 |\xi_x|_g=|\xi_y|_g=p,
 \qquad \xi_x\perp\eta_x,\quad\xi_y\perp\eta_y.
\end{equation}
With $\tau D=-i\tau\partial$, the commutator symbol divided by $\tau$
in \eqref{away:eq:square}, restricted to this set, is eight times the
Hermitian Hessian form on
\begin{equation}\label{away:eq:hessian-form}
 \bigl(B_xv(\xi_x^\sharp+i\eta_x),
             -B_yu(\xi_y^\sharp+i\eta_y)\bigr).
\end{equation}
The diagonal bracket is
$8B_j^2(\Hess_{jj}q(\xi_j,\xi_j)+
\Hess_{jj}q(\eta_j,\eta_j))$. The mixed bracket is minus eight times
the corresponding mixed sum, multiplied by $B_xB_y$. Transverse--radial terms vanish; derivatives of $B_j$ multiply a scalar
symbol vanishing on \eqref{away:eq:char}. Differentiate
$|\xi_j|^2-|\eta_j|^2+2i\xi_j\cdot\eta_j$ in normal frames and use
$\sigma([A,B])=(\tau/i)\{a,b\}+O(\tau^2)$ to obtain these invariant
formulas.

At a long pair Lemma~\ref{away:lem:index} and $B_j^2d_j=1$ bound
\eqref{away:eq:hessian-form} below by
$cp^3(|u|^2+|v|^2)$. For a short pair put
$D=(B_xB_y)^{1/2}$ at that point and
$s=\xi_x+\Pi\xi_y$. For $|\xi_x|=|\Pi\xi_y|=p$ and complex $\alpha,\beta$, the relative
square satisfies
\[
 |\alpha\xi_x-\beta\Pi\xi_y|^2+p^2|\alpha+\beta|^2
 \ge\tfrac12|s|^2(|\alpha|^2+|\beta|^2).
\]
Its Hermitian matrix has diagonal $2p^2$, off-diagonal
$p^2-\xi_x\cdot\Pi\xi_y$, and smaller eigenvalue $|s|^2/2$.
Taking $\alpha=B_xv$, $\beta=-B_yu$, $p=r$ gives
\begin{equation}\label{away:eq:short-char}
 cD^2p^3\left(k^2r+\frac{|s|^2}{rp^2}\right)(|u|^2+|v|^2)
\end{equation}
for the characteristic commutator.

\subsection{A local weak estimate with a numerical constant}

At a pair with $r\ge\delta/2$, rescale affine endpoint coordinates by
the central $a$ and rotate to a $g$-orthonormal basis. A unitary density
change gives Lebesgue measure without changing the principal calculation;
coordinate and density derivatives have fixed bounds. Freeze $p,r,k,D$
and parallel transport at the center.

Choose a smooth nonnegative function $\sigma$ equal to its argument on
$[0,9]$ and to a positive constant on $[16,\infty)$, with
$\sigma(t)\ge c\min(t,1)$. Put $\Xi=(\xi_x,\xi_y)$ and
$s=\xi_x+\Pi_0\xi_y$. Choose a smooth function $\widetilde\sigma(\Xi)$
which equals $\sigma(|s|^2/p^2)$ for $|\Xi|\le3p$, is a fixed positive
constant for $|\Xi|\ge5p$, and is bounded below by
$c\min(|s|^2/p^2,1)$. Define $W$ by
\begin{equation}\label{away:eq:W}
 W(\Xi)^4=p^3(1+|\Xi|^2/p^2)^2
 \begin{cases}
 1,&\text{at a long center},\\
 D^2\bigl(k^2r+r^{-1}\widetilde\sigma(\Xi)\bigr),
       &\text{at a short center}.
 \end{cases}
\end{equation}
The positive order-one elliptic symbol $W$ has bounds uniform over the
eventual cover. Its modification for $|\Xi|\ge3p$ ensures isotropic
symbol bounds without changing the common characteristic set.

\begin{lemma}\label{away:lem:free-local}
There are nested coordinate patches about every pair with $r\ge\delta$
such that, for inputs supported in the smaller patch and all sufficiently
small $\tau$,
\begin{equation}\label{away:eq:free-local}
 \sqrt\tau\norm{W(\tau D)u}_2
 \le C_0\norm{W(\tau D)^{-1}\tau^2\mathcal M_T^{(0)}u}_2.
\end{equation}
Here $\mathcal M_T^{(0)}$ is the exact free matrix with the degree factors
\eqref{away:eq:degree}. The constant $C_0$ is numerical. Patch sizes and
the upper bound on $\tau$ may depend on all fixed choices.
\end{lemma}

\begin{proof}
Let $C_{\mathrm{com}}(\Xi)$ denote the Hermitian principal commutator
matrix divided by $\tau$ at the center. The characteristic bounds above,
compactness of the set \eqref{away:eq:char}, and ellipticity off that set
give
\begin{equation}\label{away:eq:constant-symbol}
 cW(\Xi)^4I\le C_{\mathrm{com}}(\Xi)
                         +C_*\sum_j|a_j(\Xi)|^2I
 \quad\text{for every }\Xi.
\end{equation}
Retain half the numerical characteristic bound on a geometry-dependent
neighborhood, then choose $C_*$ on the remaining bounded set by
compactness. At infinity the scalar squares are elliptic of order four
and the commutator has order at most three. Thus $c>0$ is numerical.

Retain a fraction $\tau C_*<1$ of the scalar squares in
\eqref{away:eq:square}. Together with the commutators, these equal the
Weyl quantization of $\tau(C_{\mathrm{com}}+C_*\sum_j|a_j|^2I)$,
up to $C_*\tau^2\norm{u}_{H_\tau^2}^2$ in quadratic form.
Indeed, integration by parts in these degree-four polynomials gives an
extra $\tau$ whenever a coefficient is differentiated.

Freeze only the retained symbols. Write
$Q(X,\Xi)=\sum_{|\alpha|\le4}Q_\alpha(X)\Xi^\alpha$, including the
fixed coefficient $C_*$ in its definition. If
$\max_\alpha\|Q_\alpha-Q_\alpha(X_0)\|_\infty\le\varepsilon_*$,
integration by parts in each monomial gives
\[
 \bigl|\langle\operatorname{Op}_\tau^w(Q-Q(X_0,\cdot))u,u\rangle\bigr|
 \le C\varepsilon_*\|u\|_{H_\tau^2}^2
       +C_*\tau\|u\|_{H_\tau^2}^2.
\]
Undifferentiated coefficients cost $\varepsilon_*$ with at most two
semiclassical derivatives on each factor; differentiated coefficients
have an extra $\tau$, and at most four derivatives occur. The total
freezing error is therefore
$C\tau\varepsilon_*\|u\|_{H_\tau^2}^2+C_*\tau^2\|u\|_{H_\tau^2}^2$.
The frozen inequality and Plancherel give
\begin{equation}\label{away:eq:free-strong-local}
 \norm{M_{0,\tau}u}_2^2\ge c\tau\norm{W(\tau D)^2u}_2^2.
\end{equation}
To keep the lower constant numerical, set
$m_* = \inf_\Xi W(\Xi)^4/\langle\Xi\rangle^4>0$, and let $c_0$ be
the constant in \eqref{away:eq:constant-symbol}. For the Bessel norm
$\|u\|_{H_\tau^2}=\|\langle\tau D\rangle^2u\|_2$,
$m_*\|u\|_{H_\tau^2}^2\le\|W(\tau D)^2u\|_2^2$.
First choose $C\varepsilon_*\le c_0m_*/4$, then
$C_*\tau\le c_0m_*/4$ and $\tau C_*<1$. The lower constant is
at least $c_0/2$; only the patch and $\tau$ threshold depend on geometry.
The $O_*(\tau)$ difference between the model and exact free matrices
is absorbed in the same order.

We next lower the order. Extend the smooth coefficients through a larger
coordinate buffer with bounded derivatives. The Fourier multiplier
$W^{-1}$ satisfies
$|\partial_\Xi^\alpha W^{-1}|\le C_{*,\alpha}
\langle\Xi\rangle^{-1-|\alpha|}$. For a smooth compact coefficient
$c$, the mean value theorem gives
\[
 |W^{-1}(\tau\xi)-W^{-1}(\tau\zeta)|
 \le C_*\tau|\xi-\zeta|
       \langle\tau(\xi-\zeta)\rangle^2
       \langle\tau\zeta\rangle^{-2}.
\]
Multiplying by two semiclassical derivative symbols and applying Young's
inequality to $\widehat c(\xi-\zeta)$ gives
\[
 \norm{[\tau^2\mathcal M_T^{(0)},W(\tau D)^{-1}]u}_2
 \le C_*\tau\norm{u}_2.
\]
Lower-order terms obey the same bound. Between separated supports,
repeated integration by parts in the Fourier kernel gives arbitrary
powers of $\tau$ into $H_\tau^2$.

Apply \eqref{away:eq:free-strong-local} to $\chi W(\tau D)^{-1}u$,
with $\chi$ supported in the larger patch and equal to one near the
input support. The tail estimate replaces $W^2\chi W^{-1}u$ by $Wu$
up to $O_*(\tau^N)\|u\|_2$ for any $N$. Both commutators cost
$C_*\tau\|u\|_2$; since $\|u\|_2\le C_*\|Wu\|_2$, decreasing
$\tau$ proves \eqref{away:eq:free-local} with numerical $C_0$.
\end{proof}

\subsection{The rough weak form on a fixed patch}

Keep $W$ fixed at the patch center.

\begin{lemma}\label{away:lem:rough-local}
For any fixed $\nu>0$, the patches in Lemma~\ref{away:lem:free-local}
can be made smaller so that
\begin{equation}\label{away:eq:rough-local}
 \left|\left\langle
   \tau^2(\mathcal M_T-\mathcal M_T^{(0)})u,v\right\rangle\right|
 \le\left(C\frac{H}{\sqrt L}+\nu+C_*\sqrt\tau\right)
          \sqrt\tau\norm{Wu}_2\norm{Wv}_2.
\end{equation}
The input $u$ is supported in the smaller patch. The test $v$ is arbitrary
in the local Fourier form domain. The constant $C$ is numerical.
\end{lemma}

\begin{proof}
Write $e_j=h_j-\ell_j$ and use the scaled shifted derivatives
\[
 \mathcal D_{j,\pm}=\tau\nabla_j\pm\nabla_jq.
\]
For a degree entry in direction $j$, the exact weak pairing has scalar
prefactor $B_je^{2e_j}$. The two differentiated factors have shifts
$-\tau\nabla_j\ell_j$ on both sides, opposite signs on the derivative
of the other logarithm, and the smooth shifts
\[
 \tau\mathbf b_j-\tau\sum_{l\in I}\nabla_j\log B_l,
 \qquad
 \tau\mathbf b_j+\tau\sum_{l\in I\cup\{j\}}\nabla_j\log B_l.
\]
The phase signs are minus and plus, respectively. For adjoint entries,
interchange input and test and conjugate. Differentiating
\eqref{away:eq:exact-gauge} gives this formula, including the cross
derivatives of $B_j$.

The smoothing frequency $a(x_j)\tau^{-1}\sqrt{p(r)^2+\tau}$ has
bounded logarithmic derivatives on a fixed separated patch. Scale
differentiation contributes $O_*(\sqrt\tau)$ to the unscaled smoothed
logarithm derivative, versus $O_*(\tau^{-1/2})$ from the evaluation
point. Other-endpoint derivatives are therefore lower order.

Fix the central frequency
\[
 R_j=\frac{a_{j,0}p_0}{\tau},
 \qquad
 \ell_j^0=\psi_0(D_E/R_j)h_j,
 \qquad e_j^0=h_j-\ell_j^0.
\]
If the relative variation of the scale and smooth coefficients, after
replacing $\sqrt{p^2+\tau}$ by $p$, is at most $\varepsilon_*$,
kernel cancellation gives
\[
 \begin{split}
 |\ell_j-\ell_j^0|&\le
          C_*\varepsilon_*\sqrt\tau+O_*(\tau^{3/2}),\\
 |\nabla_j\ell_j-\nabla_j\ell_j^0|&\le
          C_*\varepsilon_*\tau^{-1/2}+O_*(\sqrt\tau).
 \end{split}
\]
Uniformly in the logarithm approximations, the kernel $K_{m,R}$ of
$\nabla_E^m\partial_{\log R}S_R$, $S_R=\psi_0(D_E/R)$, has integral
zero and, for $m=0,1$, satisfies
\[
 \int |z|^{1/2}|K_{m,R}(z)|\,\dd z\le C_mR^{m-1/2}.
\]
Subtract $h_j(x)$ inside the convolution to obtain
$\|\nabla_E^m\partial_{\log R}S_Rh_j\|_\infty\le C_mHR^{m-1/2}$.
Integration between comparable scales gives
\[
 \|\nabla_E^m(S_R-S_{R_0})h_j\|_\infty
 \le C_mH|\log(R/R_0)|R_0^{m-1/2}.
\]
Variable scale adds $(\partial_{\log R}S_Rh_j)\nabla\log R
=O_*(R^{-1/2})$. Since $R\asymp_*\tau^{-1}$ and replacing
$\sqrt{p^2+\tau}$ by $p$ changes $\log R$ by $O_*(\tau)$, both
estimates follow. Spatial cutoff errors decrease rapidly in $R_j$,
their derivatives being separated from the logarithmic support.

Freeze the smooth coefficients in the weak pairing, using the affine
coordinates chosen above. Its linear part, apart from the entry factor
$B_{j,0}$, is
\begin{equation}\label{away:eq:linear-pairing}
 \int 2e_j^0\mathcal D^0_{j,-}f\cdot
                         \overline{\mathcal D^0_{j,+}g}\dd X
 +\frac{\tau^2}{a_{j,0}^2}
                         \int(\Delta_E\ell_j^0)f\overline g\dd X.
\end{equation}
Here $\mathcal D^0_{j,\pm}=\tau\nabla_{X_j}\pm\eta_{j,0}$.
Before inserting cutoffs, combine the first-derivative terms: their
phase shifts cancel, and
$-\tau^2\int\nabla\ell_j^0\cdot\nabla(f\overline g)$ gives the
potential. No derivative falls on $e_j$.

The residual and scaled smoothed derivative are $O_*(\sqrt\tau)$;
their quadratic products and $e^{2e_j}-1-2e_j$ are $O_*(\tau)$.
Smooth shifts carry $\tau$, and other-endpoint and scale derivatives
are lower order as above. Expanding the weak products and subtracting
the frozen linear part therefore leaves pairings of $u$ or $\tau Du$
with $v$ or $\tau Dv$, whose coefficients are bounded by
$C_*(\varepsilon_*\sqrt\tau+\tau)$. Their absolute values are at most
\[
 C_*(\varepsilon_*\sqrt\tau+\tau)
             \|u\|_{H_\tau^1}\|v\|_{H_\tau^1}
 \le C_*'(\varepsilon_*\sqrt\tau+\tau)\|Wu\|_2\|Wv\|_2.
\]
Here $\inf_\Xi W(\Xi)^2/\langle\Xi\rangle^2>0$ is fixed; no
unsmoothed logarithm is differentiated. Choose
$C_*'\varepsilon_*\le\nu/2$. Only this freezing error uses a
geometry-dependent choice; the leading bound below is numerical.

For \eqref{away:eq:linear-pairing}, each logarithmic dyadic annulus
$l\ge2$ has $L^\infty$ norm at most $CHl^{-1/2}$. Frozen potential
bands have $l\lesssim R_j$ and coefficient bound
\begin{equation}\label{away:eq:potential-band}
 CH(\tau/a_{j,0})^2l^{3/2}.
\end{equation}
The residual bands have $l\gtrsim R_j$ and bound $CHl^{-1/2}$.
Use mean-zero kernels and their first two derivative moments. The unit
potential band contributes $O_*(\tau^2)$ to the remainder.

For a long patch \eqref{away:eq:W} gives directly
\[
 \norm{\mathcal D^0_{j,\pm}w}\le Cp^{1/4}\norm{Ww},
 \qquad \norm{w}\le Cp^{-3/4}\norm{Ww}.
\]
Summing the residual sizes yields $CH R_j^{-1/2}$, and summing
\eqref{away:eq:potential-band} yields
$CH(\tau/a_j)^2R_j^{3/2}$. Since $B_j=d_j^{-1/2}$, either contribution
is bounded by
\[
 CH\sqrt{\frac{\tau}{a_jd_j}}\norm{Wf}\norm{Wg}
 \le CH\sqrt{\frac{\tau}{L}}\norm{Wf}\norm{Wg}.
\]
No coordinate or conformal ratio from the other endpoint occurs here.

On a short patch use the simultaneous frequency $s=\xi_x+\Pi_0\xi_y$.
An endpoint-$j$ coefficient band shifts $s$ by a vector of length
comparable to $\tau l/a_{j,0}$. Indeed, in affine coordinates
$c=(X_x+\Pi_0X_y)/2$, $z=X_x-\Pi_0X_y$, it is an ordinary Fourier
annulus in $c$ at fixed $z$.

Before projecting, insert fixed argument buffers valued in $[0,1]$.
The test buffer has $W$ norm at most $\|Wv\|+C_*\tau\|v\|$, by
the commutator argument of Lemma~\ref{away:lem:free-local} with an
order-one multiplier. Leave the coefficients uncut. Two factors with
simultaneous frequencies below a small numerical multiple of $l/a_{j,0}$
cannot pair with this annulus. Thus split the pairing into two terms,
each with one factor above semiclassical frequency $c\tau l/a_{j,0}$.

Put $t=l/R_j$. Formula \eqref{away:eq:W} gives for an unrestricted factor
and a high factor, respectively,
\begin{equation}\label{away:eq:two-derivative-costs}
 \begin{split}
 \norm{\mathcal D^0_{j,\pm}w}
 &\le CD^{-1/2}p^{1/4}(k^2r)^{-1/4}\norm{Ww},\\
 \norm{\mathcal D^0_{j,\pm}P_lw}
 &\le CD^{-1/2}p^{1/4}r^{1/4}
                       \min(t,1)^{-1/2}\norm{Ww}.
 \end{split}
\end{equation}
Mass bounds gain $p^{-1}$. Here $P_l$ cuts off smoothly above that
threshold and commutes with the frozen derivatives and $W$.
The bounds follow pointwise from \eqref{away:eq:W} and
$\widetilde\sigma\ge c\min(|s|^2/p^2,1)$.

The product of the two derivative costs is
$CD^{-1}p^{1/2}k^{-1/2}\min(t,1)^{-1/2}$. Multiplication by $B_j$ costs
at most $CD$, because the two endpoint degree factors are numerically
comparable in the short region. A residual band with $t\gtrsim1$
therefore contributes at most
\begin{equation}\label{away:eq:residual-cost}
 CH\sqrt{\frac{\tau}{a_jk}}\,t^{-1/2}
                                  \norm{Wf}\norm{Wg}.
\end{equation}
For a potential band with $t\lesssim1$, the two mass costs have an
additional $p^{-2}$. Multiplication by
\eqref{away:eq:potential-band} gives
\begin{equation}\label{away:eq:potential-cost}
 CH\sqrt{\frac{\tau}{a_jk}}\,t
                                  \norm{Wf}\norm{Wg}.
\end{equation}
Indeed,
$H\tau^2a_j^{-2}l^{3/2}p^{-3/2}k^{-1/2}t^{-1/2}
=H\sqrt{\tau/(a_jk)}\,t$ since $R_j=a_jp/\tau$.
Both dyadic sums have numerical constants. On a short pair,
$a_jk\asymp a_jk_j=\lambda_j\ge L$ by the comparison of
$k$ along the segment joining the two endpoints.
Sum the fixed number of entries and absorb buffer errors into
$C_*\tau$ to obtain \eqref{away:eq:rough-local}.
\end{proof}

\subsection{Local absorption and the cover}

\begin{proposition}\label{away:prop:local}
There is a numerical constant $C_1$ such that, if
$L\ge C_1(1+H)^2$, the following assertion holds. For every fixed
$\delta>0$ compatible with the enlarged tube and degree transition,
there is a uniformly locally finite family of nested patches covering
$\{r\ge\delta\}$, with larger patches contained in
$\{r\ge\delta/2\}$, such that
\begin{equation}\label{eq:away}
 \norm{u}_X\le C_*T\norm{\mathcal M_Tu}_{X'}
\end{equation}
for all smooth inputs supported in any smaller patch and all sufficiently
large $T$. The constants and the lower threshold for $T$ are common to
the family and to the logarithm approximations. The source norm may be
taken on the full product. The family has bounded overlap and admits
smooth subordinate cutoffs whose derivatives have common fixed bounds.
\end{proposition}

\begin{proof}
Choose $L$ so that $C_0CH/\sqrt L\le1/8$, with the constants from
Lemmas~\ref{away:lem:free-local} and~\ref{away:lem:rough-local}.
Choose the freezing tolerance so that $C_0\nu\le1/8$, and then take
$\tau$ small enough that $C_0C_*\sqrt\tau\le1/8$.
Taking the supremum of \eqref{away:eq:rough-local} over tests with
$\norm{Wv}=1$ and using \eqref{away:eq:free-local} gives
\[
 \sqrt\tau\norm{Wu}
       \le2C_0\norm{W^{-1}\tau^2\mathcal M_Tu}.
\]
Absorption therefore precedes all neighboring-patch comparisons.

At fixed geometry, $p$ has positive upper and lower bounds on separated
patches, so
\[
 \norm{u}_X\asymp_*\tau^{-1}\norm{u}_{H_\tau^1},
 \qquad
 \norm{F}_{X'}\asymp_*\tau\norm{F}_{H_\tau^{-1}}.
\]
Also $\|Wu\|_2\asymp_*\|u\|_{H_\tau^1}$. Inserting a smooth
buffer equal to one on the input support maps tests from the $W$ form
domain to $X$ with norm $C_*\tau^{-1}$, giving
$\norm{W^{-1}\tau^2\mathcal M_Tu}
\le C_*\tau\norm{\mathcal M_Tu}_{X'}$.
The preceding absorbed inequality now gives \eqref{eq:away}.

Uniformity follows from bounded geometry and distance derivatives for
$r\ge\delta/4$ (Section~\ref{sec:geometry}), fixed derivative and
positive lower bounds for $p,d,\rho,k,B_j$ where used, and the upper
bound on short $r$. Both symbol families in \eqref{away:eq:W} thus have
uniform ellipticity and seminorm bounds, making the off-characteristic,
freezing and tolerance choices uniform. In rough terms, only the
endpoint carrying a nonzero logarithm lies in its compact buffer;
suprema there followed by product Cauchy--Schwarz avoid integrating a
constant over the other endpoint.

Choose a uniform chart radius meeting these requirements. A maximal
separated set gives bounded overlap by comparing disjoint smaller balls
inside an enlarged ball, using uniform Euclidean metric comparability.
Normalize the sum of squared coordinate cutoffs to obtain common
derivative bounds. These geometry-dependent bounds enter only after
rough absorption.
\end{proof}

Short and long auxiliary norms need not be numerically comparable at
their interface: each patch already satisfies \eqref{eq:away}.
Globalization in $X,X'$ therefore leaves the leading coefficient used
to choose $L$ unchanged.

%% file: global.tex
\section{Proof of the weighted estimate}\label{sec:global}

\begin{proof}[Proof of Proposition~\ref{prop:product}] Choose $L$ to satisfy both
numerical absorption estimates. At fixed $L$, take the buffered center
cover and the tube used for the strong estimate. Choose $c_L$ and $M$ in
the order of Sections~\ref{sec:strong}--\ref{sec:shift}, accounting for
the finitely many center cutoffs. Fix the high-frequency projection
threshold, then shrink the inner tube so that the enlarged graph tests
fit within the strong tube and the perturbation estimates apply. Place
the transition of the $B_j$ outside this enlarged inner tube, within the
short separation regime, and fix the exterior patches. Only then choose
the lower bound on $T$.

Cover the product by the inner estimate and the separated estimates with a smooth real square partition $\sum_i\chi_i^2=1$ of bounded overlap. Use one inner function and arrange that the derivatives of every cutoff occur at fixed positive separation. The cutoffs have uniformly bounded first derivatives at fixed geometry and tube size. In the weak commutator with $\chi_i$ one of the two differentiated factors becomes a cutoff derivative times an undifferentiated function. Here $D_T\gtrsim_* T^2$. All phase and log shifts in a remaining differentiated factor cost at most $C_*D_T$. No derivative of the rough coefficient occurs. Thus
\[
 \sum_i\|[\mathcal M_T,\chi_i]u\|_{X'}^2
           \le C_* T^{-4}\|u\|_X^2,\qquad
 \sum_i\|\chi_i z\|_{X'}^2\le C_*\|z\|_{X'}^2 .
\]
The second estimate is dual to boundedness of $(v_i)\mapsto\sum\chi_i v_i$ from the Hilbert direct sum of the local $X$ spaces to $X$. The local lower bounds and the product rule give
$\|u\|_X\le C_*T\|\mathcal M_Tu\|_{X'}+C_*T^{-1}\|u\|_X$.
Taking $T$ sufficiently large absorbs the last term and proves
\eqref{eq:product}. The gluing constant therefore enters only after
the leading perturbations have been absorbed locally.
\end{proof}

%% file: closing.tex
\section{Concluding remarks}

What is the optimal modulus of stability on a bounded, uniformly
elliptic $C^{0,1/2}$ class? The comparison in
Proposition~\ref{prop:noisyflux} loses a fixed number of orders of
vanishing, independent of the degree of the polynomial probe. Taking
larger degrees reduces the loss in the exponent, but the constants
depend on the degree. Can one reach the logarithmic power $1/4$?
An instability construction at the same regularity would help
decide how much of this loss is intrinsic.

The uniqueness proof also leaves a qualitative question. Under the domain and ellipticity assumptions of Corollary~\ref{thm:goal}, suppose
$|\gamma_j(x)-\gamma_j(y)|\le C\sqrt{r\log(e/r)}$ for
$r=|x-y|\le1$. Does the full boundary map still determine the conductivity?
For a single equation this modulus gives weak unique continuation,
since $\int_0^1\dd r/(r\log(e/r))=\infty$
\cite[Theorem~1.1]{LiuSharp}. In the comparison of two equations,
however, the extra factor $\sqrt{\log m}$ at frequency $m$ can no
longer be absorbed by a fixed choice of curvature.

\section*{AI statement}
GPT-6.2 Astra, Claude Fable 5.2 and Gemini 4 Neon assisted with
proof development, exposition and mathematical review.
The author takes full responsibility for all mathematical results and the contents of this manuscript.